\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=red!65!black,citecolor=blue!75!black,urlcolor=green!45!black]{hyperref}
\hypersetup{pdftitle={Dense Fibres and Uniform Pole Counts for the Almkvist--Zudilin Numbers},pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{introtheorem}{Theorem}

\theoremstyle{remark}

\title[Dense fibres and uniform pole counts]{Dense Fibres and Uniform Pole Counts for the Almkvist--Zudilin Numbers}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 26, 2026. Developed from Hexagon 2612.08046v1}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}\raggedbottom
\begin{abstract}
For the Almkvist--Zudilin numbers $a_n$ we obtain an exact expansion
of a normalization of $a_{3n}-a_n$ on each residue class modulo three.
It is the sum of a restricted series and simple fractions whose
nonzero residues occur in every ternary disc.
The resulting function meets the graph of every continuous
$3$-adic target in continuum many transcendental points in every disc.
At each fixed precision the matching positive integers have positive
relative density in every arithmetic progression.
For restricted targets with integral nonconstant coefficients
the exact intersection has Hausdorff dimension zero.
On each fixed branch the number of exact matches at positive
integers $L<3^N$ is at most $N/4+o(N)$, uniformly for constant
targets.
A smooth $1$-Lipschitz target can agree on a set of Haar
measure greater than $3/4$. The supremum over smooth targets is one.
Every fixed Lipschitz bound gives a uniform gap below one.
An independent finite calculation with explicit tail bounds forces
at least $1506$ signed powers of three in every representation of
a further positive solution of $a_{3n}=a_n$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}
For $n\ge0$ let
\begin{equation}\label{p:eq:Adelta-sum}
 a_n=A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4}.
\end{equation}
The initial terms are $a_0=1$, $a_1=3$ and the recurrence is
\begin{equation}\label{p:eq:Adelta-rec}
 (n+1)^3a_{n+1}=(2n+1)(7n^2+7n+3)a_n-81n^3a_{n-1}\quad(n\ge1)
\end{equation}
in the normalization of \cite[\S1.1]{Gorodetsky2023}.
Set $D(n)=a_{3n}-a_n$ for $n\ge1$. We have $a_3=27-24=3$.
\par\smallskip\noindent\textit{Numbering of companion proofs.}
The roman prefix in a reference identifies the supporting article
supplied with this text. Prefix III refers to \emph{Small Almkvist--Zudilin Coefficients, Moving Indices and Isolated Equalities}. Unprefixed references are local.

The question is whether $D(n)=0$ ever occurs for $n>1$.
The earlier study \cite{Origin} gives a counting estimate for
integer solutions using the complex phase of the coefficients.
Here we ask a different question. How much information about an
exact equality survives in the entire system of ternary congruences?
We answer it by retaining the denominators that become small at
different indices. Their positions determine both how to prescribe a
value locally and how to bound the number of exact matches under
a simultaneous restriction on all denominators.

Write $v=v_3$, normalized by $v(3)=1$, $v(0)=+\infty$,
and $|x|_3=3^{-v(x)}$. A restricted series over $\mathbb Q_3$
has coefficients tending to zero in this norm. It is integral
if every coefficient belongs to $\mathbb Z_3$.
Put $g_L=(4L)!/(L!)^4$ for $L\ge0$ and
$I=\{i\in\mathbb Z:i\ge1,\ 4\nmid i\}$.
For $e\in\{-1,0,1\}$ define
\[
\begin{array}{c|rrrc}
e&\kappa_e&\mu_e&\epsilon_e&M_e(X)\\ \hline
-1&3&4&2&4X-2\\
0&3&5&1&1\\
1&1&3&1&(1+3X)^4
\end{array}
\qquad
H_e(L)=\frac{M_e(L)D(3L+e)}{(-1)^L g_L L^{\kappa_e}}\quad(L\ge1).
\]
For these arguments $M_e(L)$ and the denominator are nonzero.

\begin{introtheorem}\label{p:main-A}
For each $e$ there is an integral restricted series $A$ with
$A\equiv\epsilon_e\bmod3$ coefficientwise and there are
$c_i\in\mathbb Z_3$ for $i\in I$ such that
\[
 3^{-\mu_e}H_e(L)=\Phi_e(L),\qquad
 \Phi_e(x)=A(x)+\sum_{i\in I}\frac{c_i}{4x-i}.
\]
Here $v(c_i)\ge2i-5$ for $i\ge20$.
For every fixed positive integer $m$ and $i=3^t-4m$,
$v(c_i)=3i+O_m(1+\log i)$ as $t\to\infty$.
\end{introtheorem}
The proof combines Theorem~\ref{thm:global-poles} and
Lemma~\ref{lem:ternary-dense-residues}. The normalization and
coefficients depend on $e$. We always use the construction in that
proof. The domain of $\Phi_e$ consists of $x\in\mathbb Z_3$ with
$4x\notin I$ for which the summands tend to zero.
It contains all integers. Since $i/4\to-m$ in Theorem~\ref{p:main-A}
and negative integers are dense, the fractions with nonzero
coefficient have poles in every disc. This description makes no
assertion of meromorphic continuation across such a disc.

\begin{introtheorem}\label{p:main-B}
For every continuous $Z:\mathbb Z_3\to\mathbb Q_3$ and each $e$,
the set of points in the domain satisfying $\Phi_e(x)=Z(x)$
contains continuum many transcendental points in every nonempty
open disc. For every integer $h$ the positive $L$ satisfying
$v(\Phi_e(L)-Z(L))\ge h$ have positive relative natural density
in every arithmetic progression of positive modulus.
\end{introtheorem}
Here and below transcendence is over $\mathbb Q$.
Relative natural density means the limiting proportion among
members of the progression up to $X$ as $X$ tends to infinity.
We prove Theorem~\ref{p:main-B} in Theorem~\ref{p:moving-fibres}.

For $u\ge1$ define $\ell(u)$ as the larger of $4$ and the minimum
number of iterations of $\log_2$ needed to reach a value at most $1$.
For a restricted series $F$ put
\[
 \delta(F)=\max\big(\{0\}\cup\{j\ge1:v([X^j]F)\le7\}\big).
\]
The notation $[X^j]$ extracts the coefficient of degree $j$.

\begin{introtheorem}\label{p:main-C}
Suppose $Z$ is a restricted series over $\mathbb Q_3$ with integral
coefficients of positive degree, and set $D_0=\delta(A-Z)$.
The intersection in Theorem~\ref{p:main-B} has Hausdorff dimension
zero. For integers $N\to\infty$ the number of distinct intersections
satisfying
\[
 v(4x-i)\le N+\frac{3i}{\ell(i)+23}\qquad(i\in I)
\]
is at most $2D_0+N/4+O(N/\ell(N))$. For positive integers $L$
with $4L<3^{N+1}$ the bound is
$2D_0+N/4+O(\ell(N)\log(2N))$ without any further condition.
The implied constants are absolute. For each $e$
there is a $1$-Lipschitz $Z$ for which the intersection has
normalized Haar measure greater than $3/4$. This target may be
chosen $C^\infty$, meaning that divided differences of every
order extend continuously to repeated arguments.
\end{introtheorem}
See Theorems~\ref{thm:all-targets} and~\ref{p:moving-fibres}.
All constant targets have the same $D_0$. The integer bound concerns
the normalized values and applies to nonzero targets as well.
Replacing $N$ by $N+1$ covers $L<3^N$ since $4\cdot3^N<3^{N+2}$.
The leading bound $N/4$ is per branch. Summing all three bounds
gives $3N/4$ as leading term. Corollary~\ref{p:lip-gap} explains
why smooth targets can approach full agreement only with unbounded
Lipschitz constants.

For an integer $n$ write $w_3(n)$ for the smallest number of terms
in a sum $n=\sum_j\pm3^{u_j}$ with integers $u_j\ge0$. Repetition
of exponents is allowed. 
\begin{introtheorem}\label{p:main-D}
Every solution of $D(n)=0$ with $n>1$ satisfies $w_3(n)\ge1506$.
For every fixed bound on $w_3(n)$ there are only finitely many
positive solutions within that bound.
\end{introtheorem}
Corollary~\ref{cor:deep-weights} proves the numerical assertion,
and Theorem~\ref{thm:three-sparse} proves finiteness by a uniform
expansion at every fixed integer shift. The numerical bound uses
a finite computation. The all-weight finiteness assertion does not
use this computation.

\subsection*{Scope and previous work}
The first ternary restrictions in \cite[Theorem~5.5]{CompanionBinary}
single out an exceptional residue and secondary congruences.
Corollary~\ref{cor:ternary-filter} gives a precision parameter for
both alternatives. The diagonal identity in
\cite[(17), Example~3.9]{StraubDiagonal} enters the finite digit
bounds. We specify the role of the argument from
\cite[Section~21]{PeriodsPublic} in Section~\ref{p:digits}.
The joint version \cite{Origin} already records the first ternary
obstruction. Here the object is the normalized function on each
ternary class. The degree bounds below concern this function on
subsets of its domain, with no interpolation in cyclotomic weight. Its results on exact intersections involve
a series of fractions with dense singular denominators. On each
individual disc we clear only finitely many denominators, compute
a degree and control the rest by divided differences. The use of
restricted power series for the regular part is classical.
No global preparation theorem for the full sum is assumed.
The integer uniqueness question remains open in this work.

\section{Proof strategy and dependencies}
The original factorial sum plays two roles. At arguments with
controlled signed weight it admits an expansion to any fixed
order near zero. For arbitrary positive arguments we divide each
summand into a polynomial and simple fractions. The second
construction gives Theorem~\ref{p:main-A}. One well-chosen
denominator changes the value to a prescribed precision while
preserving the previous choices. This gives Theorem~\ref{p:main-B}.
Conversely, a bound on every denominator lets us count the
possible zeros with a degree independent of the final precision.
Removing impossible discs sharpens this count. The digit
calculations begin separately with a second diagonal formula,
where the omitted terms have an explicit valuation bound.

\begin{center}
\begin{tikzpicture}[
 box/.style={draw,rounded corners,align=center,font=\footnotesize,
             text width=4.05cm,minimum height=1.2cm,inner sep=3pt},
 main/.style={box,thick,fill=black!7},
 ar/.style={-{Stealth[length=2mm]},thin},
 ext/.style={ar,dashed,blue!70!black}]
\node[box] (f) at (0,0) {Factorial formula\\\eqref{p:eq:Adelta-sum}, \cite{Gorodetsky2023}};
\node[box] (s) at (5,0) {Shift coefficients\\Lemma~\ref{p:jet}};
\node[box] (dg) at (10,0) {Diagonal formula\\\cite[Example~3.9]{StraubDiagonal}};
\node[box] (a) at (0,-2) {Partial fractions\\Theorem~\ref{thm:global-poles}};
\node[box] (r) at (5,-2) {Fixed shifts\\Theorem~\ref{thm:three-sparse}};
\node[box] (w) at (10,-2) {Digit and block bounds\\Theorems~\ref{thm:ternary-suffix}, \ref{thm:movable}};
\node[main] (ma) at (0,-4) {Theorem~\ref{p:main-A}\\Lemma~\ref{lem:ternary-dense-residues}};
\node[box] (deg) at (5,-4) {Disc degrees\\Theorem~\ref{thm:pole-degree-budget}};
\node[main] (md) at (10,-4) {Theorem~\ref{p:main-D}\\Corollary~\ref{cor:deep-weights}};
\node[box] (steer) at (0,-6) {Prescribing a value\\Theorem~\ref{thm:ternary-dense-fibres}};
\node[box] (all) at (5,-6) {Restricted targets\\Theorem~\ref{thm:all-targets}};
\node[main] (mb) at (0,-8) {Theorem~\ref{p:main-B}\\Theorem~\ref{p:moving-fibres}};
\node[main] (mc) at (5,-8) {Theorem~\ref{p:main-C}\\Theorem~\ref{p:moving-fibres}};
\draw[ext] (f)--(a); \draw[ext] (dg)--(w);
\draw[ar] (s)--(r); \draw[ar] (f)--(r);
\draw[ar] (a)--(ma); \draw[ar] (a)--(deg);
\draw[ar] (w)--(md); \draw[ar] (r)--(md);
\draw[ar] (ma)--(steer); \draw[ar] (steer)--(mb);
\draw[ar] (deg)--(all); \draw[ar] (all)--(mc);

\end{tikzpicture}
\par\smallskip
\footnotesize Solid arrows show internal implications. Dashed blue
arrows mark cited inputs. Shaded boxes are the main results.
\end{center}

\section{Preparatory estimates for shifts}\label{p:prelim}

\subsection{Size, parity and the recurrence}
Write $\mathcal A(z)=\sum_{j\ge0}a_jz^j$. We use
$g_k=\binom{4k}{2k}\binom{2k}k^2$. Each central binomial
coefficient $\binom{2j}j=2\binom{2j-1}{j-1}$ is even for $j>0$.
Thus $8\mid g_k$ for $k>0$, and
$(n+k)!/((n-3k)!(k!)^4)=\binom{n+k}{4k}g_k$ in
\eqref{p:eq:Adelta-sum} gives $a_n\equiv3^n\bmod8$.
In particular every $a_n$ is odd.
\begin{lemma}\label{p:size}
For $n\ge0$ we have $|a_n|\le (22/5)11^n$.
\end{lemma}
\begin{proof}
Replacing $n$ by $3k+j$ in the factorial sum and expanding
$(1-3z)^{-4k-1}$ gives
\[
 \mathcal A(z)=\sum_{k\ge0}(-1)^k g_k z^{3k}
                 \sum_{j\ge0}\binom{4k+j}{4k}(3z)^j
              =\sum_{k\ge0}\frac{(-1)^k g_k z^{3k}}{(1-3z)^{4k+1}} .
\]
The multinomial theorem gives $g_k\le4^{4k}=256^k$.
On $|z|\le1/11$ one has
$256|z|^3(1-3|z|)^{-4}\le256\cdot 11/8^4=11/16$.
Replacing every term of the double series by its absolute value gives
the convergent majorant $(1-3|z|)^{-1}\sum_k(256|z|^3(1-3|z|)^{-4})^k$,
so the rearrangement is legitimate on this closed disc and
\[
 |\mathcal A(z)|\le\frac{11}{8}\cdot\frac1{1-11/16}=\frac{22}{5}
 \qquad(|z|=1/11).
\]
Cauchy's estimate on this circle gives the assertion.
\end{proof}

\subsection{Translation by integers}
For a formal variable $x$ set $F_{-1}=0$, $F_0=1$ and
$G_{-1}=1$, $G_0=0$. Generate both sequences by
\begin{equation}\label{p:shift-recurrence}
 (x+j+1)^3 Y_{j+1}(x)=P(x+j)Y_j(x)-81(x+j)^3Y_{j-1}(x),
 \qquad P(y)=(2y+1)(7y^2+7y+3).
\end{equation}
Here $j\ge0$ and $Y$ stands for $F$ or $G$. By induction,
\[
 a_{x+j}=F_j(x)a_x+G_j(x)a_{x-1}\qquad(x\in\mathbb Z_{>0}).
\]
For $j\ge0$ both functions have common denominator
$Q_j(x)=\prod_{i=1}^j(x+i)^3$, with integral polynomial numerators.
The initial step gives $Q_1G_1=-81x^3$ and the recurrence preserves
divisibility of $Q_jG_j$ by $x^3$. Also $F_j(0)=a_j$.

For clarity, the first three Taylor expansions are
\[
 F_1(x)=3+4x+O(x^2),\quad F_2(x)=9+18x+O(x^2),\quad
 F_3(x)=3+\frac{94}{3}x+48x^2+O(x^3).
\]

For a positive integer $x$ put $Y(x)=(a_x,a_{x-1})^{\mathsf t}$.
For each integer $h$ define a matrix $U_h(X)$ and a scalar
$q_h(X)$ over $\mathbb Z[X]$ as follows. Use $U_0=\mathrm{Id}_2$, $q_0=1$.
For the forward step and the backward step set
\begin{align*}
 U_1(X)&=\begin{pmatrix}P(X)&-81X^3\\(X+1)^3&0\end{pmatrix},
 &q_1(X)&=(X+1)^3,\\
 U_{-1}(X)&=\begin{pmatrix}0&81(X-1)^3\\-X^3&P(X-1)\end{pmatrix},
 &q_{-1}(X)&=81(X-1)^3,
\end{align*}
where $P$ is the cubic in \eqref{p:shift-recurrence}.
For $\epsilon=1$ or $-1$ and $i\ge1$ set
\[
 U_{(i+1)\epsilon}(X)=U_\epsilon(X+i\epsilon)U_{i\epsilon}(X),
 \qquad q_{(i+1)\epsilon}(X)=q_\epsilon(X+i\epsilon)q_{i\epsilon}(X).
\]
The recurrence \eqref{p:eq:Adelta-rec} gives each single
step by solving for the next or previous coefficient, hence
\begin{equation}\label{p:integral-transition}
 q_h(x)Y(x+h)=U_h(x)Y(x)\qquad(x,x+h\ge1).
\end{equation}
In this range $q_h(x)\ne0$, and $q_h(0)\ne0$ for every $h$,
since the factors at zero are $j^3$ or $81(-j)^3$ for
$1\le j\le|h|$.

\subsection{The first Taylor coefficient}
Let $v_2$ be the valuation normalized by $v_2(2)=1$.
\begin{lemma}\label{p:jet}
For each integer $j\ge1$ set $b_j=F'_j(0)$ and
$L_j=\operatorname{lcm}(1,\ldots,j)$. Then
\[
 v_2(b_j)=2-\lfloor\log_2 j\rfloor,\qquad L_j b_j\in\mathbb Z,
 \qquad L_j\le4^j,\qquad |b_j|<15\cdot100^j .
\]
If $e\ge1$ then $3a_e b_{3e}-a_{3e}b_e\ne0$.
\end{lemma}
\begin{proof}
For this proof write $A=\mathcal A(z)$, and denote the quadratic
under the radical by $\Delta$ to distinguish it from the cubic $P$.
Use the operator $\theta=z\,d/dz$ and the polynomial $\Delta=1-14z+81z^2$.
The recurrence says $\mathcal L A=0$, where
\[
 \mathcal L=\theta^3-z(2\theta+1)(7\theta(\theta+1)+3)
              +81z^2(\theta+1)^3 .
\]
Take the square root of $\Delta $ with constant term one and set
$S=A\sqrt \Delta $. We claim that for any formal series $f$,
\begin{equation}\label{p:shift-factor}
 \mathcal L(Af)=\Delta A S^{-3}(S\theta)^3f .
\end{equation}
To verify this put $u=(\theta \Delta )/(2\Delta)$ and
$q=3z(27z-2)/(4\Delta)$. Differentiation gives
\[
 3u=\frac{-21z+243z^2}{\Delta },\quad
 \theta u+2u^2+4q=\frac{-13z+243z^2}{\Delta },\quad
 2\theta q+4uq=\frac{-3z+81z^2}{\Delta }.
\]
These are the coefficients of $\theta^2,\theta,1$ in $\Delta ^{-1}\mathcal L$.
Let $Y(0)=1$ solve $\theta^2Y+u\theta Y+qY=0$. The series exists
uniquely over $\mathbb Q$ by division by $j^2$ at degree $j\ge1$,
since $u(0)=q(0)=0$. For $W=Y^2$,
\[
 \theta W=2Y\theta Y,\qquad
 \theta^2W=2(\theta Y)^2-u\theta W-2qW .
\]
Differentiating once more and substituting
$\theta^2Y=-u\theta Y-qY$ gives
$\theta^3 W=-3u\theta^2 W-(\theta u+2u^2+4q)\theta W
 -(2\theta q+4uq)W$. Thus $W=A$ by uniqueness in the recurrence.
Writing $w=\theta A/A=2\theta Y/Y$ gives
$2\theta w+w^2+2uw+4q=0$. Set $\lambda=\theta S/S=w+u$.
In $(\Delta A)^{-1}\mathcal L(Af)$ the constant coefficient acting on $f$
vanishes. The coefficients of $\theta^2f$ and $\theta f$ are
$3\lambda$ and
\[
 3(\theta w+w^2)+6uw+\theta u+2u^2+4q
     =\theta\lambda+2\lambda^2,
\]
respectively. Expanding $S^{-3}(S\theta)^3$ gives these same
coefficients and leading coefficient one, proving
\eqref{p:shift-factor}.

\emph{A shifted solution and an integral error estimate.}
Fix a positive integer $x$. Use the following series only in this proof.
Put
\[
 A_x=\sum_{j\ge0}\frac{a_{x+j}}{a_x}z^j,\quad
 \widehat F_x=A_x/A,\quad \mathcal D_x=S(\theta+x),\quad
 \widehat G_x=A^2\sqrt \Delta \left(1-81z\frac{a_{x-1}}{a_x}\right).
\]
The coefficients of $z^{-x}\mathcal L(z^x A_x)$ vanish in degrees
$j\ge2$ by the recurrence. At degrees zero and one they are $x^3$
and $-81x^3a_{x-1}/a_x$, respectively. Applying
\eqref{p:shift-factor} to $z^x\widehat F_x$ therefore yields
$\mathcal D_x^3 \widehat F_x=x^3\widehat G_x$, since $S^3/(\Delta A)=A^2\sqrt \Delta $.

Let $B(0)=0$ and $\theta B=S^{-1}-1$. Then
$\mathcal D_x\exp(xB)=x\exp(xB)$, whence
\begin{equation}\label{p:shift-err}
 \mathcal D_x^3(\widehat F_x-\exp(xB))=x^3(\widehat G_x-\exp(xB)).
\end{equation}
We have $A\equiv(1-3z)^{-1}\pmod8$ coefficientwise. Also
$\Delta=(1+z)^2+16z(5z-1)$, so $\sqrt\Delta\equiv1+z\pmod8$.
Indeed the $j$th nonconstant binomial coefficient in $(1+16t)^{1/2}$
has valuation $3j-v_2(j!)\ge3$, and $t=z(5z-1)/(1+z)^2$ is integral.
Thus $S,S^{-1}$ are integral and
\[
 S^{-1}\equiv (1-3z)/(1+z)\pmod8,\qquad
 v_2([z^j]B)=2-v_2(j)\quad(j\ge1).
\]
Indeed every positive-degree coefficient of the last rational
function is $4$ or $-4$.

We next establish $b_j=[z^j](AB)$.
Indeed let $\mathcal L_x$ be the operator $\mathcal L$ of
\eqref{p:shift-factor} with $\theta$ replaced by $\theta+x$.
That identity, conjugated by $z^x$, holds formally for every $x$,
since its operator coefficients are polynomials in $x$ and it
holds at all positive integers. Put $E=\exp(xB)$. Since
$S(\theta+x)E=xE$, we have
\[
 \mathcal L_x(AE)=(1-14z+81z^2)AS^{-3}x^3E.
\]
Thus modulo $x^2$ the coefficients of $AE$ satisfy
\eqref{p:shift-recurrence} with constant coefficient one and
preceding coefficient zero. Every $(x+j+1)^3$ is invertible in
$\mathbb Q[[x]]$, so $[z^j](AE)\equiv F_j(x)\pmod{x^2}$.
Taking the linear term proves the identity. In the convolution
$\sum_{i=1}^j a_{j-i}[z^i]B$, all $a_{j-i}$ are odd and
$v_2([z^i]B)=2-v_2(i)$ as shown above.
Only $i=2^{\lfloor\log_2 j\rfloor}$ attains the minimum.

Write $L_j=\operatorname{lcm}(1,\ldots,j)$ for $j\ge1$.
The expansion
\[
 (1-14z+81z^2)^{-1/2}=(1+z)^{-1}
 \sum_{k\ge0}\binom{2k}k
 \left(\frac{-4z(5z-1)}{(1+z)^2}\right)^k
\]
is integral, as is $A^{-1}$. Hence $i[z^i]B$ is integral
and $L_j b_j\in\mathbb Z$. We use $L_j\le4^j$.
Indeed for $j\ge2$, $k=\lceil j/2\rceil$, every prime whose
exponent increases from $L_k$ to $L_j$ acquires just one more
power. That power $q$ lies in $(k,j]$, so the term
$\lfloor j/q\rfloor-\lfloor k/q\rfloor-\lfloor(j-k)/q\rfloor=1$
in Legendre's formula supplies the factor in $\binom jk$.
Thus $L_j\mid L_k\binom jk$. For even $j$ use
$\binom jk\le2^j$, and for odd $j$ use $\binom jk\le2^{j-1}$
from the two equal central terms. Induction gives the bound.

On $|z|\le1/100$, Lemma~\ref{p:size} gives
$|A-1|\le(22/5)11/89<0.55$, while
$|1-14z+81z^2|\ge1-0.14-0.0081>0.85$.
Hence $|S^{-1}|<3$ there, so Cauchy's estimate yields
$|[z^i]B|\le3\cdot100^i/i$ for $i\ge1$. Summing the
convolution gives $|b_j|\le(66/5)100^j/(1-11/100)<15\cdot100^j$.

Finally $3a_e$ and $a_{3e}$ are odd, while
$\lfloor\log_2(3e)\rfloor>\lfloor\log_2 e\rfloor$.
Hence $3a_e b_{3e}$ and $a_{3e} b_e$ have unequal valuations
at two and their difference is nonzero.
\end{proof}
\section{Signed expansions and the three residue classes}
\subsection{Signed powers of three and a uniform asymptotic expansion}
\label{sec:three-weight}
There is a distinct obstruction at three. After extracting the
central multinomial, the individual rational summands have poles
arbitrarily close to the origin. We use an expansion to every
fixed order, and prove directly that the formal difference of
the two expansions cannot be zero. In this subsection $v=v_3$.
A representation with at most $w$ signed powers means a sum of
at most $w$ terms of the form $\pm3^i$, $i\ge0$, with repetitions
allowed. Write $w_3(m)$ for the minimum such number for $m$,
$g_m=(4m)!/(m!)^4$,
and $s_3(m)$ for the ordinary base-three digit sum.

\begin{theorem}\label{thm:three-sparse}
For each integer $e$ there are integers $d_e\ge0$ and $b_e^*$
such that the following holds. Let $s$ be sufficiently large
in terms of $e$ alone. Uniformly over positive $m$ prime to three
representable by at most
\[
 3^s-\big(\max(3,d_e)+3\big)(s-1)-4
\]
signed powers of three, we have
\[
 v(D(3^s m+e))=v(g_m)+d_e(s-1)+b_e^* .
\]
For $e>0$ the pair is $(0,v(D(e)))$ if $D(e)\ne0$ and
$(1,1+v(3b_{3e}-b_e))$ if $D(e)=0$, with
$b_j=F'_j(0)$ as in Lemma~\ref{p:jet}.
In particular, for every fixed $w$ only finitely many positive solutions admit
representations by at most $w$ signed powers of three.
\end{theorem}

\begin{proof}
\emph{Expansion of the two adjacent coefficients.}
Use a variable $L$ and put $v(0)=+\infty$. For $d=0,1$ and $j\ge1$
write
\begin{align*}
 R_{j,d}(L)
 &=\frac{(-1)^j3^{3j-d}}{(3j-d)!}
       \frac{((L)_{\underline j})^4}{(4L)_{\underline{j+d}}}\\
 &=\mathcal{C}_{j,d}L^3
 \frac{\prod_{i=1}^{j-1}(1-L/i)^4}
      {\prod_{i=1}^{j+d-1}(1-4L/i)} .
\end{align*}
Here $(X)_{\underline j}=\prod_{u=0}^{j-1}(X-u)$. For any integer $L\ge1$
the substitution $k=L-j$ in \eqref{p:eq:Adelta-sum} gives
\begin{equation}\label{eq:three-finite-series}
 \frac{a_{3L-d}}{(-1)^Lg_L}
  =\mathbf1_{\{d=0\}}+\sum_{j=1}^{L}R_{j,d}(L).
\end{equation}
Indeed the factorial in the numerator is $(4L-j-d)!$ and
the factorial of the remaining exponent of three is $(3j-d)!$.
The leading constants satisfy
\[
 \mathcal{C}_{j,d}=\frac{(-1)^{1-d}3^{3j-d}((j-1)!)^4}
                 {4(3j-d)!(j+d-1)!}.
\]
Thus their common valuation, using $v((3j-1)!)=j-1+v((j-1)!)$
and Legendre's formula, is
\begin{equation}\label{eq:three-cost}
 c_j=2j+2v((j-1)!)-v(j)
     =3j-1-s_3(j-1)-v(j).
\end{equation}
Set $\ell_j=\lfloor\log_3 j\rfloor$. For $n\ge3$ the coefficient
of $L^n$ in $R_{j,d}$ has valuation at least
$c_j-(n-3)\ell_j$, by geometric expansion of the denominators.
As $s_3(j-1)\le2(\ell_j+1)$, this tends to infinity with $j$
at each fixed degree. Define formal series over $\mathbb Q_3$ by
\[
 S_d(L)=\mathbf1_{\{d=0\}}+\sum_{j\ge1}R_{j,d}(L)
\]
using this coefficientwise convergence. Write $[S_d]_{\le n}$
for truncation at degree $n$. We claim that if $L$ is a positive
integer of signed weight at most $w$ and $l=v(L)\to\infty$, then for fixed $n\ge3$ and
$w\le3^{l+1}-(n+3)l-4$,
\begin{equation}\label{eq:three-asymptotic}
 v\left(\frac{a_{3L-d}}{(-1)^Lg_L}-[S_d]_{\le n}(L)\right)
 \ge(n+1)l-O_n(1).
\end{equation}

First convert the signed representation into balanced ternary
without increasing its weight. At each position replace the
current integer coefficient $c$ by its residue $\epsilon\in\{-1,0,1\}$
and carry $(c-\epsilon)/3$ to the next position. The triangle
inequality and
$|\epsilon|+|(c-\epsilon)/3|\le |c|$
show the weight cannot increase. Beyond the given positions
the carry decreases in absolute value until it vanishes.

Put $a=\ell_j+1$. Among positions $a,\ldots,a+w$ there is a
zero digit in some position $b$. Hence
$L=L_0+3^{b+1}L_1$ with $|L_0|\le(3^b-1)/2$.
For $1\le i\le j$ with $4\nmid i$ we have
$0<|4L_0-i|\le3(3^b-1)<3^{b+1}$, so
\begin{equation}\label{eq:three-denominator}
 v(4L-i)\le\ell_j+1+w .
\end{equation}
Consider $j\le L$ and first strip $L^3/4$ from the falling
factorial quotient. For each $1\le b\le\ell_j$ there are at
least $\lfloor(j-1)/3^b\rfloor$ indices $1\le i<j$ with
$3^b\mid L-i$, and at most $\lfloor(j+d-1)/3^b\rfloor+1$
indices $1\le i\le j+d-1$ with $3^b\mid4L-i$.
Thus the valuation contributed by these layers of the quotient
is at least $4v((j-1)!)-v((j+d-1)!)-\ell_j$.
For $b>\ell_j$ there is at most one denominator index per layer.
If $4\mid i$, the numerator at $i/4<j$ cancels it.
All remaining losses are at most $w+1$ by
\eqref{eq:three-denominator}. Combining with \eqref{eq:three-cost},
\[
 v(R_{j,d}(L))\ge 3l+c_j-\ell_j-w-1
           \ge 3l+3j-4\ell_j-4-w .
\]
For $j\ge3^l$, the minimum of $3j-4\ell_j$ on this range
occurs at $3^l$ for $l\ge1$: in a block of fixed $\ell_j$
it occurs at the first index and the increase between successive
block minima is $6\cdot3^{\ell_j}-4>0$. Thus every term with
$3^l\le j\le L$ has valuation at least
$3^{l+1}-l-4-w\ge(n+1)l$ under the stated weight bound. The formal
truncations at $j\ge3^l$, including $j>L$, satisfy the same
bound. Indeed, a term of degree $3\le h\le n$ evaluated at $L$
has valuation at least
\[
 hl+c_j-(h-3)\ell_j\ge hl+3j-h\ell_j-3 .
\]
For $j\ge3^l$ the minimum on each block is at $3^{\ell_j}$
and the successive minima increase by $6\cdot3^{\ell_j}-h$.
Thus the lower bound is at least $3^{l+1}-3\ge(n+1)l$ for
all sufficiently large $l$.
For $j<3^l$ the geometric series converge at $L$, since
$\ell_j<l$. The tail beyond degree $n$ has valuation at least
\[
 (n+1)l+c_j-(n-2)\ell_j .
\]
The last two terms are bounded below independently of $j$.
Combining the three bounds proves \eqref{eq:three-asymptotic}.

\smallskip\noindent\emph{The normalized defect.}
The function $g_{3L}/g_L$ on positive integers is given near
zero by a convergent series $W(L)$ with $W(0)=1$. Here are details.
For $N\ge0$ put
\[
 U_*(N)=\prod_{i=0}^{N-1}(1+3i)(1+3i/2).
\]
Extracting multiples of three gives
$g_{3L}/g_L=U_*(4L)/U_*(L)^4$. The logarithm of $U_*(N)$ is
\[
 \sum_{r\ge1}\frac{(-1)^{r+1}3^r(1+2^{-r})}{r}
                 \sum_{i=0}^{N-1}i^r .
\]
Expanding $i^r$ in falling factorials with integral coefficients
and summing $(i)_{\underline j}$ as
$(N)_{\underline{j+1}}/(j+1)$ bounds the coefficient valuations
in the $r$th term below by
$r-v(r)-\lfloor\log_3(r+1)\rfloor$. This tends to infinity and
is at least one for $r\ge1$ (check $r=1,2,3$ separately and
use $2\log_3(r+1)<r$ for $r\ge4$).
Thus the logarithm is in $3\mathbb Z_3\langle N\rangle$.
The exponential converges there by $v(j!)\le j/2$, proving the
assertion. The linear terms in $\log U_*(4L)-4\log U_*(L)$
cancel, so $W'(0)=0$.

Write $(A_h(x),B_h(x))$ for the first row of $U_h(x)/q_h(x)$
in \eqref{p:integral-transition}. These functions are analytic
near zero for every fixed integer $h$. For $h>0$ they are
$F_h,G_h$ respectively. Put
\[
 J_h(L)= A_h(3L) S_0(L)+ B_h(3L) S_1(L),\qquad
 T_e(L)= W(L)J_{3e}(3L)-J_e(L).
\]
These are formal series. For $X=3^s m=3L$ the normalized
difference $D(X+e)/((-1)^Lg_L)$ has expansion $T_e$ in the sense
of \eqref{eq:three-asymptotic}. Indeed $(-1)^{3L}=(-1)^L$,
and each occurrence of $Y(x+h)$ is obtained by the rational
transition at $x=3L$ or $9L$. Multiplication by a convergent
series preserves \eqref{eq:three-asymptotic}: the finite product
of truncations can be truncated again with loss of only terms
of degree at least $n+1$, while all factors remain bounded for
large $l$. The integers $L$ and $3L$ both have weight at most $w$,
and the admissible upper bound increases with $l$ for fixed $n$
and large $l$.

If $e>0$ the constant term is $D(e)$, and the linear term is
$3(3b_{3e}-b_e)$ since $W'(0)=0$ and both $S_d$ have zero
linear term. When $D(e)=0$, we have $a_{3e}=a_e\ne0$ and
$3a_e b_{3e}-a_{3e}b_e\ne0$ by Lemma~\ref{p:jet}.
This gives the claimed leading term in both cases for positive $e$.

\smallskip\noindent\emph{Nonvanishing for zero and negative shifts.}
We establish the coefficient comparisons needed here. For a
formal series $F$ let $[L^n]F$ denote its coefficient at $n$.
For an integer $t$ tending to infinity put
\[
 J=3^t,\qquad n=3+3J,\qquad C_t=c_J-3Jt .
\]
If $P$ is any fixed series analytic in a neighbourhood of zero
over $\mathbb Q_3$, its coefficients $P_i$ satisfy
$v(P_i)\ge -a i-b$ for fixed nonnegative $a,b$.
We claim the following estimates for all large $t$:
\begin{align}
 v([L^n]P(L)S_1(L))&=C_t+v(P_0) \quad(P_0\ne0),\label{eq:s1-leading}\\
 v([L^n]P(L)S_0(L))&=C_t+3t+6+v(P_0)\quad(P_0\ne0),\label{eq:s0-leading}\\
 v([L^n]P(L)S_0(L))&\ge C_t+3t-O_P(1),\label{eq:s0-weak}\\
 v([L^n]P(L)S_d(3L))&\ge C_t+J/2\qquad(d=0,1).\label{eq:three-scaled}
\end{align}
Here analytic means convergent on some disc of positive radius.
The estimates do not require convergence of $S_d$ on such a disc.

To prove them first discard $j$ outside $J\le j<2J$.
For each $j$ convolution with $P$ gives the lower bound
\[
 c_j-3J\max(a,\ell_j)-b
\]
by allocating the $3J$ degrees after $L^3$ between the factors.
For $j<J$ this exceeds or equals $C_t+J/2$ for large $t$.
Indeed if $\ell_j=t-1$ use $j\ge J/3$ and
$c_j\ge 3j-3\ell_j-3$, and if $\ell_j<t-1$ the gain
of $6J$ before subtracting $c_J$ suffices.
For $2J\le j<3J$ the same bound follows from $3j\ge6J$.
For $\ell_j=t+k$, $k\ge1$, subtraction of $C_t$ gives at least
\[
 3J(3^k-1-k)-3k-2-b
\]
using $c_J=3J-1-3t$. This is at least $J/2$ uniformly in
$k\ge1$ for large $t$, since $3^k-1-k\ge k$.
The separate constant term of $S_0$ contributes $P_n$ of
valuation at least $-an-b>C_t+J/2$. Replacing $L$ by $3L$
in $R_{j,d}$ replaces $\ell_j$ by $\ell_j-1$ in the bound
and gives three extra powers of three. On $J\le j<2J$ this
gains $3J$ for large $t$, proving \eqref{eq:three-scaled}.

In the remaining interval rescale by $L=Jz$ and remove
$\mathcal{C}_{j,d}L^3$. At $j=J,d=1$ the remaining expression is
$K(z)/(1-4z)$ where $K_0=1$ and $v(K_i)\ge i$ for its coefficients,
since every index $1\le i<J$ has valuation at most $t-1$.
Thus its coefficient at degree $3J$ is a unit. At $j=J,d=0$
the factor $1/(1-4z)$ is absent, giving the stronger bound
$3J$ on that coefficient. For $j=J+k$ with $1\le k<J$ the
remaining factor for either $d$ is
\[
 \frac{(1-z)^4}{1-4z}K(z),\qquad K_0=1,\quad v(K_i)\ge i.
\]
Indeed only $i=J$ has valuation $t$ among the indices in the
products. The coefficient of $z^h$ in $(1-z)^4/(1-4z)$ for
$h\ge4$ is $4^h(1-1/4)^4$, of valuation four. For $h\ge8$,
multiplication by $K$ preserves this valuation: terms with
$1\le i\le h-4$ gain at least one, and those with $i>h-4$
gain at least five. These conclusions hold with $K(z)$ replaced
by $K(z)P(Jz)/P_0$ when $P_0\ne0$, since
$(t-a)i-b-v(P_0)\ge i$ for $i\ge1$ once $t$ is large.
For $P_0=0$ one can use $P(Jz)$ directly, whose positive-degree
coefficients have valuation at least $i$ for large $t$.

Finally \eqref{eq:three-cost} gives
\[
 c_{J+k}-c_J=3t+3k-1-s_3(k-1)-v(k)
             =3t+2k+2v((k-1)!)-v(k).
\]
The minimum $3t+2$ occurs uniquely at $k=1$, since
$v(k)\le k-1$ for $k\ge2$. Returning from $z$ to $L$ subtracts
$3Jt$ from the valuation of the coefficient after removing $L^3$.
Thus the unique smallest contribution for $S_1$ occurs at $j=J$,
and for $S_0$ at $j=J+1$ with the additional four powers just
computed. This proves \eqref{eq:s1-leading}--\eqref{eq:s0-weak}.

At $e=0$ we have $J_0=S_0$, so \eqref{eq:s0-leading} and
\eqref{eq:three-scaled} give $T_0\ne0$. If $e=-h<0$ then
\[
 B_{-h}(0)=a_{h-1}/81^{h-1}\ne0 .
\]
Indeed start with $B_0(0)=0,B_{-1}(0)=1$. Solving
\eqref{p:eq:Adelta-rec} backwards at $-h$ gives
\[
 81h^3 B_{-h-1}(0)=P(h-1)B_{-h}(0)-(h-1)^3B_{1-h}(0),
\]
where $P(-h)=-P(h-1)$ for the cubic in \eqref{p:shift-recurrence}.
This is the asserted formula by induction, and every $a_j$ is odd.
By \eqref{eq:s1-leading} the $S_1$ term in $J_{-h}$ now has
coefficient valuation $C_t+v(B_{-h}(0))$. This is strictly below
the other valuations in $T_{-h}$ by \eqref{eq:s0-weak}
and \eqref{eq:three-scaled} for large $t$. Hence $T_e\ne0$
for every integer $e$.

\smallskip\noindent\emph{Conclusion.}
Let $d_e$ be the first nonzero degree in $T_e$ and put
$b_e^*=v([L^{d_e}]T_e)$. Use the expansion at fixed order
$n\ge\max(3,d_e)$. For $l=s-1$ sufficiently large the first term
has strictly lower valuation than the finitely many higher terms
and the uniform remainder. Restoring $g_L$ adds $v(g_m)$, proving
the valuation law. In particular if $e$ is fixed and a sequence of solutions
has $s\to\infty$, then the minimum signed weight $w_3(m)$ satisfies
\[
 \liminf_{s\to\infty} w_3(m)/3^s\ge1
\]
along that sequence. For finiteness, suppose infinitely many distinct
positive solutions have weight at most $w$. Pass to a subsequence
with fixed number of summands and fixed signs after sorting the
exponents in increasing order. Include exponent zero as an extra
marker. For each of the finitely many adjacent gaps in turn, pass
to a subsequence where that gap is constant or tends to infinity.
This is possible because a bounded infinite list of integers has a
constant subsequence and an unbounded list of nonnegative integers
has a subsequence tending to infinity. Combine the exponents
separated by constant gaps into groups and delete any vanishing
groups. The bottom
group is a fixed integer $e$ (possibly zero). All other terms
are separated from this group by a gap tending to infinity.
Combine terms above this gap into $3^s m$, moving any fixed
power of three in the lowest remaining coefficient into the
exponent. More explicitly, the next nonzero group has coefficient
$c\ne0$ and exponent $s_0\to\infty$, and all still higher groups
have exponents differing from $s_0$ by quantities tending to
infinity. Thus $s=s_0+v(c)$ eventually, and after division $m$
is positive, prime to three and of bounded signed weight, since
its finitely many coefficients are fixed integers. The proved
valuation is finite, a contradiction.
\end{proof}

\begin{corollary}[A necessary ternary congruence at any fixed shift]
\label{cor:deep-ternary-shift}
Fix $e\in\mathbb Z$. Use $d_e,b_e^*$ from
Theorem~\ref{thm:three-sparse} and $q_h$ from
\eqref{p:integral-transition}. Put
\[
 c=\max\{v(q_e(0)),v(q_{3e}(0))\},\qquad C_e=3+c+|b_e^*|.
\]
For all sufficiently large $s$ depending on $e$ alone, suppose
$m\ge1$, $3\nmid m$, and $D(3^s m+e)=0$.
Then there is an integer $1\le r\le m$ with $4\nmid r$,
$r\equiv m\bmod3$, such that, writing $\ell_r=\lfloor\log_3r\rfloor$,
\begin{equation}\label{eq:deep-ternary-shift}
 v(4m-r)\ \ge\ r3^s-3\ell_r-d_e(s-1)-C_e .
\end{equation}
In the balanced ternary expansion of $m$, all digits in positions
$\ell_r+1,\ldots,v(4m-r)-1$ are nonzero, counting from position zero.
They alternate in sign if $r$ is odd and have constant sign if $r$
is even. In ordinary ternary, after the first position of this
interval the digits alternate between $0$ and $2$ in the odd case
and equal $1$ in the even case.
In particular, for $b\in\{1,2\}$ with $m\equiv b\bmod3$,
\[
 w_3(m)\ \ge\ b3^s-d_e(s-1)-C_e-1 .
\]
\end{corollary}
\begin{proof}
Put $l=s-1$, $L=3^l m$, $n=\max(3,d_e)$ and
$\lambda=d_e l+b_e^*$. For $Z=3^t m$ equal to $L$ or $3L$
and $d\in\{0,1\}$, remove the terms $3^t\le j\le Z$ from
\eqref{eq:three-finite-series} at $Z$. The remaining sum,
including its constant term, agrees with $[S_d]_{\le n}(Z)$
up to an error of valuation at least $(n+1)t-O_n(1)$, uniformly
in $m$. Indeed the estimates in the proof of
\eqref{eq:three-asymptotic} for $j<3^t$ and for the formal
truncations at $j\ge3^t$ use no assumption on the weight.
Use these shortened sums in the expression for
$D(3^s m+e)/((-1)^Lg_L)$ via the two shifted rows.
The resulting value differs from $[T_e]_{\le n}(L)$ by a term
of valuation at least $(n+1)l-O_e(1)$. Thus it has valuation
exactly $\lambda$ for large $l$, since the first nonzero term
of $T_e$ has that valuation and each later term of the fixed
truncation has strictly larger valuation.

The coefficients multiplying the removed terms have valuations
at least $-c$. In fact the two shifted rows have integral polynomial
numerators and denominators $q_e(3L),q_{3e}(9L)$ of the same
valuations as their nonzero constant terms for large $l$.
The extra multiplier $W(L)$ is a unit. Since the full normalized
difference vanishes, at least one removed term must satisfy
\[
 v(R_{j,d}(Z))\le\lambda+c,\qquad 3^t\le j\le Z.
\]

To locate the loss, define
\[
 E=\max\big(\{0\}\cup
 \{v(4m-r):1\le r\le j/3^t,\ 4\nmid r\}\big).
\]
In the falling factorial quotient for $R_{j,d}(Z)$, after
extracting $Z^3/4$, count the multiples of each $3^a$.
For $1\le a\le t$ the two counts for $Z-i$ and $4Z-i$ are
exactly $\lfloor(j-1)/3^a\rfloor$ and
$\lfloor(j+d-1)/3^a\rfloor$, respectively. For
$t<a\le\ell_j$ the former count is at least its floor and the
latter is at most its floor plus one. Up to $\ell_j$ this costs
at most $\ell_j-t$ relative to the factorial valuations defining
$c_j$ in \eqref{eq:three-cost}. Above $\ell_j$ at most one
denominator index occurs per layer. If $4\mid i$ the corresponding
factor is absorbed by $Z-i/4$. Otherwise $3^a\mid4Z-i$ forces
$i=3^t r$ with $4\nmid r$ and $a\le t+E$. The further loss is
thus at most $\max(0,t+E-\ell_j)$. In total
\[
 v(R_{j,d}(Z))\ge3t+c_j-\max(\ell_j-t,E).
\]
If the maximum were $\ell_j-t$, the right side would be at
least $3j-4(\ell_j-t)-3\ge3^{t+1}-3$ by the block minimum
calculation above. For large $l$ this exceeds $\lambda+c$.
Hence $E>\ell_j-t\ge0$. A maximizing $r$ satisfies
$r\equiv4m\equiv m\bmod3$ and $r\le j/3^t\le m$. Moreover
\[
 E\ge 3t+c_j-\lambda-c
   \ge 3j-3(\ell_j-t)-3-\lambda-c
   \ge 3^{t+1}r-3\ell_r-3-\lambda-c .
\]
The last step uses $j\ge3^t r$ and monotonicity of
$j-\lfloor\log_3j\rfloor$. Since $t\ge s-1$, this proves
\eqref{eq:deep-ternary-shift}.

Write $m=\sum_{i\ge0}\epsilon_i3^i$ in balanced ternary.
For $\ell_r<a\le E$ put $m_{<a}=\sum_{i<a}\epsilon_i3^i$ and
$z_a=(4m_{<a}-r)/3^a$. This is an integer since $3^a\mid4m-r$.
As $4\nmid r$, $r<3^a$ and $|m_{<a}|\le(3^a-1)/2$, it satisfies
$0<|z_a|<3$ and has the parity of $r$. At every step $a<E$,
\[
 z_{a+1}=(z_a+4\epsilon_a)/3.
\]
If $|z_a|=1$, integrality forces $\epsilon_a=-z_a$, giving
$z_{a+1}=-z_a$. If $|z_a|=2$, it forces $\epsilon_a=z_a/2$,
giving $z_{a+1}=z_a$. For ordinary ternary the incoming carry
is zero or $-1$, by induction from the units position.
A balanced digit $1$ sends carry zero, and $-1$ sends carry $-1$,
regardless of the incoming carry. Thus two successive equal signs
produce ordinary digit $1$ at the second position, while the pairs
$(1,-1)$ and $(-1,1)$ give $2$ and $0$ there, respectively.

The conversion to balanced digits cannot increase signed weight.
It follows that $w_3(m)\ge E-\ell_r-1$. Finally
$r3^s-4\ell_r$ is increasing in $r$ for $s\ge2$, and $r\ge b$,
$\ell_b=0$. This gives the stated weight bound.
\end{proof}

\begin{corollary}[The centre of the ternary progression]
\label{cor:three-centre}
One has $d_0=3$ and $b_0^*=5$. Explicitly, if $s\ge3$, $m\ge1$,
$3\nmid m$ and $w_3(m)\le 3^s-4s-6$, then
\[
 v_3(D(3^s m))=v_3(g_m)+3s+2 .
\]
\end{corollary}
\begin{proof}
Write $l=s-1$, $L=3^lm$, $F(N)=\log U_*(N)$ and
$G(L)=F(4L)-4F(L)=\log W(L)$.
To see that $F$ is odd, put $Q(i)=(1+3i)(1+3i/2)$.
The identity $F(x+1)-F(x)=\log Q(x)$ holds on $\mathbb Z_3$
by continuity from nonnegative integers. Since $Q(-1-i)=Q(i)$,
summing from $-N$ through $-1$ gives $F(-N)=-F(N)$ for
$N\ge1$. This gives the series identity by the identity principle.
In particular $G$ starts in degree at least three. All its odd
coefficients are in $9\mathbb Z_3$, because $F$ has coefficients
in $3\mathbb Z_3$ and $3\mid4^i-4$.

Put $\omega=[L^3]G=60[N^3]F$ and $\sigma=[L^3]S_0$.
The contribution of index $r$ to $\omega$ is
\[
 t_r=60\frac{(-1)^{r+1}3^r(1+2^{-r})}{r}\,h_r,
 \qquad h_r=[N^3]\sum_{i=0}^{N-1}i^r .
\]
In the Bernoulli convention $B_1=-1/2$, the power sum formula
gives $h_1=0$ and $h_r=r(r-1)B_{r-2}/6$ for $r\ge2$.
For example $t_2=-60\cdot9(5/4)/(2\cdot3)=-225/2$,
which reduces to $252$ modulo $729$. The complete list needed is
\[
 \begin{array}{c|rrrrrr}
 r&1&2&3&4&5&6\\\hline
 h_r&0&1/3&-1/2&1/3&0&-1/6\\
 t_r\bmod729&0&252&243&162&0&243
 \end{array}
\]
The bound for $F$ in the proof of Theorem~\ref{thm:three-sparse} gives
$v(t_r)\ge1+r-v(r)-\lfloor\log_3(r+1)\rfloor\ge6$ for $r\ge7$.
Indeed the bound is $7,7,6$ for $7,8,9$. For $r\ge10$ one may
replace $v(r)$ by $\lfloor\log_3(r+1)\rfloor$ and check the
initial point of each block, starting at $10$ and then $3^k-1$
for $k\ge3$. Thus $\omega\equiv900\equiv171\pmod{729}$.
On the other hand,
\[
 \mathcal{C}_{j,0}=-\frac{3^{3j}((j-1)!)^3}{4(3j)!},\qquad
 (\mathcal{C}_{1,0},\mathcal{C}_{2,0},\mathcal{C}_{3,0})\equiv(90,567,243)\pmod{729}.
\]
Here $c_4=10$ and $c_j\ge2j-v(j)\ge j+1$ for $j\ge5$.
Consequently $\sigma\equiv171\pmod{729}$ as well. Since
$T_0=W(L)S_0(3L)-S_0(L)$, its terms below degree three vanish and
\[
 [L^3]T_0=\omega+26\sigma\equiv27\cdot171
       \equiv243\pmod{729}.
\]

We make the remainder estimate explicit. For $Z=3^tm$ with
$t=l$ or $l+1$, the bound for $3^t\le j\le Z$ above gives
\[
 v(R_{j,0}(Z))\ge3^{t+1}-t-4-w_3(m)\ge3l+6
\]
because $w_3(m)\le3^{l+1}-4l-10$. The cubic terms with
$j\ge3^t$, including $j>Z$, also have valuation at least
$3l+6$ since $j\ge9$ and $c_j\ge j+1$. For $j<3^t$ the
summand with $j=1$ is exactly cubic. When $j\ge2$,
$c_j-\ell_j\ge2j-2\ell_j\ge4$, since
$3^{j-1}>j$ for $j\ge2$. The tail after the cubic therefore has
valuation at least $4t+4\ge3l+6$ by the geometric bound above.
This proves
\[
 \frac{a_{3Z}}{(-1)^Zg_Z}\equiv 1+\sigma Z^3\pmod{3^{3l+6}} .
\]
Oddness and the coefficient bound for $G$ give
$v(G(L)-\omega L^3)\ge5l+2\ge3l+6$. For $i\ge2$,
$v(G(L)^i/i!)\ge i(3l+2)-i/2\ge3l+6$. Hence
$W(L)\equiv1+\omega L^3$ at this precision. Substitution for
both $Z=L$ and $Z=3L$ gives
\[
 \frac{D(3^sm)}{(-1)^Lg_L}
 \equiv (\omega+26\sigma)L^3\pmod{3^{3l+6}} .
\]
The right side has valuation $3l+5$, and
$v(g_L)=v(g_m)$ by cancellation of multiples of three.
Adding these valuations yields the formula.
\end{proof}

In particular, for every $s\ge1$ the exact result on powers of three is
\[
 v_3(a_{3^{s+1}}-a_{3^s})=3s+3 .
\]
Indeed $w_3(1)=1$, $v_3(g_1)=v_3(24)=1$, and $3^s-4s-6$
is at least $9$ and increases from $s=3$ onward. For the two
remaining heights the finite sum \eqref{p:eq:Adelta-sum} at
$3,9,27$ gives respectively $3$, $7202523$ and
$158708484355326526545627$. Subtraction gives
\[
 D(3)=3^6\cdot9880,\qquad
 D(9)=3^9\cdot8063226355501017088 .
\]
The two final factors are units at three. Since $D(1)=0$,
the only power of three solving the equality is $3^0$.

\subsection{An exact expansion on all three residue classes}
\label{sec:global-poles}
Here $v=v_3$. We give a single decomposition valid at every positive
integer, with no restriction on digit weight. It separates a restricted
series of fixed valuation from a sum of simple fractions. The latter
have rapidly decreasing coefficients, but their denominators can be
small in the $3$-adic metric. We retain these fractions explicitly.

Write $N=3L+e$ with $e\in\{-1,0,1\}$. For $N>1$ we have $L\ge1$.
Use the following constants and polynomials:
\[
\begin{array}{c|rrrr}
 e & \kappa_e & \mu_e & \epsilon_e & M_e(X)\\\hline
 -1&3&4&2&4X-2\\
  0&3&5&1&1\\
  1&1&3&1&(1+3X)^4
\end{array}
\qquad
 H_e(L)=\frac{M_e(L)D(3L+e)}{(-1)^L g_L L^{\kappa_e}} .
\]
Put $I=\{i\ge1:4\nmid i\}$.

\begin{theorem}[Global decomposition]\label{thm:global-poles}
There is a restricted series $P_e$ over $\mathbb Z_3$ with
$P_e\equiv\epsilon_e3^{\mu_e}\pmod{3^{\mu_e+1}}$ coefficientwise
and there are $C_{i,e}\in\mathbb Z_3$ such that for every $L\ge1$
\begin{equation}\label{eq:global-poles}
 H_e(L)=P_e(L)+\sum_{i\in I}\frac{C_{i,e}}{4L-i}.
\end{equation}
For $i\ge20$ we have $v(C_{i,e})\ge2i$. For $i<20$ the entries
below give $\min(32,v(C_{i,e})-\mu_e)$. A dash stands for $32$,
as do all entries for $i=13,14,15,17,18,19$.
\[
\begin{array}{c|rrrrrrrrr}
 e\backslash i&1&2&3&5&6&7&9&10&11\\\hline
 -1&-&-&2&9&10&18&18&24&28\\
 0&3&4&10&12&18&24&29&29&30\\
 1&7&9&17&17&26&26&-&-&-
\end{array}
\]
\end{theorem}

\begin{proof}
\emph{The fractions and their coefficients.}
For $d\in\{-3,-1,0,1,3\}$ and a positive integer $X$ put
$V_d(X)=a_{3X-d}/((-1)^Xg_X)$. For $a\ge0$ write
$(x)_{\underline a}=\prod_{j=0}^{a-1}(x-j)$, and for $a=-b<0$
use $(x)_{\underline{-b}}=1/\prod_{j=1}^b(x+j)$.
Substitution of $X-j$ for the summation index of
\eqref{p:eq:Adelta-sum} gives
\[
 V_d(X)=\sum_{\lceil d/3\rceil\le j\le X}
 \frac{(-1)^j3^{3j-d}}{(3j-d)!}
 \frac{((X)_{\underline j})^4}{(4X)_{\underline{j+d}}}.
\]
In particular the term at $j=-1$ for $d=-3$ is
$-\prod_{h=1}^4(4X+h)/(X+1)^4$. Since $g_{3L}/g_L=W(L)$,
\begin{equation}\label{eq:all-shift-normalization}
 H_e(L)=\frac{M_e(L)}{L^{\kappa_e}}
 \big(W(L)V_{-3e}(3L)-V_{-e}(L)\big).
\end{equation}

For $j\ge1$ and $j+d\ge1$, remove $X^3$ from the summand. The
remaining rational function is
\[
 F_{j,d}(X)=\frac{(-1)^j3^{3j-d}}{4(3j-d)!}
 \frac{\prod_{h=1}^{j-1}(X-h)^4}{\prod_{h=1}^{j+d-1}(4X-h)}
 =Q_{j,d}(X)+\sum_{i=1}^{j+d-1}\frac{B_{j,i,d}}{4X-i}.
\]
Here $Q_{j,d}$ is the polynomial quotient. Multiplying by $4X-i$
and evaluating at $i/4$ gives
\[
 B_{j,i,d}=\frac{(-1)^{1-d+i}3^{3j-d}
       ((i/4-1)_{\underline{j-1}})^4}
 {4(3j-d)!(i-1)!(j+d-1-i)!}.
\]
If $4\mid i$, then $1\le i/4\le j-1$ in the indicated range,
so the pole is removable. In fact the original summand, evaluated
after cancellation, is zero for integer $X\ge1$ and $j>X$.
The numerator then has a fourth power of the vanishing factor and at most one
factor can cancel. We may thus continue the sum over all $j$.

Polynomial division uses only powers of the unit $4$ in its leading
denominators. All coefficients of $Q_{j,d}$ therefore have valuation
at least $3j-d-v((3j-d)!)\ge (3j-d)/2$. The binomial polynomial
$\binom{x}{h}$ takes values in $\mathbb Z_3$ at $x\in\mathbb Z_3$
by continuity from nonnegative integers. Hence for each pole
\begin{align*}
 v(B_{j,i,d})&\ge 3j-d-v((3j-d)!)+4v((j-1)!)-v((j+d-2)!)\\
 &\ge 3j-d-1-4(1+\lfloor\log_3 j\rfloor)\ge 2j
 \qquad(j\ge20).
\end{align*}
The first inequality also uses the integrality of
$\binom{j+d-2}{i-1}$. The second follows from Legendre's formula
and $s_3(j-1)\le2(1+\lfloor\log_3 j\rfloor)$. For the last,
check $j=20$ and then $j=3^u$ for $u\ge3$, where
$3^u\ge8+4u$ by induction.
At a fixed positive integer $X$ the valuation of a nonzero
$4X-i$ is at most $\log_3(4X+j+3)$ in these sums. These estimates
justify convergence and regrouping. The polynomial quotients
converge in coefficient norm after summation.

Write
\[
 B_{i,d}^*=\sum_{j\ge i+1-d} B_{j,i,d}.
\]
Only $d=-1,0,1$ at $i\ge1$ and $d=-3,0,3$ at $3i\ge3$
will occur in this notation, so the starting indices are positive.
The fractions at $3L$ with denominator $12L-h$ for $3\nmid h$ are
restricted integral series after multiplying by their integral
coefficients, by expansion in $12L/h$. For $h=3i$ the denominator
is $3(4L-i)$. For every restricted integral series $E$, the quotient
$(E(X)-E(i/4))/(4X-i)$ is again restricted integral. Indeed for
each monomial the quotient equals
$\tfrac14\sum_{b=0}^{a-1}X^{a-1-b}(i/4)^b$ at degree $a\ge1$,
and the coefficient norm bound is one. Removing the variable
multipliers of the fractions in \eqref{eq:all-shift-normalization}
therefore gives
\begin{equation}\label{eq:global-residue}
 C_{i,e}=M_e(i/4)(i/4)^{3-\kappa_e}
       \left(9W(i/4)B_{3i,-3e}^*-B_{i,-e}^*\right).
\end{equation}
The factor $9$ comes from $3^3/3$. For $i\ge20$ the smallest
indices in both sums are at least $i$, proving the stated bound.

\emph{The regular part.}
We compute modulo $3^{\mu_e+1}$, discarding only terms divisible
by this power in coefficient norm. We need
\begin{equation}\label{eq:W-small}
 W(X)\equiv1+171X^3+486X^5+405X^6+486X^9\pmod{729}.
\end{equation}
Indeed with $G=\log W$ as in Corollary~\ref{cor:three-centre},
put $T_r(X)=\sum_{h=0}^{X-1}h^r$ as a polynomial. Then
\[
 G=\sum_{r\ge1}\frac{(-1)^{r+1}3^r(1+2^{-r})}{r}
                   (T_r(4X)-4T_r(X)).
\]
The coefficient bound for $\log U_*$ there permits discarding
$r\ge9$, since $r-v(r)-\lfloor\log_3(r+1)\rfloor\ge6$
for $r\ge10$, and the bound is $5$ at $r=9$. At $r=9$ the
linear term cancels and each remaining coefficient gains at least
one from $4^h-4$. Summing $r=1,\ldots,8$ by the triangular rule
below gives $171X^3+486X^5$ modulo $729$. Exponentiating through
$G^3/6$ gives \eqref{eq:W-small}, since $v(G)\ge2$ coefficientwise.

For $e=0$ the polynomial quotients at $j=1,2,3$ are, modulo $729$,
\[
 90,\quad 567+486X^2+405X^3,\quad 243+486X^6.
\]
For example $F_{1,0}=-9/8$ and
$F_{2,0}=81(X-1)^4/(320(4X-1))$. The displayed quotients follow
by division by $4X-h$ in turn. The fractions at $j=2,3$ have
coefficients of valuation at least eight by the formula for
$B_{j,i,d}$. For $j\ge4$ both the quotient and the fraction
coefficients are divisible by $729$, by the bounds above
(the finite inequalities for $j<20$ are specified below).
Writing $Q$ for the sum of the three displayed polynomials gives
\[
 P_0(X)\equiv (W(X)-1)/X^3+27W(X)Q(3X)-Q(X)
          \equiv243\pmod{729}.
\]

For $e=1$ the factor $(1+3X)^4$ clears the denominator of the
term at $j=-1$. At $X$ only $j=0,1$ are needed modulo $81$,
and at $3X$ only $j=-1,0$. Indeed, at $X$ the polynomial and
fraction bounds apply from $j=2$ onward. At $3X$ the terms
$j=1,2,3$ each have $(3X)^4$ in their numerator with an integral
remaining coefficient, and the bounds apply from $j=4$ onward.
The constant terms cancel before division by $X$, giving
\begin{align*}
 XP_1(X)&\equiv W(X)\left(-\prod_{h=1}^4(12X+h)
  +\tfrac{27}{6}(1+3X)^4\prod_{h=1}^3(12X+h)\right)\\
 &\quad -(1+3X)^4\left(3(4X+1)-\tfrac{81}{24}X^4\right)
 \equiv27X\pmod{81}.
\end{align*}

For $e=-1$ first omit the factor $4X-2$. At both arguments only
$j=1,2$ matter modulo $243$. The quotient $Q_{1,1}$ vanishes
and $Q_{2,1}\equiv81X^2+162X+81$. Both quotients at $3X$ vanish
after multiplication by $27$. The coefficients for $d=1$ are
$B_{1,1,1}\equiv90$, $B_{2,1,1}\equiv0$ and
$B_{2,2,1}\equiv81$. For $d=3$ we have
\[
 (B_{1,i,3})_{i=1}^3=(-1/8,1/4,-1/8),\qquad
 (B_{2,i,3})_{i=1}^4=(-243/4096,9/256,-9/4096,0).
\]
The denominators at $12X-1$ and $12X-2$ thus contribute
\[
 27W(X)\left(\frac{-1/8}{12X-1}+\frac{1/4}{12X-2}\right)
 \equiv81X\pmod{243},
\]
by expanding through the linear term. At $4X-1$ the numerator
after combining the two arguments is congruent to
$90W(X)+162W(X)-90\equiv81(X^3-1)$ modulo $243$.
Its value at $1/4$ vanishes at this precision, and its regular
quotient is $81(X^2+X+1)$ modulo $243$. Thus the regular terms
sum to $81X+81(X^2+X+1)-Q_{2,1}\equiv0$. Multiplication by
$4X-2$ cancels the remaining term $-81/(4X-2)$ and leaves
$P_{-1}\equiv162\pmod{243}$.

\emph{Finite arithmetic for the table.}
For clarity, the following rules specify all remaining operations.
For the small tail bounds above substitute
$v(n!)=\sum_{a\ge1}\lfloor n/3^a\rfloor$ in the two bounds for
$Q$ and $B$ before their simplification. For $j\le19$ the minima
of the bounds on the indicated tails are as follows, with no
additional scaling at the second argument included:
\[
\begin{array}{c|rrrrr}
d&0&-1&-3&1&3\\
\text{first }j&4&2&4&3&3\\\hline
\text{quotient}&7&5&9&6&4\\
\text{fractions}&11&6&14&6&3
\end{array}
\]
For the residue table use \eqref{eq:global-residue} modulo $3^{37}$.
Cut the $B$ sums after $j=19$, since the discarded valuations
are at least $40$. Compute $T_r(X)=\sum_{h=1}^{r+1}t_hX^h$ by
\[
 t_{a+1}=\frac{\mathbf1_{\{a=r\}}-
           \sum_{h=a+2}^{r+1}\binom ha t_h}{a+1}
           \quad(a=r,r-1,\ldots,0)
\]
from $T_r(X+1)-T_r(X)=X^r$. Sum $G$ through $r=80$ and
$W=\sum G^b/b!$ through $b=50$. These cutoffs suffice even
modulo $3^{70}$, since for $r\ge81$ one has
$r-2\lfloor\log_3(r+1)\rfloor\ge70$ and
$2b-v(b!)\ge3b/2$. All rational operations precede modular
reduction of unit denominators. For each $i,e$ divide
\eqref{eq:global-residue} by $3^{\mu_e}$, then count successive
factors of three through $32$. For instance $C_{1,0}$ has valuation
eight from $B_{2,1,0}=6561/81920$, with every other contribution
of higher valuation. The calculation is reproduced by
\texttt{r4\_poles.py}.
\end{proof}

The ternary valuation formula in \cite[Theorem~5.5]{CompanionBinary}
distinguishes one residue at the first possible cancellation, with a
second family of exceptional congruences. We refine both precisions.
At fixed height the exponent of the first congruence can be increased
by a quantity proportional to that height's power of three, even if
the second family is kept at the original precision.

\begin{corollary}\label{cor:ternary-filter}
Suppose $n>1$ and $D(n)=0$. Write $n=3^s m$ with $3\nmid m$.
Then
\[
 3^{3^s}<4m,\qquad 3^s+s<\log_3(4n).
\]
More precisely, for $s\ge1$ put $d=3^s$, $t=d/3$, and let
$b\in\{1,2\}$ be the residue of $m$ modulo three. Define
\[
 k_b=bt+1,\qquad L_1=d,\qquad L_2=2d-1-\mathbf1_{\{s=1\}},
 \qquad j_1=7,\quad j_2=5 .
\]
Let $s_3(j)$ be the ordinary ternary digit sum and put
\[
 K_t(j)=3jt+1-s_3(j)-\lfloor\log_3(j+1)\rfloor .
\]
Then $3^{L_b}<4m$. There is a unit $u_{s,b}\in\mathbb Z_3$
depending only on $s,b$, computable to every precision, with
\[
 u_{s,b}\equiv \big(b\,k_b/3^{v_3(k_b)}\big)^{-1}\pmod3.
\]
For every $1\le r\le K_t(j_b)-1$, at least one of the following holds:
\begin{align*}
 &4m\equiv b+u_{s,b}3^{L_b}\pmod{3^{L_b+r}},\\
 &4m\equiv j\pmod{3^{K_t(j)+1-r}}\quad
   \text{for some } j_b\le j<4m,\quad j\equiv b\pmod3,\quad4\nmid j .
\end{align*}
In particular, if no integer $j$ as in the second line satisfies
$4m\equiv j\bmod 3^{2jt}$, then the first line holds with
$r=j_bt-2$.
\end{corollary}

At $r=1$ the secondary exponent is $K_t(j)>2jt$.
At the original secondary threshold the first congruence gains
$j_bt-3$ digits.
\begin{proof}[Proof of Corollary~\ref{cor:ternary-filter}]
Write $v=v_3$ and $\langle z\rangle=z/3^{v(z)}$ for $z\ne0$.
For $s=0$ the first inequality follows from $3<4m$. Let $s\ge1$
and put $l=s-1$, $t=3^l$, $L=tm$. Use the branch $e=0$ of
\eqref{eq:global-poles}. Set $\lambda_i=v(C_{i,0})-5$, with
$v(0)=+\infty$. We need the following two facts:
\begin{align}
 \lambda_{tj}&\ge l+K_t(j)
   &&(3\nmid j,\ 4\nmid j),\label{eq:tfilter-lower}\\
 \lambda_{tb}&=l+L_b,\qquad
 \langle C_{tb,0}\rangle\equiv
       -(b\langle k_b\rangle)^{-1}\pmod3
   &&(b=1,2).\label{eq:tfilter-lead}
\end{align}

\emph{A lower bound for all secondary terms.}
For $i=tj$ and $h\ge0$, write $B(h)=B_{i+1+h,i,0}$ in the
notation of Theorem~\ref{thm:global-poles}. The $i$th factor in
$\prod_{a=1}^{i+h}(i/4-a)$ is $-3i/4$. The preceding $i-1$
factors and the subsequent $h$ factors have products divisible
by $(i-1)!$ and $h!$, respectively, by the binomial polynomial
argument in that theorem. Therefore
\[
 v\left(\prod_{a=1}^{i+h}(i/4-a)\right)\ge v(i!)+1+v(h!).
\]
Using $v((3x)!)=x+v(x!)$ and $v(i)=l$, we obtain
\begin{align*}
 v(B(h))
 &\ge 2(i+1+h)-v((i+1+h)!)+4v(i!)+4+4v(h!)\\
 &\hspace{26mm}{}-v((i-1)!)-v(h!)\\
 &=3i+6-s_3(j)+l+2h+3v(h!)
       -v\big((i+1+h)!/i!\big).
\end{align*}
The equality uses $2v(i!)=i-s_3(i)$ and $s_3(i)=s_3(j)$.
In the last term remove $(h+1)!$. The remaining binomial
coefficient $\binom{i+1+h}{h+1}$ has valuation at most
$\lfloor\log_3(j+h+1)\rfloor$. Indeed the summands in Legendre's
formula for the binomial coefficient are zero at powers $3^a$
with $a\le l$ because $t\mid i$. They are at most one at each
larger power and vanish for $3^a>t(j+1+h)$ since $i+1+h\le t(j+1+h)$.
Now $v((h+1)!)\le h/2$ and
$\lfloor\log_3(j+h+1)\rfloor\le\lfloor\log_3(j+1)\rfloor+h$,
by increasing the argument one unit at a time. Hence
\[
 v(B(h))\ge5+l+K_t(j)+h/2 .
\]
For the other term in \eqref{eq:global-residue}, the same estimate
at $3i$ increases $l$ by one and $K_t(j)$ by $6i$.
The prefactor $9W(i/4)$ has valuation two. This proves
\eqref{eq:tfilter-lower}.

\smallskip\noindent\emph{The primary term.}
For $i=bt$, $b=1,2$, the product bound at $h=0$ is exact.
For $1\le a<i$ with $t\nmid a$ we have $v(i/4-a)=v(a)$.
The only additional possibility is $b=2$, $a=t$, for which
$i/4-a=-t/2$ also has valuation $v(a)$. Consequently
\[
 v(B(0))=3i+6-b+l-v(i+1)=5+l+L_b.
\]
When $b=1$ we have $K_t(1)=L_1$ and the estimate with $h/2$
excludes all higher terms from this precision. For $b=2$ the
difference $L_2-K_t(2)$ is zero if $t=1$ and one otherwise.
In the latter case $h\ge3$ suffices in the estimate above.
For $h=1,2$ with $t\ge3$, division by the first term gives
\[
 v(B(h)/B(0))\ge 2h+3v(h!)
             -v\big((i+1+h)!/(i+1)!\big)>0 .
\]
Indeed $i+2$ is a unit and $v(i+3)\le2$ for $i=2\cdot3^l$,
$l\ge1$. The term at $3i$ has strictly higher valuation as well.
All factors from the fourth power in $B(0)$ have unit part whose
fourth power is one modulo three. For $x\ge1$ one has
$\langle(3x)!\rangle\equiv(-1)^x\langle x!\rangle\bmod3$
by removing the multiples of three. Thus
\[
 \langle B(0)\rangle\equiv
 \frac{(-1)^{i+1}}{\langle(3i+3)!\rangle\langle(i-1)!\rangle}
 \equiv \frac1{\langle i\rangle\langle i+1\rangle}
 =\frac1{b\langle k_b\rangle}\pmod3 .
\]
The minus sign in \eqref{eq:global-residue} proves
\eqref{eq:tfilter-lead}.

\smallskip\noindent\emph{Separating one pole and lifting its unit.}
The set $I$ of pole indices is that of Theorem~\ref{thm:global-poles}.
Put $i_0=bt$ and $q=l+L_b$. All $i\in I$ satisfy
$\lambda_i>v(i)$ by the table and the tail bound of that theorem.
For indices $i\not\equiv i_0\bmod 3t$ we have
\[
 v(4L-i)=v(i_0-i)=\min(l,v(i)).
\]
Indeed $4L\equiv i_0\bmod 3t$, and the excluded congruence
prevents cancellation at degree $l$. Every such term divided by
$3^5$ therefore has strictly positive valuation. The other indices
apart from $i_0$ are $i=tj$ with $j\equiv b\bmod3$, $4\nmid j$
and $j\ge j_b$, since $4$ is excluded. For these,
\[
 v\left(\frac{C_{tj,0}}{3^5(4L-tj)}\right)
 \ge K_t(j)-v(4m-j).
\]
Suppose the second alternative of the corollary fails for a given
$r$. This last bound is at least $r$ for $j<4m$. The same holds
for $j>4m$. In fact
\[
 K_t(j+1)-K_t(j)\ge 3t-2\ge1
\]
since the digit sum increases by at most one and the logarithmic
floor does likewise. Thus $K_t(j)+1-r\ge j-j_b+2$, and
$3^{j-j_b+2}>j$ by induction from $j=j_b\le7$.
Equality $j=4m$ is impossible. These estimates and the fact that
$P_0/3^5$ is one modulo three show that a zero requires
$v(4L-i_0)=q$. Otherwise either the regular term or the pole at
$i_0$ alone has minimum valuation.

Put $x(U)=(i_0+3^q U)/4$ and form
\[
 F(U)=\frac{C_{i_0,0}}{3^{5+q}}+
 U\left(\frac{P_0(x(U))}{3^5}
      +\sum_{\substack{i\in I\\ i\not\equiv i_0\bmod 3t}}
       \frac{C_{i,0}}{3^5(4x(U)-i)}\right).
\]
This is a restricted integral series. In each denominator factor
out $i_0-i$, whose valuation is at most $l<q$, then expand the
reciprocal of $1+3^q U/(i_0-i)$ geometrically. The resulting
series has coefficient valuations at least
$\lambda_i-v(i_0-i)\ge1$ after including its numerator, and
these lower bounds tend to infinity. By \eqref{eq:tfilter-lead},
\[
 F(U)\equiv U-(b\langle k_b\rangle)^{-1}\pmod3
\]
coefficientwise. Its first zero digit is fixed. For $a\ge1$,
expansion of each power gives
$F(u+3^az)\equiv F(u)+3^az\bmod 3^{a+1}$.
Hence from a zero $u$ modulo $3^a$ the unique next digit is
$-F(u)/3^a\bmod3$. This computes the unit $u_{s,b}$ by successive
lifts. Every step needs only finitely many coefficients by the
convergence bounds of Theorem~\ref{thm:global-poles}.
At $U=(4L-i_0)/3^q$, the omitted terms are divisible by $3^r$
after normalization. Thus $H_0(L)=0$ forces $F(U)\equiv0\bmod3^r$
and the first alternative follows.

Finally we check the thresholds. At $j_b$ one has
$K_t(j_b)-2j_bt=j_bt-3$ since $s_3(5)=s_3(7)=3$. For the
remaining admissible $j$ one has $j\ge9$, as $8$ is a multiple
of four. Put $a=\lfloor\log_3(j+1)\rfloor$. Then
\[
 j+1-s_3(j)-a\ge4 .
\]
For $j=9,10$ the digit sums are $1,2$. For $j\ge11$ use
$s_3(j)\le2a+2$. The resulting lower bound $j-3a-1$
is at least four if $a=2$, and for $a\ge3$ it is at least
$3^a-3a-2\ge4$. Adding $(t-1)j$ yields
$K_t(j)-2jt\ge j_bt-3$ throughout. Thus $r=j_bt-2$
is admissible and $K_t(j)+1-r\ge2jt$.
At $r=1$ the first alternative gives $4m>3^{L_b}$ because
$4m-b>0$ is divisible by $3^{L_b}$. In the second alternative
$4m>3^{K_t(j)}$ with $K_t(j)>2jt>L_b$. The remaining two
inequalities follow from $L_b\ge3^s$ and
$\log_3(4n)=s+\log_3(4m)$.
\end{proof}

\begin{corollary}[A congruence test without a weight hypothesis]
\label{cor:global-pole-test}
For each $e$ put
$I_e=\{i\in I:i<20,\ v(C_{i,e})-\mu_e<32\}$.
These are the indices with explicit numerical entries in the
corresponding row of Theorem~\ref{thm:global-poles}. Let
$q_{i,e}$ be the corresponding entry for $i\in I_e$,
put $q_{i,e}=32$ on the other indices of $I$ below $20$,
and put $q_{i,e}=2i-\mu_e$ for $i\in I$ above $20$.
The integer $20$ is absent from $I$.
If $v(4L-i)<q_{i,e}$ for every $i\in I$, then
\begin{equation}\label{eq:valuation-no-weight}
 v(D(3L+e))=v(g_L)+\kappa_ev(L)-v(M_e(L))+\mu_e .
\end{equation}
More sharply, any solution $N=3L+e>1$ must satisfy at least
one of the following conditions:
\begin{enumerate}
\item For some $i\in I\setminus I_e$ with $i<4L$,
\[
 v(4L-i)\ge q_{i,e}-14 .
\]
\item For some $i\in I_e$, writing $q=q_{i,e}$,
\[
 4L\equiv i+3^q y_{i,e}\pmod{3^{q+15}},
\]
where the representatives $y_{i,e}$ are listed below.
\end{enumerate}
\[
\begin{array}{r|rrr}
 i & e=-1 & e=0 & e=1\\\hline
 1 & - &6022301&12081839\\
 2 & - &10010204&6770171\\
 3 &1468886&924157&3765008\\
 5 &13766168&4390561&13220233\\
 6 &12810878&5936441&12147718\\
 7 &1458184&11964734&11452553\\
 9 &302378&5858320&-\\
 10&6813460&1774775&-\\
 11&3276914&11019617&-
\end{array}
\]
For each $e$ the union of the two sets of allowed $L$ has upper
natural density less than $3\cdot10^{-8}$.
\end{corollary}
\begin{proof}
When all fractions in \eqref{eq:global-poles} have valuation
strictly larger than $\mu_e$, the regular part determines the
valuation, proving \eqref{eq:valuation-no-weight}.
Suppose the first condition fails. If $i>4L$ then
$v(4L-i)\le\log_3 i<q_{i,e}-14$ for $i\notin I_e$.
Thus every fraction outside $I_e$ has valuation at least $\mu_e+15$.
For a zero there must be some $i\in I_e$ with $v(4L-i)\ge q_{i,e}$.
It is unique since $v(i-j)<\min(q_{i,e},q_{j,e})$ for distinct
$i,j\in I_e$. Indeed all differences have absolute value at most
ten and the only entry of size two occurs at $i=3$ for $e=-1$,
where no difference is a multiple of nine.
For every other $j\in I_e$ we have $v(4L-j)=v(i-j)<q_{j,e}$.
If $v(4L-i)>q_{i,e}$, the $i$th fraction alone would have
valuation below $\mu_e$, also impossible. We must have equality.

Put $q=q_{i,e}$, $x=(i+3^q y)/4$ and define
\[
 f(y)=\frac{C_{i,e}}{3^{q+\mu_e}}+
 \frac{y}{3^{\mu_e}}\left(P_e(x)+
    \sum_{j\in I_e\setminus\{i\}}\frac{C_{j,e}}{4x-j}\right).
\]
This is a restricted integral series, since for each $j$ the
denominator is $(i-j)(1+3^qy/(i-j))$ and the second factor
has a convergent geometric inverse. Coefficientwise,
$f(y)\equiv C_{i,e}/3^{q+\mu_e}+\epsilon_e y\pmod3$.
We need $f(y)\equiv0\pmod{3^{15}}$ for the unit $y=(4L-i)/3^q$.
The residue modulo three is forced. Given a zero $y_b$ modulo
$3^b$ with $b\ge1$, expansion of each monomial gives
\[
 f(y_b+3^b u)\equiv f(y_b)+3^b\epsilon_e u\pmod{3^{b+1}} .
\]
Thus there is exactly one lift, obtained by taking
$y_{b+1}\equiv y_b-\epsilon_e f(y_b)\pmod{3^{b+1}}$,
since $\epsilon_e^2\equiv1\pmod3$.

Here are details for evaluating the lift with the finite sums in
\texttt{r4\_poles.py}. Start at the least positive solution modulo
three and always take the least nonnegative representative.
At the rational argument $x=(i+3^q y_b)/4$ compute
$y_b H_e(x)/3^{\mu_e}$ by \eqref{eq:all-shift-normalization},
retaining $j\le19$ in the formulas for $V$ and using $W$ modulo
$3^{70}$. At an integer $x$ omit the terms beyond the upper
limits of the original sums. This procedure gives $f(y_b)$
modulo $3^{15}$. To verify it, first decompose the truncated
expression as in Theorem~\ref{thm:global-poles}. The omitted
quotients have valuation at least $29$. For $20\le j\le24$,
the first factorial bound on $B_{j,i,d}$ gives the following
minima over $d=-3,-1,0,1,3$, respectively at the five indices:
\[
 53,\quad 55,\quad 60,\quad61,\quad63.
\]
For $j\ge25$ the simplified bound is at least $59$. Thus at any
primary fraction the largest possible loss $\mu_e+q\le35$
leaves at least $18$ digits. There is no further loss of
$3v(x)$, since the factor $X^3$ has already been removed from
each $F_{j,d}$. For instance at $i=3$, $e=-1$, $q=2$,
one has $v(x)=1$ but the entire fraction loss after normalization
is $4+2=6$. All nonprimary fractions present in the truncated
expression have indices below $20$. Their denominators have
valuation $v(i-j)\le2$, since for $q=2$ the only possible
collision at $j=12$ is removable. Hence their normalized
contribution vanishes to the required precision. Finally
$v(x)=v(i)\le2$ and the precision for $W$ covers these same
losses. Fourteen successive lifts give the displayed table.

For $L\le X$ only $O(1+\log X)$ indices in the first condition
can occur, because $3^{q_{i,e}-14}\le4X$ there.
Each progression of modulus $3^u$ contributes at most
$X/3^u+1$ integers. Dividing by $X$ and taking the upper limit
therefore gives the bound
\[
 \sum_{i\in I_e}3^{-q_{i,e}-15}
 + (15-|I_e|)3^{-18}
 +\frac98\,3^{-40+\mu_e+14}.
\]
Here $15$ counts the members of $I$ below $20$ and the final
term bounds the geometric tail starting at $20$. Substitution
gives upper bounds $2.85,1.91,2.33$ times $10^{-8}$ in increasing
order of $e$. These are densities of the arithmetic covers.
They do not assert that an allowed progression contains a zero.
\end{proof}

\begin{theorem}[Separation at arbitrary precision]\label{thm:pole-isometry}
Fix $e$ and put $\lambda_i=v(C_{i,e})-\mu_e$ and
$h_i(L)=v(4L-i)$ for $i\in I$, allowing $\lambda_i=+\infty$.
Every positive integral $L$ with $D(3L+e)=0$ has a least index
$i$ such that $h_i(L)\ge\lambda_i$. For each fixed such $i$ there
is at most one solution unless a second index $j$ occurs with
\begin{equation}\label{eq:pole-secondary}
 j\ge i+3^{\lambda_i},\qquad
 2h_j(L)\ge \lambda_i+\lambda_j .
\end{equation}
More precisely, the solutions with this least index $i$ and no
such $j$ lie in at most one residue class modulo $3^{\lambda_i+b}$
for each $b\ge1$. These classes can be computed by successive
finite tests, with an empty class allowed.
\end{theorem}
\begin{proof}
The existence of $i$ follows from \eqref{eq:global-poles}, since
otherwise the constant valuation of $P_e$ would prevail. For every
index $j$ with finite $\lambda_j$ the bounds give $3^{\lambda_j}>j$.
If $j>i$ also satisfies $h_j(L)\ge\lambda_j$, then
$v(j-i)\ge\min(\lambda_i,\lambda_j)$. Since $j-i<3^{\lambda_j}$,
necessarily $\lambda_i<\lambda_j$ and
$j-i\ge3^{\lambda_i}$. This implies \eqref{eq:pole-secondary}.
Thus in its absence all other indices satisfy $h_j(L)<\lambda_j$,
and $h_i(L)=\lambda_i$ because a strict inequality in the other
direction would give a single term of uniquely lowest valuation.

Write $q=\lambda_i$ and $L=(i+3^q y)/4$ for a unit $y$.
For $j\ne i$ set $d_j=v(i-j)$. If $h_j(L)>d_j$, then
$d_j=q$ by subtraction. This forces $j>i$, since $i<3^q$.
In this case the absence of \eqref{eq:pole-secondary} gives
$2h_j(L)<q+\lambda_j$. If instead $h_j(L)\le d_j$, then
$2h_j(L)<d_j+\lambda_j$ follows from $h_j(L)<\lambda_j$.
In both cases
\[
 2h_j(L)<d_j+\lambda_j .
\]
For two such arguments $y,y'$ with corresponding integers $L,L'$,
the $j$th term of $3^{-\mu_e}yH_e(L)$ changes by
\[
 3^{-\mu_e}C_{j,e}
 \frac{(i-j)(y-y')}{(4L-j)(4L'-j)} .
\]
Its valuation exceeds $v(y-y')$ by the preceding inequalities
at the two arguments. The $i$th term is constant. In the regular
part the difference is $\epsilon_e(y-y')$ modulo
$3(y-y')\mathbb Z_3$ by the coefficientwise bound and the
identity for differences of powers. Passing to the convergent
sum gives
\[
 3^{-\mu_e}\big(yH_e(L)-y'H_e(L')\big)
   \equiv\epsilon_e(y-y')\pmod{3(y-y')\mathbb Z_3}.
\]
Two zeros force $y=y'$.

To compute the possible digits, the first is determined by
$C_{i,e}/3^{q+\mu_e}+\epsilon_e y\equiv0\pmod3$.
Suppose $y\bmod 3^b$ is known. To evaluate the normalized
expression through precision $b+1$ it suffices to test the finitely
many $j\ne i$ whose lower bound on $\lambda_j$ is at most $q+2b$.
Indeed if $h_j(L)\le q$ then $\lambda_j>q+2b$ suffices to
discard the term. If $h_j(L)>q$ then $d_j=q$ and
$\lambda_j-h_j(L)>(\lambda_j-q)/2$ gives the same conclusion.
For a tested $j$ the denominator $i-j+3^q y$ is known modulo
$3^{q+b}$. If it vanishes at this precision then
$h_j(L)\ge q+b>q$ and $\lambda_j-h_j(L)>h_j(L)-q\ge b$,
so this term can again be discarded. Otherwise $h_j(L)$
is determined. Failure of either necessary strict inequality
above rules out this class. On the surviving class the displayed
difference formula shows that substituting the known representative
changes the normalized $j$th term by a multiple of $3^{b+1}$.
The regular part, after subtracting $\epsilon_e y$, has the
same property. Its coefficients to any fixed precision are given
by the convergent polynomial divisions and geometric expansions
in Theorem~\ref{thm:global-poles}. Thus the next digit enters
only through $\epsilon_e y$, giving the unique lift whenever a
solution survives. The procedure neither proves that a surviving
$3$-adic limit is a positive integer nor excludes the double
concentrations in \eqref{eq:pole-secondary}.
\end{proof}

\begin{theorem}[Separation by divided differences]\label{thm:pole-orders}
Keep $e$ fixed and use the notation of Theorem~\ref{thm:pole-isometry}.
For $r\ge2$ assign to $i\in I$ the score
\[
 S_{r,i}(L)=r h_i(L)-\lambda_i .
\]
An infinite $\lambda_i$ gives score $-\infty$. For each pair
$(r,i)$ at most $r-1$ distinct integral zeros $L\ge1$ of $H_e$
have $i$ as the unique maximizer of $S_{r,j}(L)$ over $j\in I$.

Every integral zero has a unique maximizer at some finite order.
If the first such order is $r>2$, then for $2\le b<r$ the
maximizers at order $b$ include a pair $i_b<j_b$ with
\[
 h_{i_b}(L)=v(j_b-i_b),\quad
 j_b\ge i_b+3^{h_{i_b}(L)},\quad
 b\big(h_{j_b}(L)-h_{i_b}(L)\big)=\lambda_{j_b}-\lambda_{i_b}.
\]
The pairs can be chosen with $j_b\le i_{b+1}$ whenever
$b+1<r$. In particular, even among the zeros satisfying
\eqref{eq:pole-secondary}, at most one can have any specified
strict maximum at order two.
\end{theorem}
\begin{proof}
For fixed $L$ and $b$, $h_i(L)\le\log_3(4L+i)$ and
$\lambda_i\ge2i-\mu_e$ for $i>20$, so the scores tend to
$-\infty$. At a zero, some $h_i\ge\lambda_i\ge2$ with
$\lambda_i$ finite. Thus the maximum is attained and positive.

Suppose $L_1,\ldots,L_r$ are distinct zeros with the same strict
maximizer $i$ at order $r$. Apply the divided difference
\[
 [L_1,\ldots,L_r]f=
 \sum_{a=1}^r\frac{f(L_a)}{\prod_{c\ne a}(L_a-L_c)}
\]
to $3^{-\mu_e}H_e$. The regular part contributes a multiple of
three. Indeed the divided difference of $X^t$ is zero for $t<r-1$
and is the sum of the monomials
$L_1^{u_1}\cdots L_r^{u_r}$ with $\sum u_a=t-r+1$ otherwise.
Both identities follow by expanding the partial fraction identity
\[
 \sum_{a=1}^r
 \frac{1}{(1-L_a z)\prod_{c\ne a}(L_a-L_c)}
   =\frac{z^{r-1}}{\prod_{a=1}^r(1-L_a z)}
\]
at zero. Thus the constant in $3^{-\mu_e}P_e$ disappears and
the remaining coefficients are divisible by three. Substituting
$z=4/j$ in the same identity and multiplying by $-1/j$ gives
\[
 [L_1,\ldots,L_r]\frac{1}{4X-j}
   =\frac{(-4)^{r-1}}{\prod_{a=1}^r(4L_a-j)}.
\]
The $j$th fraction therefore contributes valuation
$\lambda_j-\sum_a h_j(L_a)=-r^{-1}\sum_a S_{r,j}(L_a)$.
The finite linear combination commutes with the convergent
series of Theorem~\ref{thm:global-poles}. The contribution at
$i$ has strictly negative valuation and every other contribution
has strictly greater valuation. Their sum cannot be zero, whereas
all the $H_e(L_a)$ vanish. This proves the bound.

Fix one zero $L$. If $i$ maximizes at order $b$ and $j$ at order
$b+1$, then
\[
 b(h_j-h_i)\le\lambda_j-\lambda_i\le(b+1)(h_j-h_i),
\]
where the argument $L$ is suppressed. Hence $h_j\ge h_i$.
At order two each maximizing height $h$ is at least two, since
$2h>\lambda_i\ge2$. We show inductively that, as long as all
previous orders beginning at two have ties, each maximizing
height $h=h_i$ at order $b$ satisfies $h\ge b$ and $3^h>i$.
Given $h\ge b$, the latter inequality follows for $i>20$ from
$2i-5\le\lambda_i<bh\le h^2$ and
$(h^2+5)/2<3^h$ for $h\ge2$. The last inequality follows at
$h=2$ and persists on increasing $h$ since
$(h+1)^2+5<3(h^2+5)$. For $i<20$ use $3^h\ge27$ if $h\ge3$.
If $h=2$ then $b=2$, and the table with $\lambda_i<4$ leaves
only $i=1$ or $3$.

For distinct maximizing indices $i<j$ at this order we have
$0<j-i<3^{h_j}$. Since $3^{h_j}\mid4L-j$, subtraction gives
$h_i=v(j-i)<h_j$. This proves the gap and the strict height
increase. Equality of scores gives the third formula. At any
tied order take the least and greatest maximizing indices
$i_b,j_b$. The next order has minimum maximizing height at least
$h_{j_b}\ge b+1$, proving the induction. In addition, two indices
with $3^{h_i}>i$ and $3^{h_j}>j$ are ordered by their heights
by the same subtraction argument. Thus $j_b\le i_{b+1}$ at
consecutive ties. Finally any such index has $i<4L$, since for
$i>4L$ one would have $3^{h_i}\le i-4L<i$. An infinite chain of
ties would yield infinitely many strictly increasing indices
below $4L$, which is impossible.
\end{proof}

This separation leaves an arithmetic question for each possible
maximizing index. The bounds on the number of solutions in a class
do not show that the class is empty.

\section{Simultaneous tests and bounds on prefixes}
\subsection{A simultaneous ternary test at every precision}
\label{sec:ternary-cover}
A fixed truncation in Theorem~\ref{thm:global-poles} retains only
finitely many poles. In order to raise the precision, we must allow
the poles to approach one another. We now account for every collision
simultaneously, without requiring a unique dominant term at order two.

Write $v=v_3$. Fix $e\in\{-1,0,1\}$, put
$A=3^{-\mu_e}P_e$, $c_i=3^{-\mu_e}C_{i,e}$ and recall that
$\lambda_i=v(c_i)$. Thus $A\equiv\epsilon_e\pmod3$
coefficientwise. For an integer $T\ge20$ set
\begin{align*}
 I(T)&=\{1\le i\le T:4\nmid i\},&
 M(T)&=T-\lfloor T/4\rfloor,\\
 Q_T(X)&=\prod_{i\in I(T)}(4X-i),&
 F_T(X)&=A(X)+\sum_{i\in I(T)}\frac{c_i}{4X-i},\\
 G_T(X)&=Q_T(X)F_T(X).
\end{align*}
The product $G_T$ is restricted integral, with reduction
$\epsilon_e Q_T$ of degree $M(T)$. Define integers $d_3=20$ and
$d_{u+1}=2^{d_u}$ for $u\ge3$.

\begin{theorem}[Effective covers at all depths]\label{thm:ternary-cover}
Choose a depth $k\ge1$, an integer $r\ge3$ and a cutoff
\[
 \max\{20,\lceil(rk+5)/2\rceil\}\le T<\min\{3^{d_r},3^{k+2}\}.
\]
Put $K=(r-1)k$. One can compute a set $\mathcal R_{e,k,T}$ of
at most $M(T)$ residue classes modulo $3^k$ with the following
property. For every $L\ge1$, if
\[
 v(H_e(L))\ge\mu_e+K,
\]
then $L\bmod 3^k$ belongs to $\mathcal R_{e,k,T}$ or
\begin{equation}\label{eq:ternary-remote-tail}
 v(4L-i)\ge 2i-\mu_e-K+1
 \qquad\text{for some }i\in I,\quad T<i<4L .
\end{equation}
In particular, this applies to all zeros of $D(3L+e)$.
The alternative \eqref{eq:ternary-remote-tail} is impossible
for $L<3^k$. For unrestricted $L$ the union of the two covers
has upper natural density at most
\[
 \left(M(T)+\frac1{24}\right)3^{-k}.
\]
With the least admissible $r$ and then the least admissible $T$,
one has $T=O(k(1+\log^* k))$, where $\log^*$ counts iterations
of the binary logarithm needed to reach a value at most one.
In particular one may take $r=3$ whenever
$\max\{20,\lceil(3k+5)/2\rceil\}<3^{20}$.
\end{theorem}

\begin{proof}
\emph{The omitted fractions.}
If $i>T$, the bound $\lambda_i\ge2i-\mu_e$ shows that
$c_i/(4L-i)$ has valuation at least $K$ unless the displayed
inequality in \eqref{eq:ternary-remote-tail} holds. Its right hand
side is at least $k+3+2(i-T-1)$. If $i\ge4L$, then $i\ne4L$
and $v(4L-i)\le\log_3 i$. Since $T<3^{k+2}$, $\log_3(T+1)\le k+2$ and
$\log_3(i+1)-\log_3 i<1$, so the inequality cannot hold at
$i\ge4L$. If $i<4L$ and $L<3^k$ then
$v(4L-i)\le k+1$, also impossible. Thus unless the tail
alternative occurs, $v(F_T(L))\ge K$.
For $L\le X$, only $O(1+\log X)$ indices can meet
\eqref{eq:ternary-remote-tail}, since
$3^{2i-\mu_e-K+1}\le4X$ for any such index. Counting each
progression by its length divided by its modulus plus one and
taking the upper limit gives a tail density at most
$\sum_{j\ge0}3^{-k-3-2j}=3^{-k}/24$.

\emph{Valuation on a disc.}
For a nonzero restricted series in $Y$ define $w$ as the least
valuation of its coefficients, with $w(0)=+\infty$. This is
multiplicative in the sense $w(fg)=w(f)+w(g)$. Divide both series
by the corresponding powers of three and reduce modulo three.
The two resulting polynomials are nonzero and their product is
nonzero. Consequently $w$ extends to fractions by subtraction.
For a nonnegative integer $a$ let $\partial^{[a]}f$ denote
the coefficient of $Z^a$ in $f(Y+Z)$. Then
\begin{equation}\label{eq:gauss-divided}
 w(\partial^{[a]}f)\ge w(f).
\end{equation}
For series this follows from the integral binomial coefficients.
For $f=u/v_0$ apply the coefficient identity
\[
 v_0\partial^{[a]}f=\partial^{[a]}u-
       \sum_{b=1}^a (\partial^{[b]}v_0)(\partial^{[a-b]}f).
\]
Induction on $a$ bounds the right hand side below by $w(u)$,
proving \eqref{eq:gauss-divided}.

Fix any integer $z$ and substitute $X=z+3^kY$. In the rest
of the disc calculation, $w$ is taken after this substitution.
For $i\in I(T)$ put
\[
 H_i=w(4X-i)=\min\{k,v(4z-i)\},\qquad
 S_{b,i}=b H_i-\lambda_i .
\]
We claim
\begin{equation}\label{eq:gauss-content}
 w(F_T)\le K-1.
\end{equation}
Suppose $w(F_T)>0$, since otherwise the claim already holds.
The term $A$ is a unit, so there is an index with
$H_i\ge\lambda_i\ge2$ and $\lambda_i<\infty$. In particular
the maximum of $S_{b,i}$ is at least two for all $b\ge2$.

We show that some order $2\le b\le r$ has a unique maximizing
index. If $i,j$ maximize at consecutive orders $b,b+1$,
respectively, then the inequalities between the two scores give
\[
 b(H_j-H_i)\le\lambda_j-\lambda_i\le(b+1)(H_j-H_i),
\]
so $H_j\ge H_i$. At order two each maximizing $H_i$ is at least
two. If $H_i=2$, then $\lambda_i\le2$ and the table in
Theorem~\ref{thm:global-poles} forces $e=-1$ and $i=3$.
For $H_i\ge3$ we have $i<3^{H_i}$, since this holds for $i<20$
and otherwise $2i-5\le\lambda_i<2H_i$.
For any two maximizers $i<j$ with $j<3^{H_j}$ one obtains
\[
 H_i=v(j-i)<H_j,\qquad j\ge i+3^{H_i}.
\]
Indeed $v(j-i)<H_j\le k$ and $3^{H_j}\mid4z-j$.

If order two is tied, choose the least and greatest maximizing
indices $i<j$. When $H_i=2$ we have $i=3$, so $j\equiv3\bmod9$
and $j\ne12$ because $4\mid12$. Hence $j\ge21$ and
$2H_j\ge2j-4+2\ge40$ since $\mu_{-1}=4$. When $H_i\ge3$ we
have $j\ge28$ and $2H_j\ge2j-5+2>40$. Thus a tie forces
every maximizing height at order three to be at least $d_3=20$.

Now suppose ties persist through order $b\ge3$, with all
maximizing heights at that order at least $d_b$. For each such
height $H_i$, $b\le H_i$ and $2i-5<bH_i\le H_i^2$ when $i>20$,
so $i<3^{H_i}$, as also holds for $i<20$. For the two extreme
maximizers we get $j\ge i+3^{d_b}$ and
\[
 b H_j\ge2j-5+2\ge2\cdot3^{d_b}-1\ge b\,2^{d_b}.
\]
The last inequality holds because $b\le d_b$ and
$2\cdot3^n-1\ge n2^n$ for $n\ge20$, first at $20$ and then by
induction. This proves the next height bound. A tie at order
$r$ would require $j>3^{d_r}>T$, proving the claim about a
unique maximum.

At that order $b$, the contribution of $c_i/(4X-i)$ to
$\partial^{[b-1]}F_T$ is
\[
 \frac{(-4\cdot3^k)^{b-1}c_i}{(4X-i)^b},
 \qquad
 w=(b-1)k-S_{b,i}.
\]
The regular contribution has valuation at least $(b-1)k+1$
since $A$ is constant modulo three. Exactly one summand has the
lowest valuation, and that valuation is at most $(b-1)k-2$.
Now \eqref{eq:gauss-divided} proves \eqref{eq:gauss-content}.

\emph{Counting residue classes.}
On a disc with $L\equiv z\bmod3^k$, one has
$v(Q_T(L))\ge w(Q_T)$. Thus $v(F_T(L))\ge K$ implies
\[
 v(G_T(L))\ge w(Q_T)+K>w(G_T).
\]
Consequently the polynomial obtained by reducing
$3^{-w(G_T)}G_T(z+3^kY)$ modulo three cannot be constant.
This gives the test defining $\mathcal R_{e,k,T}$.

To enumerate these classes start with $G_T$ on the whole
disc and pass to the three children by $Y=d+3Z$, $d=0,1,2$.
At each node first divide by the content power of three and
then reduce modulo three. If the reduced polynomial has degree
$D$ and $d$ is a root of multiplicity $t$, its expansion about
$d$ has a unit coefficient at degree $t$. After substitution
the corresponding coefficient has valuation $t$ and all
coefficients of higher degree have valuation at least $t+1$.
Hence the child's reduced degree is at most $t$. The same
argument with $t=0$ discards children at nonroots. The sum of
the reduced degrees of the children is at most $D$. The root
node has degree $M(T)$, so at any depth at most $M(T)$ nodes
have positive reduced degree. Counting their progressions gives
the asserted density with the tail estimate above.

For finiteness of the selection of $r$, let $a=\log^*k$. The
bound $d_{a+3}\ge k$ follows by iterating $2^x$ from $20$.
For $k\ge4$ the estimate $a\le k$ gives
$\max\{20,\lceil((a+3)k+5)/2\rceil\}<3^k$.
For $k\le3$ one can take $r=3$. This proves the growth bound.
\end{proof}

\begin{proposition}[Finite construction from integer coefficients]
\label{prop:ternary-cover-samples}
The covers in Theorem~\ref{thm:ternary-cover} are computable with
a number of bit operations polynomial in $k$ for the stated least
choices. If
\[
 T=4rk+60<\min\{3^{d_r},3^{k+2}\},
\]
one may use only
$N_0=3(\lfloor T/2\rfloor+rk+2)$ consecutive samples of
$H_e(x)$, at $1\le x\le N_0$, to compute the entire tree.
\end{proposition}
\begin{proof}
Put $B=\lfloor T/2\rfloor+rk+2$. The content exponent at depth
$k$ of $Q_T$ is $\sum_{i\in I(T)}H_i$. At most
$\lfloor T/3^b\rfloor+1$ indices satisfy $3^b\mid4z-i$.
Therefore
\[
 w(Q_T)\le\sum_{b=1}^k(\lfloor T/3^b\rfloor+1)
 \le\lfloor T/2\rfloor+k,\qquad w(G_T)\le B-3
\]
by \eqref{eq:gauss-content}. Restricting to a smaller disc cannot
decrease content, so all nodes down to depth $k$ are determined
by their coefficients modulo $3^B$.

To see computability directly, one can perform the polynomial
divisions and regularizations in Theorem~\ref{thm:global-poles}
modulo $3^B$ after normalization. With $E=B+10$, the terms
$j>2E$ have both quotient and fraction valuations at least $E$.
For $W$, the logarithmic terms with $r'>4E$ have coefficient
valuation at least $r'-2\lfloor\log_3(r'+1)\rfloor\ge E$.
The exponential terms of index $a>E$ have valuation at least
$2a-v(a!)>E$. Expand the unit denominators $12X-i$
with $3\nmid i$ through degree $E$. All other regularizations
use division by a polynomial with unit leading coefficient,
or removal of known initial zero coefficients. The spare ten
digits cover the final normalization by $3^{\mu_e}$.
These operations use polynomials of degree polynomial in $E+T$.
The rational constants before unit reduction have polynomial bit
length, since they use factorials of polynomial indices and the
triangular power-sum rule of Theorem~\ref{thm:global-poles}.
For that rule one may clear all denominators at order $r'$ by
$(r'+1)!$, directly from the successive divisions. There are
at most $3kM(T)$ children to test. This proves the polynomial
assertion.

For the second method put $N_0=3B$ and $E_0=B+v(N_0!)$. For each
integer $x=1,\ldots,N_0$ compute
\[
 f_x=3^{-\mu_e} Q_T(x)H_e(x)
\]
from the integer recurrence and $g_x=(4x)!/(x!)^4$.
The difference between $f_x$ and $G_T(x)$ has valuation at least
\[
 2(T+1)-5-\lfloor\log_3(4N_0)\rfloor\ge E_0 .
\]
Indeed for $i>T$ one has
$v(4x-i)\le\lfloor\log_3\max(4N_0,i)\rfloor$ and increasing $i$
by one increases this bound by at most one. For the last inequality
write $u=rk$, so $B=3u+32$ and $E_0\le5B/2$. It suffices that
$\log_3(36u+384)\le u/2+37$. This holds at $u=3$ and persists
since the argument increases by a factor smaller than $\sqrt3$
at every subsequent step.

Let $\Delta f_x=f_{x+1}-f_x$. Form the polynomial
\[
 J(X)=\sum_{a=0}^{N_0-1}
 \frac{\Delta^a f_1}{a!}\prod_{j=1}^a(X-j).
\]
For a restricted integral series $G$, the coefficients
$\Delta^a G(1)/a!$ are integral. For polynomials this follows
by expanding monomials in the monic basis
$\prod_{j=1}^a(X-j)$. The change of basis is integral by
successive subtraction of the highest term. Taking differences
at $1$ isolates the coefficient of index $a$, since
$\Delta\binom{X-1}{b}=\binom{X-1}{b-1}$.
For restricted series approximate in coefficient norm by
polynomials. The integral change of basis has norm at most one,
so the new coefficients converge and tend to zero with $a$.
Thus the first $N_0$ coefficients of $G_T$ in this basis agree
with those of $J$ modulo $3^B$, since dividing by $a!$ costs
at most $v(N_0!)$. On any disc $X=z+3^hY$ with $h\ge1$, at
least $\lfloor a/3\rfloor$ factors of the basis product have
all coefficients divisible by three. For $a\ge N_0$ their total
contribution vanishes modulo $3^B$. This proves the required
local congruence for $J$. At the root node the degree is already
known. In fact $J$ and $G_T$ also agree modulo three there,
because $G_T\bmod3$ has degree $M(T)<N_0$.

Finally a surviving residue class with least representative
$1\le z<3^k$ can be tested at that representative. Each
$v(4z-i)\le k+1$, because $T<3^{k+2}$. Counting the layers
once more gives $v(Q_T(z))\le\lfloor T/2\rfloor+k+1$. If
$H_e(z)=0$ then
\[
 v(J(z))\ge v(Q_T(z))+K,
\]
a test requiring at most $B-1$ digits. Failure excludes the
integer $z$ itself, though larger members of its class may
survive.
\end{proof}

For a check of this construction the program \texttt{r5\_poles.py}
takes $k=24$, $r=3$, $T=348$, $B=248$ and $E_0=618$.
The $744$ integer samples in each class require indices at most
$9\cdot744+3=6699$. The three trees each have $261$ terminal
classes of positive reduced degree. The last test excludes
every positive representative below $3^{24}$. This is an
independent arithmetic exclusion through $N=3^{25}-2$, within
the larger range already covered by the complex estimate.
The argument at unrestricted heights still allows classes that
survive every finite test.

\subsection{Effective bounds from every positive ternary prefix}
\label{sec:ternary-prefix-cuts}
We read the ternary digits from the units position. A positive
prefix is the integer $e$ formed by the digits already read.
The next nonzero position $s$ gives $N=3^s m+e$ with $3\nmid m$.
For the following estimate we need only $e\ge1$, without assuming
that the leading block $m$ or the prefix belongs to a finite set.
Write $v=v_3$ and let $w_3$ denote minimum signed ternary weight
as in Theorem~\ref{thm:three-sparse}.

\begin{theorem}[Effective positive shifts]\label{thm:ternary-prefix-cuts}
Let $e,m\ge1$, $3\nmid m$, $t=\lfloor\log_3(3e)\rfloor$ and
$\beta_e=3b_{3e}-b_e$, with $b_j=F'_j(0)$ from
\eqref{p:shift-recurrence}. Assume
\[
 s\ge3,\qquad s>t,\qquad w_3(m)\le3^s-3s-3 .
\]
Then $\beta_e\ne0$. The following two conclusions hold:
\begin{align*}
 v(D(3^s m+e))&=v(g_m)+v(D(e))
 &&\text{if }D(e)\ne0,\quad s>t+v(D(e)),\\
 v(D(3^s m+e))&=v(g_m)+s+v(\beta_e)
 &&\text{if }D(e)=0,\quad s>2t+v(\beta_e).
\end{align*}
In particular, with the same weight bound, $s\ge17e+4+2t$
always gives nonvanishing, as does $s\ge7e+2+t$ if $D(e)\ne0$.
\end{theorem}

\begin{proof}
\emph{Normalizing the two adjacent columns.}
Put $X=3^s m$, $L=3^{s-1}m$ and $U=(-1)^Lg_L$. We claim that
for $y=X,3X$,
\begin{equation}\label{eq:normalized-ternary-column}
 \frac{a_y}{U}\equiv1,\qquad \frac{a_{y-1}}{U}\equiv0
                  \pmod{3^{2s}} .
\end{equation}
Indeed write $y=3Z$ with $Z=3^l m$ for $l=s-1$ or $s$.
Multiplying a signed representation of $m$ by $3^l$ shows that
$w_3(Z)\le w_3(m)$. For $d=0,1$ use the finite expansion
\eqref{eq:three-finite-series}. When $1\le j<3^l$, the indices
of all factors $1-Z/i$ and $1-4Z/i$ in $R_{j,d}$ are at
most $j$, so every factor is a unit. Thus
\[
 v(R_{j,d}(Z))=3l+c_j\ge3l+2\ge2s
\]
by \eqref{eq:three-cost}, using $v(j)\le j-1$. For $3^l\le j\le Z$
the layer bound proved for \eqref{eq:three-asymptotic} gives
\begin{align*}
 v(R_{j,d}(Z))&\ge3l+3j-4\lfloor\log_3j\rfloor-4-w_3(m)\\
 &\ge3^{l+1}-l-4-w_3(m)\\
 &\ge3^s-s-3-w_3(m)\ge2s.
\end{align*}
For the middle inequality the minimum at each digit length
occurs at its first index, and the successive minima differ by
$6\cdot3^a-4>0$ at exponent $a$. The constant term is one for
$d=0$ and zero for $d=1$. The two normalizations for $Z=L,3L$
differ by $W(L)=g_{3L}/g_L$. In the proof of
Corollary~\ref{cor:three-centre}, $\log W$ starts in degree
at least three and its coefficients lie in $9\mathbb Z_3$.
Hence $v(\log W(L))\ge3(s-1)+2\ge2s$. The exponential preserves
this congruence by $v(j!)\le(j-1)/2$ for $j\ge1$.
The signs agree, proving \eqref{eq:normalized-ternary-column}.
The cancellation of multiples of three gives $v(U)=v(g_m)$.

\emph{Shifting after normalization.}
We include the normalization in the differential identity
\eqref{p:shift-err} before estimating the error. This
avoids losing $v(g_m)$ digits when $m$ varies.
In this calculation let $A=\mathcal A(z)$ and $\Delta=1-14z+81z^2$,
$S=A\sqrt\Delta$, $\theta=z\,d/dz$, $B(0)=0$, $\theta B=S^{-1}-1$.
By the proof of Lemma~\ref{p:jet},
$A,A^{-1},S,S^{-1}$ are integral at three, $i[z^i]B$ is integral
for $i\ge1$, and $b_j=[z^j](AB)$. In particular $v(b_j)\ge-t$
for $1\le j\le3e$. Work through degree $3e$ and set
\[
 C_y(z)=\sum_{j\ge0}\frac{a_{y+j}}{U}z^j,\qquad
 E_y=\frac{C_y}{A}-\frac{a_y}{U}\exp(yB),\qquad
 \mathcal D_y=S(\theta+y).
\]
Multiplying \eqref{p:shift-err} by $a_y/U$ gives
\[
 \mathcal D_y^3 E_y
  =y^3\left(A^2\sqrt\Delta\left(\frac{a_y}{U}
       -81z\frac{a_{y-1}}{U}\right)
       -\frac{a_y}{U}\exp(yB)\right).
\]
All coefficients inside the parentheses are integral and the
constant coefficient is zero. In fact, for $j\ge2$, the exponential
term $(yB)^j/j!$ has valuation at least
$j(s-t)-\lfloor(j-1)/2\rfloor\ge2(s-t)$.
To invert $\mathcal D_y$ on series with zero constant term,
first multiply by $S^{-1}$, then divide each coefficient at
$i\ge1$ by $y+i$. We have $v(y+i)=v(i)\le t$ since $s>t$.
These three inversions give $E_y\equiv0\pmod{3^{3(s-t)}}$.
Multiplying by $A$ and using \eqref{eq:normalized-ternary-column}
therefore gives
\[
 \frac{a_{y+h}}{U}\equiv a_h+y b_h\pmod{3^{2(s-t)}}
          \qquad (1\le h\le3e).
\]
Subtract the case $(y,h)=(X,e)$ from $(3X,3e)$ to obtain
\begin{equation}\label{eq:positive-prefix-linear}
 \frac{D(X+e)}{U}\equiv D(e)+X\beta_e\pmod{3^{2(s-t)}}.
\end{equation}
The two summands of $\beta_e$ have different binary valuations
since $v_2(b_j)=2-\lfloor\log_2j\rfloor$ and
$\lfloor\log_2(3e)\rfloor>\lfloor\log_2 e\rfloor$.
Thus $\beta_e\ne0$ and $v(\beta_e)\ge-t$.
If $D(e)\ne0$ and $s-t>v(D(e))$, then the constant term has
strictly smaller valuation than both $X\beta_e$ and the error.
If $D(e)=0$, the inequality $s>2t+v(\beta_e)$ makes the
linear term have valuation $s+v(\beta_e)<2(s-t)$.
This proves both exact valuations.

\emph{Numerical thresholds.}
By Lemma~\ref{p:size}, for $D(e)\ne0$ we have
\[
 3^{v(D(e))}\le|D(e)|\le(22/5)(11^{3e}+11^e)
               <5\cdot11^{3e}<3^{7e+2}.
\]
As in Lemma~\ref{p:jet}, let
$L_j=\operatorname{lcm}(1,\ldots,j)$. We have $L_j\le4^j$,
$L_j b_j\in\mathbb Z$ and $|b_j|<15\cdot100^j$.
Consequently $L_{3e}\beta_e$ is a nonzero integer and
\[
 3^{v(\beta_e)}\le3^{v(L_{3e}\beta_e)}
   \le |L_{3e}\beta_e| <60\cdot400^{3e}<3^{17e+4},
\]
using $400^3<3^{17}$ and $60<3^4$. Substitution gives the
asserted thresholds.
\end{proof}

\begin{corollary}[Ternary cuts]
\label{cor:positive-prefix-tower}
Fix $w\ge1$ and put $b=\max(3,\lceil\log_3(6w)\rceil)$.
Suppose $D(N)=0$ and
\[
 N=\sum_{j=1}^u d_j3^{h_j},\qquad
 1\le u\le w,\quad d_j\in\{1,2\},\quad
 0\le h_1<\cdots<h_u .
\]
Then $h_1<b$. At each cut $1\le j<u$ put
$e_j=\sum_{i\le j}d_i3^{h_i}$, $t_j=\lfloor\log_3(3e_j)\rfloor$.
One has
\begin{equation}\label{eq:positive-cut-bound}
 h_{j+1}\le\max\{b-1,\ t_j+v(D(e_j))\}\qquad(D(e_j)\ne0)
\end{equation}
and
\[
 h_{j+1}\le\max\{b-1,\ t_j,\ 2t_j+v(\beta_{e_j})\}
                         \qquad(D(e_j)=0).
\]
In particular, setting $H_1^*=b$ and
$H_{j+1}^*=19\cdot3^{H_j^*}-15$, every such solution satisfies
$N<3^{H_w^*}$.
\end{corollary}
\begin{proof}
Whenever $s\ge b$ one has $2w\le3^s/3$ and
$4s+6\le2\cdot3^s/3$. The latter holds with equality at $s=3$
and the right side triples at every step. Thus
$2w\le3^s-4s-6$. Every upper block formed by deleting lower
positions and shifting down has signed weight at most $2w$,
since a digit two uses two positive powers. If $h_1\ge b$,
Corollary~\ref{cor:three-centre} gives a finite valuation, which
is impossible. At a cut write $N=3^{h_{j+1}}m+e_j$ with $3\nmid m$.
When $h_{j+1}\ge b$ the weight bound is stronger than that of
Theorem~\ref{thm:ternary-prefix-cuts}. Its contrapositive gives
both inequalities. Since $3e\le3^e$ for $e\ge1$ by induction,
$\lfloor\log_3(3e)\rfloor\le e$. The numerical thresholds now give
$h_{j+1}<\max(b,19e_j+4)$ in all cases. If $h_j<H_j^*$ then
$e_j\le3^{H_j^*}-1$, whence $h_{j+1}<H_{j+1}^*$.
The sequence of bounds is increasing, proving the claim.
\end{proof}

\begin{corollary}\label{cor:three-ordinary-digits}
The only positive solution with at most three nonzero ordinary
ternary digits is $1$.
\end{corollary}
\begin{proof}
Here $b=3$. The possible first blocks $d_1 3^{h_1}$ are
$1,2,3,6,9,18$. For $e=1$, $b_1=4$ and $b_3=94/3$ give
$\beta_1=90$ and $h_2\le4$. For the others the table is
\[
\begin{array}{c|rrrrr}
 e&2&3&6&9&18\\\hline
 \lfloor\log_3(3e)\rfloor&1&2&2&3&3\\
 v(D(e))&5&6&7&9&10
\end{array}
\]
The entries at $9,18$ can be obtained together with the others
by starting at $a_0=1,a_1=3$ and dividing the numerator in
\eqref{p:eq:Adelta-rec} by $(n+1)^3$ in the integers at each
step through $a_{54}$. Equivalently, substitution in the finite
sum \eqref{p:eq:Adelta-sum} gives the following unit residues:
\[
 \big(D(e)/3^{v(D(e))}\bmod3\big)_{e=2,3,6,9,18}
          =(1,1,2,1,2).
\]
Thus $h_2\le13$ whenever present. The second block
$e_2\le18+2\cdot3^{13}=3188664$ exceeds one and so has
$D(e_2)\ne0$ by Theorem~\textup{III.3.2},
which excludes $1<N\le10^{10000000}$ in the companion phase
analysis. We give a second argument below.
If a third digit occurs then $t_2\le14$ and
\[
 N<3^{h_3+1}\le3^{15}\cdot5\cdot11^{3\cdot3188664}
                <10^{10000000}
\]
by \eqref{eq:positive-cut-bound}. To check the last inequality,
$11^{24}<10^{25}$, $3\cdot3188664=24\cdot398583$ and
$3^{15}\cdot5<10^8$. With at most two digits the same finite
range applies directly. The cited theorem now gives $N=1$.
Alternatively, three nonzero ternary digits give at most six
signed powers by writing $2\cdot3^i=3^{i+1}-3^i$. At a solution
$n>1$ the normalized order $\mathfrak E(n)$ defined in
Section~\ref{sec:ternary-suffix} is infinite, and
Theorem~\ref{thm:ternary-suffix} there requires at least $744$
terms. Its proof uses neither the present corollary nor the
phase analysis.
\end{proof}

\begin{corollary}[An effective exclusion interval for every positive prefix]
\label{cor:prefix-double-exponential}
Write $N=3^s m+e$, where $e,m\ge1$, $3\nmid m$,
$s\ge3$ and $s>t=\lfloor\log_3(3e)\rfloor$. No restriction
on the digits of $m$ is imposed. Use the following precision $R$
under the corresponding condition:
\[
\begin{array}{c|c|c}
 &\text{condition}&R\\\hline
 D(e)\ne0 & s>t+v(D(e)) & 1+v(D(e))\\
 D(e)=0 & s>2t+v(\beta_e) & 1+s+v(\beta_e).
\end{array}
\]
Let $b\in\{1,2\}$ be the residue of $m$ modulo three.
If $D(N)=0$ then
\begin{equation}\label{eq:prefix-double-exponential}
 N\ge e+\frac{3^{b3^s+s-R-4}+3^s}{2},
 \qquad 3^s<\frac{27}{22b}\log_3(2N).
\end{equation}
In particular the applicable condition is automatic for
$s\ge17e+4+2t$.
\end{corollary}
\begin{proof}
In both cases $1\le R\le2(s-t)$, since $v(\beta_e)\ge-t$.
It suffices in \eqref{eq:normalized-ternary-column} to have
precision $R$ instead of $2s$. Indeed the differential identity
and its three inversions only require integrality of both
normalized entries, and the exponential is integral. Hence
\eqref{eq:positive-prefix-linear} would hold modulo $3^R$.
The right hand side has valuation exactly $R-1$ by the two
conditions above. For a zero it follows that one of the four
congruences of the normalized columns fails at precision $R$.

The errors from the change of normalization and the terms
$j<3^l$ have valuation at least $2s$ without any weight bound.
Thus for $Z=3^l m$ with $l=s-1$ or $s$, and some $d=0,1$,
there is a $3^l\le j\le Z$ with $v(R_{j,d}(Z))\le R-1$.
Put $\ell_j=\lfloor\log_3 j\rfloor$. The layer estimate in the
proof of Corollary~\ref{cor:deep-ternary-shift} gives
\[
 v(R_{j,d}(Z))\ge3l+c_j-\max(\ell_j-l,E),\quad
 E=\max\Big(\{0\}\cup
 \{v(4m-r):1\le r\le j/3^l,\ 4\nmid r\}\Big).
\]
This estimate uses only the factorial counts and holds for every
$l$ in the present range. If $E\le\ell_j-l$, then
$c_j\ge3j-3\ell_j-3$ gives the lower bound
$3j-4(\ell_j-l)-3\ge3^{l+1}-3>R-1$. Consequently $E>\ell_j-l$.
A maximizing $r$ satisfies $r\equiv m\pmod3$. Writing
$\ell_r=\lfloor\log_3r\rfloor$, we obtain
\begin{align*}
 E&\ge 3l+c_j-R+1\ge 3j-3(\ell_j-l)-2-R\\
  &\ge 3^{l+1}r-3\ell_r-2-R\ge3^s r-3\ell_r-2-R .
\end{align*}
Here $j\ge3^l r$ and $j-\lfloor\log_3 j\rfloor$ is nondecreasing.
The balanced-digit calculation in
Corollary~\ref{cor:deep-ternary-shift} gives
$w_3(m)\ge E-\ell_r-1\ge b3^s-R-3$, since $r\ge b$ and
$3^s r-4\ell_r$ increases with $r$ for $s\ge3$.

For a positive integer of minimum signed weight $w$ the highest
balanced digit is $+1$ in a position $u\ge w-1$. Even if every
lower digit were $-1$, the integer would be at least
$3^u-(3^u-1)/2\ge(3^{w-1}+1)/2$. Multiplying this bound for $m$
by $3^s$ proves the first inequality. Since $R\le2(s-t)\le2s-2$,
the exponent is at least $b3^s-s-2\ge(22/27)b3^s$. The last
estimate follows from $s+2\le5\cdot3^{s-3}$ for $s\ge3$ by
induction. Taking logarithms proves the second inequality.
\end{proof}

\section{Effective digit bounds}\label{p:digits}
\subsection{Simultaneous ternary weight bounds}
\label{sec:ternary-suffix}
We next use the index itself without choosing a residue class.
Here $w_3$ always denotes minimum signed weight, extended by
$w_3(-n)=w_3(n)$ and $w_3(0)=0$.
Let $L(n)$ denote the number of base-three digits of a positive integer,
$s_3(n)$ their sum, and $\nu_i(n)$ for $i=0,2$ the number of these digits different
from $i$, without initial zeros. Write $n^\vee=3^{L(n)}-1-n$ and
$s_3(0)=0$. Throughout this subsection $v=v_3$, with $v(0)=+\infty$.
For $n\ge2$ set
\[
 \mathfrak C(n)=9(n-1)\frac{(4n-3)!}{(n-1)!^4},\qquad
 \mathfrak E(n)=v(D(n))-v(\mathfrak C(n)).
\]
The factorial quotient is an integer by the multinomial formula.

\begin{theorem}[Simultaneous weight bounds]\label{thm:ternary-suffix}
For every $n\ge2$ with $\mathfrak E(n)\ge1152$ we have
\begin{align*}
 s_3(n)&\ge1075,& s_3(n^\vee)&\ge1072,& w_3(n)&\ge744,\\
 \nu_0(n)&\ge573,&\nu_2(n)&\ge572 .
\end{align*}
For every odd $1\le B\le59049$, every integer $t\ge0$ and every
integer $a$ with $2|a|\le3^{t+60}-1$ we also have
\begin{equation}\label{eq:ternary-affine-bound}
 w_3(3^tBn+a)\ge636.
\end{equation}
All these conclusions apply to every solution of $D(n)=0$ other than $1$.
\end{theorem}
\begin{proof}
\textit{Two expansions of the difference.}
By \cite[(17) and Example~3.9]{StraubDiagonal}, writing $Z(n)$ for the diagonal in that reference and $a_n=(-1)^n Z(n)$, we have, for $\ell=1,3$,
\[
 a_{\ell n}=(-1)^n\sum_{j=0}^n
 \frac{(-27)^j (4n-(4-\ell)j)!}{(\ell j)!\,(n-j)!^4}.
\]
For $\ell=1$ expand the diagonal of
$(1-x-y-z-w+27xyzw)^{-1}$ according to the number of factors
$-27xyzw$. For $\ell=3$ replace the summation index of the
formula \eqref{p:eq:Adelta-sum} by $n-j$. Indeed the sign is $(-1)^{n-j}$, the power of three
is $3^{3j}$ and the top factorial becomes $(4n-j)!$. For the
diagonal the $j$ chosen factors leave $n-j$ copies of each single
variable, a total of $4n-3j$ factors including the first $j$. Thus the terms at $j=0$ cancel.
The ratio of the terms at $j=1$ is $(4n-1)(4n-2)/6$.
Subtracting one gives $2(n-1)(4n+1)/3$.

Multiplying by $3/(n-1)$ therefore gives $2(4n+1)$ after
normalization by $(-1)^{n+1}\mathfrak C(n)$.
For $j\ge2$ put $m_j=\lfloor(3j-1)/4\rfloor$ and define
\[
\begin{aligned}
 S_j&=\{d:3\le d\le 3j-1,\ 4\nmid d\},\qquad
 \mathfrak q_j(x)=\prod_{d\in S_j}(4x-d),\\
 W_j(x)&=(x-1)^2
       \prod_{r=2}^{j-1}(x-r)^3\prod_{r=m_j+1}^{j-1}(x-r),\\
 H_j^*(x)&=\prod_{r=j}^{3j-1}(4x-r)-\frac{(3j)!}{j!},\\
 f_j(x)&=\frac{3(-27)^{j-1}}{4^{m_j}(3j)!}
                  \frac{W_j(x)H_j^*(x)}{\mathfrak q_j(x)}.
\end{aligned}
\]
Set $f_1(x)=2(4x+1)$, $\mathfrak q_1=1$, $S_1=\varnothing$ and
$\mathfrak p_J=\mathfrak q_J\sum_{j=1}^J f_j$. Cancelling the factors $4x-4r$ gives
\begin{equation}\label{suffix:sum}
 D(n)=(-1)^{n+1}\mathfrak C(n)\sum_{j=1}^n f_j(n).
\end{equation}
Indeed, before cancellation the common factor in the summands for
$j\ge2$ contains $\prod_{r=1}^{j-1}(n-r)^4/(n-1)$ divided by
$\prod_{d=3}^{3j-1}(4n-d)$. Cancelling $m_j$ factors leaves
$W_j(n)/(4^{m_j}\mathfrak q_j(n))$. The denominators $\mathfrak q_j$ have no integral
zeros, $f_j(n)=0$ for $j>n\ge2$ and $\mathfrak p_J\in\mathbb Z_3[x]$ since the sets $S_j$ are nested and
$v((3j)!)\le3j/2$.

\smallskip\noindent\textit{Control of the omitted poles.}
Put $V(t)=v(t!)$ and
\[
 b_j=3j-2-V(3j)+3V(j-2)+V(2j)-V(3j-4),\qquad
 M_j(n)=\max_{d\in S_j}v(4n-d).
\]
For $2\le j\le n$ we have
\begin{equation}\label{suffix:poles}
 v(f_j(n))\ge b_j-M_j(n),\qquad
 b_j\ge 12j/5\quad(j\ge1153).
\end{equation}
The consecutive factors in $W_j$ give at least $3V(j-2)$.
Both terms of $H_j^*$ have order at least $V(2j)$, since
$(3j)!/j!$ is a multiple of $(2j)!$. To bound $v(\mathfrak q_j)$ choose a
maximizer $d_0$. For $d\ne d_0$ we have
$v(4n-d)\le v(d_0-d)$. The product of distances on the two sides
divides $(d_0-3)!(3j-1-d_0)!$, a divisor of $(3j-4)!$. This proves the first bound. By Legendre's
formula $t/2-L(t)\le V(t)\le t/2$ for $t\ge1$, whence
$b_j\ge 5j/2-3-4L(2j)$. For $j\ge1153$ we have
$3+4L(2j)\le j/10$, because
$7+4\log_3(2j)\le j/10$ at $j=1153$ and the derivative of the
left side is $4/(j\log 3)<1/10$ thereafter.

Take $J=1152$. If $J<j\le n$ and $v(f_j(n))<1152$ then
\eqref{suffix:poles} implies
$4n\equiv d\bmod 3^u$ for some $d\in S_j$, with $u=b_j-1151$ and
$u-L(d)\ge1600$. Indeed $L(d)\le L(3j-1)$ and the inequality follows
at $j=1153$ and increases thereafter using $12j/5$ in place of $b_j$.
Write $l=L(d)$. Since $4\nmid d$, the least residue of $n$ modulo
$3^u$ is $(d+\iota 3^u)/4$ with $\iota=1,2,3$. Its digits in positions
$l$ through $u-1$, starting at zero, form the length-$u-l$ word
for $\lfloor \iota 3^{u-l}/4\rfloor$. These words start with $02$, $11$
or $20$, respectively, repeated up to the specified length. Each pair
has digit sum and complementary sum two and at least one digit different
from each of $0$ and $2$. At most one leading zero is lost, since
$4n-d\ge3^u$. 
Discarding the first and last pair still leaves more than $790$
complete pairs, proving all four ordinary digit bounds.

For any integer $y$, let $[y]_i$ be its representative modulo $3^i$
with $2|[y]_i|\le3^i-1$. It consists of the first $i$ balanced
digits. At each step take the unique digit in $\{-1,0,1\}$
congruent to the current quotient modulo three, subtract it and
divide by three. This expansion realizes the minimum signed weight.
Indeed, cancel opposite terms and replace three equal powers by
one at the next position. Two remaining equal copies of $3^i$
can be replaced by $3^{i+1}-3^i$, with the opposite rule for two
negative copies. Working upwards never increases the count and
the number carried above the original top position eventually
drops to at most one. The same argument modulo $3^s$, discarding
the terms carried to position $s$, proves minimality of the first
$s$ digits for the residue class.

As $B$ is odd, $4\nmid Bd$. For $L(Bd)\le i\le u$ the number
$z_i=(4[Bn]_i-Bd)/3^i$ is a nonzero integer of absolute value
less than three. If $\epsilon_i$ is digit $i$ of $Bn$, the identity
$3z_{i+1}=z_i+4\epsilon_i$ forces $\epsilon_i\ne0$ for $i<u$.
Since $L(Bd)\le l+10$, we obtain $w_3(Bn)\ge1590$, also for $B=1$.

Write $Bn=3^{60}x+y$, $0\le y<3^{60}$, and put $P=3^{t+60}$.
Since $0\le3^ty<P$ and $2|a|\le P-1$, the balanced quotient of
$3^tBn+a$ after removing $t+60$ digits is $x+c$ with $c=0,1$.
Indeed $3^ty+a$ lies between $-(P-1)/2$ and $P+(P-1)/2$.
For $Bn$ itself the analogous quotient after $60$ digits is
$x+c'$ with $c'=0,1$. By joining signed representations we get
$w_3(x+c)\ge w_3(x+c')-1\ge w_3(Bn)-61$.
This proves \eqref{eq:ternary-affine-bound} in this case.

\smallskip\noindent\textit{Clearing the first $J$ denominators.}
There remains the case in which all omitted terms have valuation
at least $1152$. By \eqref{suffix:sum}, the partial sum up to $J$
has valuation at least $1152$, including when $n<J$.
For any positive integer $n$,
\[
 v(\mathfrak q_J(n))\ge c_J=
 \sum_{q=3,9,27,\ldots}
 \max\left(0,\left\lfloor\frac{3J-3}{q}\right\rfloor
                 -\left\lceil\frac{m_J}{q}\right\rceil\right).
\]
Indeed the first count uses the whole interval of $d$ and the second
removes the multiples of four. They correspond to one class of $d$ modulo $q$ and to
one class of $d/4$ modulo $q$, respectively, since $4$ is a unit.
At $J=1152$ the positive contributions are $863,287,95,31,10,2$,
so $c_J=1288$. We have reduced the question to
\begin{equation}\label{eq:ternary-cleared-test}
 \mathfrak p_{1152}(n)\equiv0\pmod{3^{2440}}.
\end{equation}
This is a necessary condition in the present case. The implication
does not require division by a possibly nonunit value of $\mathfrak q_J$.

\smallskip\noindent\textit{Finite arithmetic for the numerator.}
We detail two ways to form the polynomial in the ring modulo $3^{2440}$.
First, put $U_j=\prod_{d\in S_j\setminus S_{j-1}}(4x-d)$.
Starting with $\mathfrak p_1=f_1$, update by
\[
 \mathfrak p_j=U_j\mathfrak p_{j-1}+
 \frac{(-1)^{j-1}3^{3j-2-V(3j)}}{4^{m_j}((3j)!/3^{V(3j)})}
 W_jH_j^*.
\]
Only units are inverted. Here $W_2=(x-1)^2$ and the next step
multiplies $W_{j-1}$ by $(x-j+1)^4$, cancelling $x-m_j$ when
$m_j$ increases. To update the product in $H_j^*$, remove
$4x-j+1$ and insert the three factors indexed by $3j-3,3j-2,3j-1$.
All polynomial divisions are exact with unit leading coefficient.

Second, before cancelling multiples of four, use the denominator
$U=\prod_{i=3}^{3J-1}(4x-i)$. The numerator is
\begin{align*}
 &Uf_1+(x-1)^3\sum_{\rho\in\{1,3\}}\sum_{j=2}^J
     \frac{(2-\rho)3(-27)^{j-1}}{((4-\rho)j)!}
     \prod_{r=2}^{j-1}(x-r)^4\prod_{i=\rho j}^{3J-1}(4x-i).
\end{align*}
Indeed the two upper factorials give the two starting indices
$\rho j$. Divide both polynomials by $\prod_{i=1}^{m_J}(4x-4i)$.
For interval products, split the summation interval $[a,b]$ at $m$,
using upper product endpoint $\rho b-1$ and lower left endpoint $a$.
The sum for the left child is multiplied by
$\prod_{i=\rho m}^{\rho b-1}(4x-i)$ and the right child by
$\prod_{r=a}^m(x-r)^4$. At the top multiply by the common
$\prod_{i=\rho J}^{3J-1}(4x-i)$. This gives the second construction
by induction on $b-a$. Both constructions give degrees $6044,2590$
for numerator and denominator. The recurrence
\eqref{p:eq:Adelta-rec} checks \eqref{suffix:sum} after multiplication
by the exact denominator at $2,\ldots,64,121,243,407,1151,1152$.

\smallskip\noindent\textit{All classes in the finite test.}
Start with $(r,s,H,k)=(0,0,\mathfrak p_J,2440)$, representing
$n=r+3^s x$ and $H(x)\equiv0\bmod3^k$. At a node first take
the minimum $e$ of $k$ and the orders of all nonzero coefficient
representatives. If $e=k$, the whole class is retained. Otherwise
divide each coefficient by $3^e$ and decrease $k$ by $e$.
This loses exactly the precision of the division and gives an
equivalent congruence. For each $i=0,1,2$ apply the following rules.
\begin{enumerate}
\item If $H(i)$ is a unit, discard this digit.
\item If both $H(i)$ and $H'(i)$ vanish modulo three, recurse with
$(r+3^s i,s+1,H(i+3x),k)$.
\item Otherwise start with $z=i$ at precision $h=1$. Replace
$z$ by $z-H(z)H'(z)^{-1}\bmod3^{\min(2h,k)}$ and $h$ by
$\min(2h,k)$ until $h=k$. Output $(r+3^s z,s+k)$.
\end{enumerate}
In the last case the increment is divisible by $3^h$ and
Taylor's formula leaves only terms divisible by $3^{2h}$.
Two roots in the same digit class have difference times a unit
equal to the difference of their values, by factoring $H(x)-H(y)$.
Thus the last case returns exactly one class. The three digit
branches partition the possibilities, which proves completeness.

With the above inputs, no node has $e=k$. The largest $s$ before
the simple lifts is $10$. There are $874$ discards, $1731$
multiple-root branches and $2591$ outputs, accounting for all
$3(1731+1)$ digit tests. The following table gives the number
of outputs at each final depth.
\[
\begin{array}{c|rrrrrr}
 s&1147&1148&1149&1150&1151&1152\\\hline
 \#&26&48&189&445&529&504\\[2pt]
 s&1153&1154&1155&1156&1157&\\\hline
 \#&457&239&103&43&8&
\end{array}
\]
Both numerator constructions give the same sorted list.
For each $(r,s)$ take the least residue $0\le r<3^s$.
If the three ordinary digit counts of $r$ are $g_0,g_1,g_2$,
omitting high zeros, take the componentwise minima over the list of
\[
 (g_1+2g_2,\ g_1+2g_0,\ g_1+g_2,\ g_0+g_1,\
        w_3([r]_s)).
\]
The results are $(1075,1072,573,572,744)$. The first four counts
can only increase when higher digits are added. For the fifth,
the first $s$ balanced digits are fixed by the residue.
This proves the five bounds for $n$.

\smallskip\noindent\textit{Simultaneous dilations and shifts.}
Write $W(z)=w_3([z]_{1080})$. In each class
$x=\lfloor Bn/3^{60}\rfloor$ agrees with $\lfloor Br/3^{60}\rfloor$
modulo $3^{1080}$, since $s-60\ge1087$. The same quotient
argument as before gives
\[
 w_3(3^tBn+a)\ge W(x+c)\ge W(x)-1.
\]
The second inequality uses the minimum signed weight modulo
$3^{1080}$, by appending one term to a representation of $x+c$.
We give the entire finite loop for the minimum of $W(x)$.
For each of the $2591$ rows and $B=1,3,\ldots,59049$, start
$q=0$, $w=0$ and $R=59049$. Read
$d_i=\lfloor r/R^i\rfloor\bmod R$ for $i=0,\ldots,113$ in this
order. At each step set
\begin{align*}
 z&=Bd_i+q+\begin{cases}0&i<6,\\29524&i\ge6,\end{cases}\\
 q&=\lfloor z/R\rfloor,\qquad b=z-Rq.
\end{align*}
For $i\ge6$ increase $w$ by the number of digits different from
one among the ten ordinary ternary digits of $b$, including
initial zeros. The first six steps perform ordinary multiplication
and division by $3^{60}$. In the next $108$ steps subtracting
$29524=(R-1)/2$ from $b$ gives the balanced block, because
$29524$ consists of ten ones. This proves by induction that the
result is $W(x)$. The invariant $0\le q\le B$ follows from
$z\le BR+29524<(B+1)R$, and $R^2+29524<2^{32}$.

The $2591\cdot29525=76499275$ evaluations give minimum $637$,
attained for $B=8161$ at row $2039$ starting at zero in the list
sorted by increasing $r$. A second calculation uses blocks of six
digits, radix $729$, with ten discarded and $180$ retained blocks.
For each retained block begin at its unbiased residue $b$ and
repeat $b\leftarrow\lfloor(b+1)/3\rfloor$ six times, counting the
nonzero residues before the updates. The quotient passed to the
next block includes the carry from this normalization.
The row minima and first minimizing multipliers agree throughout.
Subtracting one now proves \eqref{eq:ternary-affine-bound}.
\end{proof}

For example, for every odd $B\le59049$ with $B>0$, the theorem
excludes all $n>1$ for which $Bn$ is within $(3^{60}-1)/2$ of a
sum of at most $635$ signed powers of three, with no bound on the
exponents or on the size of $n$. This uses $t=0$ and takes $a$
equal to the difference from the prescribed sum.

\subsection{Movable blocks in a signed expansion}\label{sec:movable}
We allow several strings of unspecified digits whose positions may
depend on the index. Let $\epsilon_j(z)$ be the balanced digit in
position $j$ of an integer $z$. For $N\ge1$ and
$I\subseteq\{0,\ldots,N-1\}$ let $\rho(I)$ count its maximal nonempty
intervals of consecutive integers, with $\rho(\varnothing)=0$. Define
\begin{equation}\label{eq:interval-score}
 \mathcal S_N(z)=\min_I\left(
 3\#\{0\le j<N:j\notin I,\ \epsilon_j(z)\ne0\}
             +2|I|+12\rho(I)\right).
\end{equation}
The first term charges for individual digits. The other two charge
for the total length of the free intervals and for starting each
interval. This minimum depends only on $z\bmod 3^N$.

\begin{theorem}[Arbitrarily placed blocks]\label{thm:movable}
Suppose $n\ge2$ and $\mathfrak E(n)\ge1152$. Let $B$ be a positive
odd integer at most $3^{12}$. In every representation
\begin{equation}\label{eq:movable}
 Bn=\sum_{k=1}^{r}\sigma_k3^{w_k}
           +\sum_{i=1}^{h}3^{t_i}u_i,\qquad
 \sigma_k\in\{-1,1\},\quad 2|u_i|\le3^{l_i}-1 ,
\end{equation}
where $w_k,t_i,r,h$ are nonnegative integers, $l_i\ge1$ are integers
and $u_i\in\mathbb Z$, one has
\begin{equation}\label{eq:movable-cost}
 3r+\sum_{i=1}^{h}(2l_i+15)\ge2012 .
\end{equation}
For $B=1$ the right side can be replaced by $2126$.
If the intervals and the individual positions are pairwise disjoint,
each $15$ can be replaced by $12$.
\end{theorem}
\begin{proof}
\textit{Carries.} Fix $N$. Let $I$ be the union of the integer intervals
$[t_i,t_i+l_i)$ intersected with $[0,N)$. Its cardinality is at most
$\sum_i l_i$ and $\rho(I)\le h$. Adding a signed power increases
the number of nonzero digits outside $I$ below $N$ by at most one.
For a positive addition every consecutive digit $1$ encountered in
carrying changes to $-1$, and then a digit $0$ or $-1$ absorbs the
carry. Only the last position can contribute a new nonzero digit.
Negating the expansion proves the negative case.

For a block of length $l$ starting at $t$, write the current sum
as $z=[z]_{t+l}+3^{t+l}q$. On adding $3^tu$, the digits below $t$
are unchanged. Moreover
\[
 2|[z]_{t+l}+3^tu|
 \le 3^{t+l}-1+3^t(3^l-1)<2\cdot3^{t+l}.
\]
The new balanced quotient is $q+c$ with $c\in\{-1,0,1\}$, since
the new remainder has absolute value less than $3^{t+l}/2$.
By the carry argument the digits above the block contribute at
most one new nonzero position outside $I$. Starting at zero proves
\[
 \mathcal S_N(Bn)\le 3(r+h)+2\sum_i l_i+12h.
\]
If the intervals and individual positions are disjoint the summands
already give a balanced expansion and the extra $3h$ is unnecessary.

\textit{A long string forced by a denominator.}
Apply the dichotomy in the proof of Theorem~\ref{thm:ternary-suffix}.
If an omitted term has order below $1152$, we have $3^u\mid4n-d$,
$4\nmid d$ and $u-L(d)\ge1600$. As $4\nmid Bd$, the argument
with $z_i=(4[Bn]_i-Bd)/3^i$ applies from position $L(Bd)$ through
$u-1$. Since $L(Bd)\le L(d)+12$, at least $1588$ digits
are nonzero. Each costs at least two for every choice of $I$,
so $\mathcal S_u(Bn)\ge3176$.

\textit{The finite calculation.}
Otherwise $n$ belongs to one of the $2591$ classes constructed in
Theorem~\ref{thm:ternary-suffix}. Every depth exceeds $1140$.
For each least representative $b$ we compute $\mathcal S_{1140}(Bb)$.
For the digits already processed let $a_0,a_1$ be the minimum
costs ending outside and inside $I$, respectively. Start with
$(0,+\infty)$. At the next digit $\epsilon$ the new values are
\[
 a'_0=\min(a_0,a_1)+3\mathbf 1_{\epsilon\ne0},\qquad
 a'_1=2+\min(a_0+12,a_1).
\]
Indeed the second transition starts an interval exactly when the
old state was zero. Induction proves that the minimum of the final
values is \eqref{eq:interval-score}.

For reproducibility the complete ranges and block transitions follow.
Use $R=729$ and initialize $q=0$. For $j=0,\ldots,189$ put
\[
 d_j=\lfloor b/R^j\rfloor\bmod R,\quad
 y=Bd_j+q+(R-1)/2,\quad q'=\lfloor y/R\rfloor,\quad e=y-Rq'.
\]
Read the six digits of $e$ from low to high, padding to length six,
and subtract one from each digit. They are balanced because
$e-(R-1)/2=Bd_j+q-Rq'$ and $(R-1)/2$ has six digits equal to one.
Replace $q$ by $q'$. Induction gives the first $1140$ balanced
digits of $Bb$. The bound $0\le q\le B$ is preserved since
$y\le BR+(R-1)/2<2^{32}$ and $y<(B+1)R$.
For each $e$ the six transitions can be tabulated by trying all
$2^6$ membership patterns for each incoming state, retaining the
minimum cost for each outgoing state. At any stage cost $5000$
can stand for infinity, since the all-outside path costs at most
$3420$ and changing its last digit to inside costs at most $14$.

With $B=1,3,\ldots,531441$ the $2591\cdot265721=688483111$
pairs give minimum $2012$, attained at row $2039$ (numbering
from zero in increasing order of $b$) with $B=73449$. At $B=1$
the minimum is $2126$ at row $1619$.
A second implementation uses $114$ blocks of ten digits and radix
$R=59049$. It starts each block with $y=Bd_j+q$ in $64$-bit
arithmetic. The input for its ten transitions is $x=y\bmod R$,
and the outgoing carry is $\lfloor(y+(R-1)/2)/R\rfloor$.
At each step the digit is nonzero exactly when $3\nmid x$, and
$x$ is replaced by $\lfloor(x+1)/3\rfloor$. This is balanced
division, and the carry above includes the last normalization.
All row minima and their first minimizing multipliers agree.
This proves both bounds.
\end{proof}

With $h=0$ the theorem gives $w_3(Bn)\ge671$ throughout this range
of odd multipliers. As a different example, let $h=3$ and
$l_1=l_2=l_3=40$. Subtracting these three arbitrarily placed blocks
from $Bn$ leaves signed weight at least
$\lceil(2012-240-45)/3\rceil=576$.

\subsection{An explicit bound for affine ternary prefixes}
\label{sec:affine-ternary}
A long initial agreement between $Bn$ and $A$ in base three means
that $3^s\mid Bn-A$ for a large $s$. We give a uniform threshold
for all odd multipliers and arbitrary integral targets in a range
specified by their product. The sharper estimate on the summands
comes from the argument of \cite[Section~21]{PeriodsPublic} for
rational centres. We give its full derivation and combine it with
a finite test on the Euclidean quotients of the lifted classes.

In this subsection set
\[
 J=1536,\qquad R=2304,\qquad H=2280,\qquad c=16,\qquad C=20 .
\]
Use $\mathfrak E(n)$, $L$, $V$ and the rational summands $f_j$
of Section~\ref{sec:ternary-suffix}, with $v=v_3$ and $v(0)=+\infty$.

\begin{theorem}[Affine prefix bound]\label{thm:affine-ternary}
Suppose $n\ge2$ and $\mathfrak E(n)\ge R$. Let $B\ge1$ be odd
and $A\in\mathbb Z$, with
\[
 P=B\max(1,|A|)<3^{H-c}.
\]
Put $X=\log_3(4n)$ and $Y=X+R+3$. Then $s=v(Bn-A)$ is finite
and
\begin{equation}\label{eq:affine-uniform}
 3^s\le\max\left\{3^C P,\,
 B\big(Y+6(1+\log_3 Y)\big)+4|A|\right\}.
\end{equation}
In particular this holds simultaneously for every such pair $A,B$
at any solution other than $1$ of the equality $D(n)=0$.
\end{theorem}
\begin{proof}
\emph{The summand estimate.}
Recall $m_j=\lfloor(3j-1)/4\rfloor$,
$S_j=\{d:3\le d\le3j-1,\ 4\nmid d\}$ and
$M_j(n)=\max_{d\in S_j}v(4n-d)$. Write
\begin{align*}
 b_j&=3j-2-V(3j)+3V(j-2)+V(2j)-V(3j-4),\\
 \beta_j^*&=b_j+V(m_j)+V(j-1-m_j).
\end{align*}
For $2\le j\le n$ we claim
\begin{equation}\label{eq:affine-beta}
 v(f_j(n))\ge\beta_j^*-M_j(n),\qquad
 \beta_j^*\ge 3j-4-6L(2j).
\end{equation}
Choose $d_0\in S_j$ attaining the maximum. For $d\in S_j$
different from $d_0$, subtraction gives
$v(d_0-d)\ge\min(v(4n-d_0),v(4n-d))=v(4n-d)$.
In the full interval $3\le d\le3j-1$ the product of the nonzero
absolute distances from $d_0$ is
\[
 (d_0-3)!\,(3j-1-d_0)!,
\]
a divisor of $(3j-4)!$ by the binomial formula.
The distances deleted to obtain $S_j$ are
$|d_0-4r|$ for $1\le r\le m_j$. None is zero. For every
$q=3^a$, $a\ge1$, at least $\lfloor m_j/q\rfloor$ of them are
multiples of $q$, since $4r\equiv d_0\bmod q$ specifies a single
class of $r$. Adding the counts proves
\[
 v(\mathfrak q_j(n))\le M_j(n)+V(3j-4)-V(m_j).
\]
The three copies of the factors $n-r$, $2\le r\le j-1$,
in $W_j(n)$ contribute at least $3V(j-2)$. The additional
product for $m_j+1\le r\le j-1$ contributes at least
$V(j-1-m_j)$ by the same count on consecutive integers.
Also $v(H_j^*(n))\ge V(2j)$ since both the product of $2j$
consecutive integers and $(3j)!/j!=\binom{3j}{j}(2j)!$ are
multiples of $(2j)!$. The prefactor in $f_j$ has valuation
$3j-2-V(3j)$. This gives the first estimate.
By the factorial digit formula, for $0\le t\le2j$ we have
$V(t)\ge t/2-L(2j)$, including $t=0$. Using $V(t)\le t/2$
for the two subtracted factorials gives
\begin{align*}
 b_j&\ge 3j-2-\tfrac{3j}2+\tfrac{3(j-2)}2
                 +j-\tfrac{3j-4}2-4L(2j)
       =\tfrac{5j}2-3-4L(2j),\\
 \beta_j^*&\ge \tfrac{5j}2-3-4L(2j)
              +\tfrac{j-1}2-2L(2j)
       \ge 3j-4-6L(2j).
\end{align*}

\emph{A term beyond the cutoff with small valuation.}
Suppose $J<j\le n$ and $v(f_j(n))<R$. Take $d=d_0$ above and put
$u=\beta_j^*-R+1$. By \eqref{eq:affine-beta},
\[
 v(4n-d)\ge u,\qquad
 u-L(d)\ge3j-R-3-6(1+\log_3(2j))-(1+\log_3(3j)).
\]
The last expression increases for $j\ge1537$, since its derivative
is $3-7/(j\log 3)>0$. At $1552$ both logarithms are less than
eight, so the expression exceeds $4656-2307-54-9=2286$.
For $1537\le j\le1551$, $L(d)\le8$. For completeness,
put $V(m)=\sum_{a=1}^7\lfloor m/3^a\rfloor$ in this range of
factorials, since $3^8>3\cdot1551$. In increasing order of $j$
the numbers $\beta_j^*-2303-8$ are
\[
\begin{array}{rrrrrrrr}
2282&2286&2287&2288&2299&2300&2301&2306\\
2308&2309&2313&2316&2320&2326&2327&
\end{array}
\]
Thus $u-L(d)\ge2282>H$ throughout. Since $d<3j\le3n$, the positive
integer $4n-d$ is less than $4n$. Hence $u\le X$ and
\[
 3j\le Y+6L(2j).
\]
For $j\ge1537$ we have $6L(2j)\le6(1+\log_3(2j))\le j$,
by checking the first value and comparing derivatives. Thus
$2j\le Y$ and $d<3j\le Y+6(1+\log_3 Y)$.

As $4\nmid d$ and $B$ is odd, $Bd-4A$ is nonzero. Moreover
\[
 |Bd-4A|\le(d+4)P<3^{L(d)+1+H-c}\le3^u,
\]
using $d+4<3^{L(d)+1}$ for $d\ge3$ and $c\ge1$.
Now $4(Bn-A)=B(4n-d)+(Bd-4A)$. The first term has valuation
at least $u$ and the second strictly below $u$, so that
\[
 s=v(Bd-4A)<u,\qquad
 3^s\le|Bd-4A|\le B\big(Y+6(1+\log_3 Y)\big)+4|A|.
\]
This proves the second alternative in \eqref{eq:affine-uniform}.

\emph{The finite list in the complementary case.}
Suppose all summands with $j>J$ have valuation at least $R$,
recalling $f_j(n)=0$ for $j>n$. By \eqref{suffix:sum} and
$\mathfrak E(n)\ge R$ the sum through $J$ has valuation at least
$R$. The lower bound for $v(\mathfrak q_J(n))$ in
Theorem~\ref{thm:ternary-suffix} now reads
\[
 c_J=\sum_{a\ge1}\max\left(0,
    \left\lfloor\frac{4605}{3^a}\right\rfloor
       -\left\lceil\frac{1151}{3^a}\right\rceil\right)
    =1151+383+127+41+13+4+1=1720.
\]
Multiplication by $\mathfrak q_J(n)$ gives
\begin{equation}\label{eq:affine-cleared}
 \mathfrak p_J(n)\equiv0\pmod{3^{4024}},
 \qquad 4024=c_J+R.
\end{equation}
For reproducibility, use the interval product construction in the
proof of Theorem~\ref{thm:ternary-suffix} with these $J$ and
precision. In a leaf at $j$ for $\rho=1,3$, put $h=(4-\rho)j$.
The coefficient is evaluated as
\[
 (2-\rho)(-1)^{j-1}3^{3j-2-V(h)}
                   \big(h!/3^{V(h)}\big)^{-1}\pmod{3^{4024}}.
\]
The inverse exists because $V(h)=v(h!)$. Use the stated interval
multipliers and divide out $\prod_{r=1}^{1151}(4x-4r)$.
The numerator and denominator have degrees $8060$ and $3454$.
As an independent check, after multiplication by the exact
denominator, the values agree with \eqref{suffix:sum} using
\eqref{p:eq:Adelta-rec} at $2,\ldots,64,121,243,407,1535,1536$.

Apply the three digit rules of Theorem~\ref{thm:ternary-suffix}
starting at $(0,0,\mathfrak p_J,4024)$. Divide by the common
power of three at each node before testing its three children.
There is no node where this power exhausts the precision.
The maximum depth before the simple lifts is $10$.
The numbers of discarded digits, multiple branches and simple
lifts are, respectively,
\[
 1158,\qquad 2305,\qquad 3455.
\]
The total is $3(1+2305)$ since each multiple branch creates
one new node. Sort the output pairs $(r,h)$ lexicographically,
with $0\le r<3^h$ and $n\equiv r\bmod 3^h$ on the class.
The minimum final $h$ is $2298\ge H$.
In increasing order of depth the multiplicities are
\[
\begin{array}{c|rrrrrrr}
 h&2298&2299&2300&2301&2302&2303&2304\\\hline
 \#&2&9&78&234&460&641&675\\[2pt]
 h&2305&2306&2307&2308&2309&2310&\\\hline
 \#&595&411&224&95&27&4&
\end{array}
\]
Thus every possible $n$ in this case has one of the listed
residues at every depth through $H$.

\emph{Euclidean quotients at a fixed depth.}
For $k\in\{4,8,\ldots,H\}$ put $M=3^k$ and let $w$ be
the least nonnegative residue of $r$ modulo $M$.
Set $\rho_{-1}=M$, $\rho_0=w$, $q_{-1}=0$ and $q_0=1$.
For $i=0,1,\ldots$ while $\rho_i>0$, compute
\begin{equation}\label{eq:affine-euclid}
 a_i^*=\left\lfloor\rho_{i-1}/\rho_i\right\rfloor,\quad
 \rho_{i+1}=\rho_{i-1}-a_i^*\rho_i,\quad
 q_{i+1}=a_i^*q_i+q_{i-1}.
\end{equation}
Let $m$ be the first index with $\rho_m=0$ and
$g=\gcd(M,w)=\rho_{m-1}$. In particular $m=0$, $g=M$ when
$w=0$. The two recurrences give, for $0\le i\le m$,
\[
 q_i w\equiv(-1)^i\rho_i\pmod M,\qquad
 q_i\rho_{i-1}+q_{i-1}\rho_i=M .
\]
Indeed the first congruence holds at $-1,0$, and the sign change
in the remainder recurrence preserves it. In the second identity
substitution for $q_{i+1}$ and $\rho_{i+1}$ cancels
$a_i^*q_i\rho_i$, leaving the preceding expression. Thus
$q_m=M/g$. The $q_i$ are nondecreasing, since $a_i^*\ge1$.

Let $\mathcal Q$ be the maximum $a_i^*$ over the full list of
classes and depths, retaining only indices with $q_i$ odd.
Let $g_*$ be the maximum of $v(g)$ over the same classes and
depths. We claim that for every odd $b\ge1$ and $a\in\mathbb Z$,
\begin{equation}\label{eq:affine-height}
 M\mid bw-a\quad\Longrightarrow\quad
 M\le\max(3^{g_*},\mathcal Q+2)\,b\max(1,|a|).
\end{equation}
If $b\ge q_m$, then $M=gq_m\le3^{g_*}b$, which also treats
$w=0$ and every case with $a=0$, since $M\mid bw$ forces
$M/g\mid b$.

Otherwise choose the largest $i$ with $q_i\le b$.
Then $i<m$ and $q_i\le b<q_{i+1}$. The two vectors
\[
 (q_i,(-1)^i\rho_i),\qquad(q_{i+1},(-1)^{i+1}\rho_{i+1})
\]
have determinant $(-1)^{i+1}M$ by the identity above. Thus
$(b,a)$ is an integral combination of them, say with coefficients
$u_0,u_1$. To see integrality, each determinant in Cramer's rule
is a multiple of $M$ because the second coordinate of each vector,
including $(b,a)$, is congruent to $w$ times its first coordinate.
If $u_1=0$, then $q_i$ divides $b$ and is odd. Since
$q_{i-1}\le q_i$ and $\rho_{i+1}<\rho_i$,
\[
 M=q_{i+1}\rho_i+q_i\rho_{i+1}
 \le (a_i^*+2)q_i\rho_i\le(\mathcal Q+2)b|a|.
\]
Here $b|a|=u_0^2q_i\rho_i$.

If $u_1\ne0$, the bound $0<b<q_{i+1}$ forces $u_0$ and $u_1$
to be nonzero with opposite signs. Hence
\[
 |a|=|u_0|\rho_i+|u_1|\rho_{i+1}.
\]
If $u_1>0$ we have $q_{i+1}\le b+|u_0|q_i\le 2b|u_0|$.
If $u_1<0$ then $q_{i+1}\le |u_0|q_i-b\le b|u_0|$.
In both cases $q_i\le b|u_1|$, so
\[
 M=q_{i+1}\rho_i+q_i\rho_{i+1}\le 2b|a|.
\]
This establishes \eqref{eq:affine-height} without a coprimality
assumption on $a,b$.

\emph{Finite quotient counts.}
The calculation uses only the parities of successive $q_i$.
For each pair $(r,h)$ at each of the $570$ depths initialize
$(p_0,p_1)=(0,1)$, $(x,y)=(M,w)$. While $y>0$, compute
$z=\lfloor x/y\rfloor$. Count a step and, when $p_1=1$,
count a retained step and update the maximum with $z$.
Replace the four entries simultaneously by
\[
 (p_1,\ (p_0+zp_1)\bmod2,\ y,\ x-zy).
\]
At exit count the factors of three in $x$. The recurrences
\eqref{eq:affine-euclid} give the invariant
$(p_0,p_1)=(q_{i-1}\bmod2,q_i\bmod2)$ and
$(x,y)=(\rho_{i-1},\rho_i)$. The resulting counts are
\[
 \begin{array}{c|r}
 \text{all steps}&528516725\\
 \text{retained steps}&352774669\\
 \mathcal Q&825957892\\
 g_*&7
 \end{array}
\]
A maximum occurs at depth $516$, row $2835$ and
step $54$, numbering rows and steps from zero.
For fixed $k$, write $\mathcal Q_k$ for the maximum at just that
depth. The same loop gives
\[
 \mathcal Q_{2280}=19251333,\qquad
 \max_{k\ne516}\mathcal Q_k=91773098
\]
on this grid. Thus in \eqref{eq:affine-height} one may take
the coefficient $3^{16}$ at $H$, $3^{17}$ for all grid depths other
than $516$, and $3^{19}$ at $516$. Indeed
\[
 19251335<43046721=3^{16},\quad
 91773100<129140163=3^{17},\quad
 825957894<1162261467=3^{19}.
\]

\emph{Passing from the selected depths to every depth.}
If $s\ge H$, including $s=+\infty$, take $k=H$, $b=B$, $a=A$.
Since $w\equiv n\bmod M$, this gives $3^H\le3^{16} P$, contradicting
$P<3^{H-c}$. If $s\le1$ the desired bound holds since $P\ge1$.
For $2\le s<H$ choose the nearest positive multiple $k$ of four,
resolving ties towards the smaller depth except that $s=2$ gives
$k=4$ and $s=518$ gives $k=520$. Then $|s-k|\le2$, and
$|s-k|\le1$ when $k=516$. Put $c_k=19$ at $516$ and $17$
elsewhere. Thus $c_k+|s-k|\le20=C$. When $k\le s$ we have
$M\mid Bw-A$, giving $3^s\le3^{c_k+s-k}P\le3^C P$.
When $k>s$, put $b=3^{k-s}B$, $a=3^{k-s}A$.
Then $b$ is odd and $M\mid bw-a$, so
\[
 3^k\le3^{c_k}3^{k-s}B\max(1,3^{k-s}|A|)
      \le3^{c_k+2(k-s)}P.
\]
Division by $3^{k-s}$ gives $3^s\le3^{c_k+k-s}P\le3^C P$.
Together with the omitted-term case this proves \eqref{eq:affine-uniform}.

\emph{Sharpness for the finite list.}
The exponent $20$ cannot be lowered to $19$ in the uniform bound
$3^s\le3^C P$ based only on membership in the finite list.
At row $2835$, take $k=515$ and iterate \eqref{eq:affine-euclid}
for $54$ steps. One gets $q_{54}$ odd and
$\lfloor\rho_{53}/\rho_{54}\rfloor=2477873678$.
Take $B=q_{54}$, $A=\rho_{54}>0$. The congruence for $q_{54}$
gives $s\ge515$, whereas
\[
 3^{515}=q_{55}\rho_{54}+q_{54}\rho_{55}
 \ge2477873678\,P>3^{19}P.
\]
In particular $P<3^{H-c}$. This concerns an overestimate of the
solution set. The row need not contain a zero of $D$.
\end{proof}

\begin{corollary}[An explicit exclusion interval]\label{cor:affine-ternary}
Under the hypotheses of Theorem~\ref{thm:affine-ternary}, if
$3^s>3^C P$, put $Z=(3^s-4|A|)/B$. Then $Z>1$ and
\[
 n\ge\frac{3^{Z-R-9}}{4Z^6}.
\]
\end{corollary}
\begin{proof}
Since $P\ge B$ and $P\ge|A|$, we have
$3^s-4|A|>(3^C-4)P>B$.
The second bound in \eqref{eq:affine-uniform} now gives
$Z\le Y+6(1+\log_3Y)$. If $Y<Z$, replacing $\log_3Y$ by
$\log_3Z$ gives $Y\ge Z-6(1+\log_3 Z)$. The same inequality
holds if $Y\ge Z$, since $Z>1$. Thus
\[
 \log_3(4n)=Y-R-3\ge Z-R-9-6\log_3 Z.
\]
Exponentiating proves the bound.
\end{proof}

\begin{corollary}[Signed weight for arbitrary odd multipliers]
\label{cor:affine-weight-uniform}
Suppose $n\ge2$ and $\mathfrak E(n)\ge R$.
For any odd $B\ge1$ and any $A\in\mathbb Z$ put
\[
 t=\min\{j\ge0:2|A|<3^j\},\qquad h=C+L(B).
\]
Then
\[
 w_3(Bn-A)\ge
 \max\left(0,\left\lfloor\frac{H-t}{h}\right\rfloor\right).
\]
\end{corollary}
\begin{proof}
Write $z=Bn-A$ and suppose $t+h\le H$, since otherwise the
right side is zero. First take the case of the finite list in
Theorem~\ref{thm:affine-ternary}. For $t\le i\le H-h$ let
$A_i=A+[z]_i$, where $[z]_i$ is the balanced representative
modulo $3^i$, including $[z]_0=0$. Then
\[
 |A_i|\le(3^t-1)/2+(3^i-1)/2\le3^i-1,
 \qquad
 B\max(1,|A_i|)<3^{L(B)+i}\le3^{H-C}.
\]
The finite-list bound already proved, with target $A_i$, gives
$3^{v(z-[z]_i)}<3^{C+L(B)+i}=3^{i+h}$.
Thus some digit in positions $i,\ldots,i+h-1$ is nonzero.
Taking $i=t,t+h,t+2h,\ldots$ through $H-h$ gives the stated
number of disjoint intervals.

In the omitted-term case choose $d,u$ as in the proof of
Theorem~\ref{thm:affine-ternary}, independently of the target.
Then $4z\equiv Bd-4A\bmod 3^u$, $4\nmid Bd-4A$ and
$u\ge H+L(d)$. Put $i_0=L(d)+L(B)+t$. To prove
$|Bd-4A|<3^{i_0}$, use $A=0$ when $t=0$. For $t\ge1$,
divide $3^{L(d)+L(B)}+2\cdot3^t$ by $3^{i_0}$ to get at most
$1/3+2/27$, since $d\ge3$. For $i_0\le i\le u$ the integers
\[
 z_i=\frac{4[z]_i-(Bd-4A)}{3^i}
\]
satisfy $0<|z_i|<3$ by the bounds on the two terms and
$4\nmid Bd-4A$. If $\epsilon_i$ denotes the balanced digit of
$z$ in position $i$, then $3z_{i+1}=z_i+4\epsilon_i$ for
$i_0\le i<u$. Since $3\nmid z_i$, this forces $\epsilon_i\ne0$.
There are at least $H-t-L(B)$ such digits. If
$m=\lfloor(H-t)/h\rfloor\ge1$, then
$H-t-L(B)\ge mh-L(B)\ge m$ because $h=C+L(B)$ and $C\ge1$.
This proves the assertion in both cases.
\end{proof}

\begin{corollary}[Digit counts at precision $2304$]\label{cor:deep-weights}
Let $n\ge2$ and $\mathfrak E(n)\ge2304$. With the notation of
Theorem~\ref{thm:ternary-suffix},
\[
 s_3(n)\ge2200,\quad s_3(n^\vee)\ge2173,\quad
 \nu_0(n)\ge1141,\quad \nu_2(n)\ge1140,\quad w_3(n)\ge1506.
\]
Moreover for every odd $1\le B\le59049$ the right side of
\eqref{eq:movable-cost} can be increased to $4165$. At $B=1$
it can be increased to $4302$.
\end{corollary}
\begin{proof}
In the omitted-term case of Theorem~\ref{thm:affine-ternary},
$u-L(d)\ge2282$. Put $l=L(d)$. The residue of $n$ has the form
$(d+\iota3^u)/4$ with $\iota=1,2,3$. The top $2282$ digits in
the word from position $l$ through $u-1$ give $1141$ complete
pairs of the form $02$, $11$ or $20$, as in
Theorem~\ref{thm:ternary-suffix}. Each pair contributes two to
each digit sum and one or more to each of the two counts.
As $4n>d$ and $4n\ge3^u+d$, at most one leading zero of this
word can be lost in the ordinary expansion. This costs at most
two in the complementary sum and one in $\nu_2$, with no loss
in $s_3(n)$ or $\nu_0$. Every balanced position between $L(Bd)$
and $u-1$ is nonzero for $Bn$. There are at least $2282$ of
these for $B=1$ and at least $2272$ for $B\le3^{10}$.
By \eqref{eq:interval-score} this forces cost at least $4544$.

In the other case take all $3455$ output pairs $(r,h)$ of
Theorem~\ref{thm:affine-ternary}. For each $r$ start with
$g_0=g_1=g_2=0$ and $x=r$. Until $x=0$, increment
$g_{x\bmod3}$ and replace $x$ by $\lfloor x/3\rfloor$. To count
the balanced digits restart with $x=r$ and $W=0$, repeat
$h$ times the updates $W\gets W+\mathbf 1_{3\nmid x}$ and
$x\gets\lfloor(x+1)/3\rfloor$. The minima and first rows
attaining them are
\[
 \begin{array}{c|rrrrr}
 &g_1+2g_2&g_1+2g_0&g_1+g_2&g_1+g_0&W\\\hline
 \text{minimum}&2200&2173&1149&1147&1506\\
 \text{row}&2542&1295&6&18&1632
 \end{array}
\]
The ordinary counts omit leading zeros, so they are lower bounds
when higher digits are appended. The balanced count is fixed
through position $h-1$. Taking the weaker of the two cases
proves all five inequalities.

Finally apply the ten-digit calculation of Theorem~\ref{thm:movable}
with $228$ blocks in place of $114$, reading the same sorted list
as above. The depth $h\ge2298$ fixes every input.
For $B=1,3,\ldots,59049$ there are
$3455\cdot29525=102008875$ pairs. The minimum of
$\mathcal S_{2280}(Br)$ is $4165$ at row $989$
with $B=22781$. For $B=1$ the minimum is $4302$
at row $378$. For this scan store a score $a$ and multiplier $B$ as
$2^{16}a+B$. The smaller integer selects the smaller score and
then the smaller multiplier, since $B<2^{16}$. Taking the whole
interval gives $a\le 2\cdot2280+12=4572$, so the integer
fits in $32$ bits. For the earlier scan $2^{20}a+B$ suffices
since $B\le531441$ and $a\le2292$. Both new minima are at most $4544$, which proves the
claim also in the omitted-term case. The carry proof applies
without any change to the longer word.
\end{proof}

\section{Values of the extension and the size of its fibres}
\subsection{Ternary interpolation at negative arguments and dense fibres}
\label{sec:dense-local}
We examine a limitation of replacing the equality by congruences.
The decomposition in Theorem~\ref{thm:global-poles} has genuinely
nonzero residues in every ternary disc. They allow a prescribed
value to be approximated even on an arbitrary arithmetic progression.
The distinction between a positive integral zero and a zero of the
extended function is essential here.

Fix $e\in\{-1,0,1\}$, write $v=v_3$, and use
$A=3^{-\mu_e}P_e$, $c_i=3^{-\mu_e}C_{i,e}$,
$\lambda_i=v(c_i)$ and $I=\{i\ge1:4\nmid i\}$ as in
Section~\ref{sec:ternary-cover}. Set
\[
 f_i(x)=\frac{c_i}{4x-i},\qquad
 \Phi_e(x)=A(x)+\sum_{i\in I} f_i(x).
\]
The domain consists of the $x\in\mathbb Z_3$ with $4x\notin I$
and $v(f_i(x))\to+\infty$. It contains all ordinary integers,
since then $v(4x-i)\le\log_3(4|x|+i)$ and
$\lambda_i\ge 2i-5$ for $i\ge20$. For positive $L$ we have
$\Phi_e(L)=3^{-\mu_e}H_e(L)$.

\begin{lemma}[Nonzero residues in every disc]\label{lem:ternary-dense-residues}
For every fixed integer $m\ge1$, put $i=3^t-4m$.
For all sufficiently large $t$, $i\in I$ and
\[
 \lambda_i=3i+O_m(1+\log i)<+\infty .
\]
\end{lemma}
\begin{proof}
Use $d=-e$ and $\ell=3m+d-1\ge1$. In the sum $B_{i,d}^*$
of \eqref{eq:global-residue}, factor out its first term
$B_{i+1-d,i,d}$, which is nonzero since $4\nmid i$. For
$h\ge0$ division of the term at $j=i+1-d+h$ by this first
term gives
\[
 R_h(i)=\frac{3^{3h}}{h!}
 \frac{\prod_{u=0}^{h-1}(3i/4+1-d+u)^4}
      {\prod_{u=0}^{3h-1}(3i+4-4d+u)} .
\]
The signs agree because the sign of $B_{j,i,d}$ is independent
of $j$. The numerator gains the fourth powers of the next
$h$ factors, while $3j-d$ increases by $3h$.

For $h\le\ell$ all denominator factors have nonzero limits as
$t\to\infty$ in $\mathbb Z_3$. Substituting $i=-4m$ gives
\[
 R_h(-4m)=\frac{(-27)^h}{h!}
       \left(\frac{\ell!}{(\ell-h)!}\right)^4
       \frac{(4\ell-3h)!}{(4\ell)!}.
\]
For fixed $h>\ell$ the numerator contains
$(3^{t+1}/4)^4$ at $u=\ell$. At most one denominator factor,
that at $u=4\ell$, tends to zero, and its valuation is $t+1$.
Consequently $R_h(i)\to0$ for these $h$.

We justify passage through the sum. In the denominator product
each factor is $3^{t+1}-4\ell+u$. Except at $u=4\ell$, its
valuation is at most $\log_3(4\ell+3h+1)+1$. Indeed if
$|u-4\ell|<3^{t+1}$ use $v(u-4\ell)$, and otherwise bound the
positive integer factor by $2(4\ell+3h+1)$. For each $a\ge1$
at most $\lfloor3h/3^a\rfloor+1$ of the consecutive factors are
divisible by $3^a$. Summing these bounds for the nonexceptional
factors, and adding the exceptional factor when present, gives
\[
 v(R_h(i))\ge 3h-v(h!)-v((3h)!)
                    -1-\log_3(4\ell+3h+1)
 \ge h-1-\log_3(4\ell+3h+1).
\]
The exceptional cost $t+1$ is absorbed by the numerator just
identified. Thus the limit of the sum is
\[
 \lim_{t\to\infty}\sum_{h\ge0}R_h(3^t-4m)
 =\frac{(\ell!)^4}{(4\ell)!}
       \sum_{h=0}^\ell\frac{(-27)^h(4\ell-3h)!}{h!((\ell-h)!)^4}
 =\frac{(-1)^\ell a_\ell}{g_\ell}\ne0 .
\]
For the last equality expand
$(1-x-y-z-w+27xyzw)^{-1}$ as in
\cite[Example~3.9]{StraubDiagonal}. Choosing $h$ factors $-27xyzw$
and $\ell-h$ factors of each single variable gives exactly
$(4\ell-3h)!/(h!((\ell-h)!)^4)$ choices. The diagonal coefficient
is $(-1)^\ell a_\ell$, and $a_\ell$ is odd by
Section~\ref{p:prelim}. In particular the valuation of
the normalized series is eventually constant.

For the first term the valuation is
\[
 3i+3-4d-v((3i+3-4d)!)-v((i-1)!)
       +4\sum_{u=1}^{i-d}v(i-4u).
\]
For each $3^a$ the number of terms divisible by $3^a$ in the
last sum differs from $\lfloor(i-d)/3^a\rfloor$ by at most
one. All nonzero absolute values are bounded by $4i+4$.
Thus the sum equals $v((i-d)!)+O(1+\log i)$.
Using $v(j!)=j/2+O(1+\log j)$ gives $3i+O(1+\log i)$ for
the first term. On the other hand the sum $B_{3i,-3e}^*$
starts at $j\ge3i-2$ and has valuation at least $6i-4$ by
Theorem~\ref{thm:global-poles}. The remaining factor
$M_e(i/4)(i/4)^{3-\kappa_e}$ in \eqref{eq:global-residue}
tends to the nonzero number $M_e(-m)(-m)^{3-\kappa_e}$.
This proves the claim.
\end{proof}

\begin{theorem}[Values of the ternary extension]\label{thm:ternary-dense-fibres}
For every $z\in\mathbb Q_3$ and every nonempty open disc in
$\mathbb Z_3$ there are continuum many distinct $x$ in that disc,
transcendental over $\mathbb Q$, for which $\Phi_e(x)$ converges
and equals $z$. For every integer $h$, the positive integers $L$
with
\begin{equation}\label{eq:ternary-target}
 v(\Phi_e(L)-z)\ge h
\end{equation}
have strictly positive relative natural density in every arithmetic
progression of positive modulus.
\end{theorem}
\begin{proof}
\emph{Changing one residue.}
Start with an arbitrary negative integer $x=-m$. Fix an integer
$q$, a unit $u\in\mathbb Z_3^\times$ and an integer $H>q$.
Let $i=3^t-4m$, $b=\lambda_i-q$. For sufficiently large $t$,
$2i\le b\le4i$ by Lemma~\ref{lem:ternary-dense-residues}.
Choose a negative integer $y$ satisfying
\[
 y\equiv (c_i/3^{\lambda_i})u^{-1}\pmod{3^{H-q}},
 \qquad y\equiv-i3^{-b}\pmod4,
 \qquad |y|\le4\cdot3^{H-q}.
\]
The two moduli are coprime. Then $x'=(i+3^b y)/4$ is a negative
integer with $v(x'-x)=t$. We have
\[
 f_i(x')\equiv3^qu\pmod{3^H},\qquad
 v(f_i(x))=\lambda_i-t\ge H .
\]
For every $j\ne i$ in $I$ the change in $f_j$ has valuation
at least $H$ once $t$ is sufficiently large. Here is a uniform
verification. If $j\le i/2$, then $4m+j<3^t$ and
$v(4x'-j)=v(4x-j)=v(4m+j)$. Subtracting the two fractions
gives valuation at least
\[
 t+\lambda_j-2\log_3(4m+j),
\]
which tends uniformly to infinity since $\lambda_j$ grows at
least linearly. For $i/2<j\le12i$ with $j\ne i$,
$v(4x'-j)=v(i-j)\le t+3<b$ and $v(4x-j)\le t+3$.
Both fractions therefore have valuation at least $i-5-t-3$.
For $j>12i$ the new denominator has valuation at most
$b+H-q+3+\log_3 j$ by the bound on $|y|$. The new term has
valuation at least $2j-5-4i-(H-q)-3-\log_3 j$, tending uniformly
to infinity in this range. The old terms also tend to zero.
Finally $A$ is integral restricted, so $v(A(x')-A(x))\ge t$.
We have proved
\begin{align}
 \Phi_e(x')&\equiv\Phi_e(x)+3^qu\pmod{3^H},
       \label{eq:ternary-steer}\\
 v(f_j(x')-f_j(x))&\ge q\qquad(j\in I).\notag
\end{align}
In the second line only the term at $j=i$ can have equality.

\emph{An infinite construction.}
Choose $x_0<0$ in the given disc. If $\Phi_e(x_0)=z$, first
use \eqref{eq:ternary-steer} with $q=0,u=1,H=1$ to move to a
negative integer in the same disc with different value.
Suppose $q_n=v(z-\Phi_e(x_n))$ is finite. In
\eqref{eq:ternary-steer} choose
\[
 q=q_n,\qquad u=3^{-q_n}(z-\Phi_e(x_n))+3,\qquad H=q_n+2.
\]
The unit condition holds and the new point $x_{n+1}$ satisfies
$q_{n+1}=q_n+1$. Choose $t_n$ large enough to stay in the
original disc, with $i_n=3^{t_n}+4x_n$ strictly increasing,
and require $t_{n+1}>b_n=\lambda_{i_n}-q_n$ at the next step.
The limit $x$ satisfies $v(4x-i_n)=b_n\ge2i_n$.

Such an $x$ is transcendental. Otherwise a nonzero
$P\in\mathbb Z[X]$ of degree $d$ would have $P(x)=0$.
Then $4^dP(i_n/4)$ is an integer divisible by $3^{b_n}$,
by factoring $P(i_n/4)-P(x)$ over $\mathbb Z_3$.
Its ordinary absolute value is $O_P((1+i_n)^d)$, forcing
$P(i_n/4)=0$ for infinitely many distinct indices, a contradiction.
In particular none of the limiting denominators vanishes.
The second bound in \eqref{eq:ternary-steer} now gives
$v(f_j(x)-f_j(x_n))\ge q_n$ for every $j$, by the ultrametric
inequality and continuity of each individual fraction at $x$.
For an arbitrary precision choose $n$ with $q_n$ above it and
then discard the tail at $x_n$. The same tail at $x$ vanishes
to that precision. This verifies convergence and gives
$\Phi_e(x)=z$. At any step two different sufficiently large choices
of $t_n$ yield points whose distances from $x_n$ have distinct
valuations, preserved by the later increments. Distinct infinite
binary choices give distinct limits.

\emph{Density on progressions.}
Write the prescribed progression as $L\equiv a\bmod 3^s M$,
$3\nmid M$. Choose a negative integer $x\equiv a\bmod3^s$
with $v(\Phi_e(x)-z)\ge h$, by a finite stage of the construction.
For large $t>s$, impose also $L\equiv x\bmod3^t$.
This costs relative density $3^{s-t}$. For $j\le t$ the changes
in $f_j$ have valuation at least
$t+\lambda_j-2\log_3(4|x|+j)\ge h$ by the same subtraction as
above. The change of $A$ also has valuation at least $h$, and
the tail at $x$ has this precision. Thus only the classes
\[
 v(4L-j)\ge2j-5-h+1,\qquad j>t,\quad j\in I
\]
can obstruct \eqref{eq:ternary-target}. Their upper natural
density is $O_h(3^{-2t})$. Indeed for $1\le L\le X$ the
condition $3^{2j-4-h}\le4X+j$ permits $O_h(1+\log X)$
indices, and counting each progression costs an additive error
of at most one. The same estimate with a constant depending on
the fixed progression holds for relative densities. This leaves
strictly positive lower relative density.

For existence of the density, cut the sum at any large $t$.
The discarded terms affect membership on a set of upper density
$O_h(3^{-2t})$. For each retained denominator remove its class
$4L\equiv j\bmod3^u$, at total upper density at most $t3^{-u}$.
Elsewhere the truncated test is periodic modulo
$3^{2u+\max(0,h)+1}$ by subtraction of fractions and the
integrality of $A$. Letting $u$ and then $t$ tend to infinity
makes the upper and lower densities agree. The same approximations
hold in each fixed progression.
\end{proof}

\subsection{Finite fibres away from very close approaches to poles}
\label{sec:thin-fibres}
The preceding construction produces many nonintegral zeros. To
understand which ones could be relevant for the original equality
we quantify how closely they must approach the poles. We retain
$\Phi_e$, $I$, $v$, $\lambda_i$ and $c_i$ from
Section~\ref{sec:dense-local}. Write $h_i(x)=v(4x-i)$, and for
$0<\theta<1$ and an integer $N\ge1$ put
\[
 K_{\theta,N}=\{x\in\mathbb Z_3:
                h_i(x)\le N+i^\theta\ \text{for all }i\in I\}.
\]
This is compact, since each prohibited condition is a residue
class. No point is a pole. The bound $\lambda_i\ge 2i-5$ for
$i\ge20$ implies uniform convergence of the sum on this set.

\begin{theorem}[Finiteness on compact sets of controlled approximation]
\label{thm:thin-fibres}
For each $e$, $\theta$, $N$ and $z\in\mathbb Q_3$, the equation
$\Phi_e(x)=z$ has only finitely many solutions on $K_{\theta,N}$.
For any fixed $z$, the entire fibre in the domain of $\Phi_e$
has Hausdorff dimension zero in the metric $|x-y|_3=3^{-v(x-y)}$.
Outside a countable subset of the fibre, for every $0<\theta<1$
there are infinitely many $i\in I$ such that
\[
                         v(4x-i)>i^\theta.
\]
Every algebraic point in the domain belongs to some $K_{\theta,N}$
for each fixed $\theta$.
\end{theorem}
\begin{proof}
\emph{Expansions with controlled remainders.}
Write $K=K_{\theta,N}$. If $A(X)=\sum_{m\ge0}a_m^*X^m$, put
$A_j(x)=\sum_{m\ge j}\binom mj a_m^*x^{m-j}$ and
\[
 T_j(x)=A_j(x)+\sum_{i\in I}
                 \frac{(-4)^j c_i}{(4x-i)^{j+1}}\qquad(j\ge0).
\]
For each fixed $j$ this converges uniformly on $K$, since
$\lambda_i-(j+1)(N+i^\theta)\to+\infty$. The $A_j$ are integral.
For $x,y\in K$ put $t=y-x$. Expanding a single fraction through
degree $m$ leaves exactly
\[
 \frac{(-4t)^{m+1}c_i}{(4x-i)^{m+1}(4y-i)}.
\]
Its valuation is at least
$(m+1)v(t)+\lambda_i-(m+2)(N+i^\theta)$. The part of the
regular series of degree above $m$ after translation has
valuation at least $(m+1)v(t)$, by the binomial theorem. Thus
\begin{equation}\label{eq:thin-taylor}
 v\left(\Phi_e(y)-\sum_{j=0}^m T_j(x)t^j\right)
           \ge (m+1)v(t)-C_m
\end{equation}
for a finite constant $C_m$ independent of $x,y$. One can take
$C_m$ to be the maximum of zero and all
$(m+2)(N+i^\theta)-\lambda_i$.

\emph{Some coefficient of positive order is nonzero.}
Fix $x\in K$ and abbreviate $h_i=h_i(x)$. Choose a positive $m_0$
such that $-m_0\equiv x\bmod 3^5$. Lemma~\ref{lem:ternary-dense-residues}
gives a fixed index $i_0=3^t-4m_0$ with $t\ge5$,
$h_{i_0}\ge5$ and $\lambda_{i_0}<+\infty$. For each large
positive integer $b$ consider the other indices
\[
 \mathcal B_b=\{i\in I\setminus\{i_0\}: h_i\ge5,\
                                    \lambda_i\le(b+1)h_i\}.
\]
We show that for all sufficiently large $b$
\begin{equation}\label{eq:thin-cost}
 \sum_{i\in\mathcal B_b}(1+v(i-i_0))<b/2.
\end{equation}
This bound allows us to cancel competing fractions by a polynomial
of degree below $b$ while preserving the contribution of $i_0$.

Each such $i$ satisfies $i\le (b+1)h_i+19$, by the lower bound
for $\lambda_i$ for $i\ge20$. In particular
\[
 i\le (b+1)N+19+(b+1)i^\theta .
\]
Either $i\le2((b+1)N+19)$ or $i^{1-\theta}<2(b+1)$.
Choose an integer $r$ with $3^r$ strictly larger than $i_0$
and both bounds on $i$, taking the least such $r\ge5$.
Then $r=O_{\theta,N,i_0}(\log(b+2))$. At most one index has
$h_i>r$, as any two would agree modulo $3^r$. Its contribution
is at most $1+r$.

For $5\le h\le r$ put $U_h=(b+1)h+19$. Indices with $h_i=h$
lie in one class modulo $3^h$ up to $U_h$, giving at most
$1+U_h/3^h$ indices. For each $u>h$ those with $v(i-i_0)\ge u$
lie in a single class modulo $3^u$. Since $i\ne i_0$ and
$|i-i_0|<3^r$, only $u\le r$ need be counted. The cost for this
height is at most
\[
 (1+h)(1+U_h/3^h)+\sum_{u=h+1}^r(1+U_h/3^u)
 \le 1+h+r+(h+3/2)U_h/3^h .
\]
Summing gives a bound of
\[
 (b+1)\sum_{h\ge5}\frac{h(h+3/2)}{3^h}+O(1+r^2)
                 =(b+1)\frac{157}{648}+O(1+r^2).
\]
Indeed putting $h=5+j$ gives $3^{-5}$ times the sum of
$(j^2+23j/2+65/2)3^{-j}$. The three geometric moments of
orders zero, one and two are $3/2,3/4,3/2$, by differentiating
$(1-X)^{-1}$ and setting $X=1/3$. Since $r^2=o(b)$ this proves
\eqref{eq:thin-cost}.

Form $P_b(X)=\prod_{i\in\mathcal B_b}(4X-i)$ of degree $d_b<b/2$.
Write $p_j$ for the coefficient of $t^j$ in $P_b(x+t)$. Consider
\[
                   \sum_{j=0}^{d_b}p_jT_{b-j}(x).
\]
This is a finite combination of convergent series. Its regular
part is integral. For index $i$ the contribution is exactly
\[
 \frac{(-4)^b c_i}{(4x-i)^{b+1}}
     \sum_{j=0}^{d_b} p_j\left(\frac{i-4x}{4}\right)^j
     =\frac{(-4)^b c_i P_b(i/4)}{(4x-i)^{b+1}} .
\]
Every index in $\mathcal B_b$ drops out. For $i_0$ the valuation is
\[
 \lambda_{i_0}-(b+1)h_{i_0}
            +\sum_{i\in\mathcal B_b}v(i_0-i)
 <\lambda_{i_0}-5(b+1)+b/2<-4(b+1)
\]
once $b>2\lambda_{i_0}$. For all other surviving indices the
valuation is at least $-4(b+1)$, since $P_b(i/4)$ is integral,
$\lambda_i\ge0$ and either $h_i\le4$ or $\lambda_i>(b+1)h_i$.
The unique smallest valuation prevents cancellation. As $b-d_b>b/2$,
this proves $T_j(x)\ne0$ for arbitrarily large $j$.

\emph{Finiteness and dimension.}
Let $j$ be the first positive order for which $T_j(x)\ne0$.
By \eqref{eq:thin-taylor}, for $y\in K$, $y\ne x$ and
$v(y-x)>C_j+v(T_j(x))$,
\begin{equation}\label{eq:thin-isolation}
 v(\Phi_e(y)-\Phi_e(x))=v(T_j(x))+jv(y-x).
\end{equation}
Thus every point is isolated in its fibre on $K$. By continuity
that fibre is closed, hence compact. Its isolating neighbourhoods
have a finite subcover, proving finiteness.

For fixed $\theta$ the union of these finite fibres over $N$ is
countable. Outside it a point must have $h_i(x)>i^\theta$ for
infinitely many $i$, since any finite exceptions could be absorbed
into $N$. Take the union of the countable exceptions for
$\theta=1-1/j$, $j\ge2$, to obtain the simultaneous assertion.
For a single fixed $\theta$ and each cutoff $T$ the exceptional
approximations with $i>T$ are covered by the discs
\[
 x\equiv i/4\bmod 3^{1+\lfloor i^\theta\rfloor},\qquad i\in I,\quad i>T.
\]
For every $\sigma>0$ the sum of the $\sigma$th powers of their
diameters is at most $\sum_{i>T}3^{-\sigma i^\theta}$, which
tends to zero by comparison with $\sum i^{-2}$. The countable
remainder can be covered by discs with diameters to this power
at most $\varepsilon 2^{-j}$ at its $j$th point for arbitrary
$\varepsilon>0$. This is exactly the vanishing of the Hausdorff
measure of every positive order.

Finally suppose $x$ is algebraic, with irreducible integral
polynomial $P$ of degree $d$. Then $4^dP(i/4)$ is a nonzero
integer, since a rational root would force $x=i/4$, outside the
domain. Factoring $P(i/4)-P(x)$ over $\mathbb Z_3$ gives
\[
 3^{h_i(x)}\le |4^d P(i/4)|\le C(P)(1+i)^d ,
\]
where the absolute value is ordinary and one can take $C(P)$
to be $4^d$ times the sum of the absolute coefficients. Thus
$h_i(x)=O_P(1+\log i)$, which gives the last assertion.
\end{proof}

\begin{corollary}[Repeated integral values]\label{cor:thin-return}
Fix a positive integer $L$. Let $j\ge1$ be the first positive
order with $T_j(L)\ne0$, and set $a=v(T_j(L))$.
If $L'\ne L$ is a positive integer with $\Phi_e(L')=\Phi_e(L)$,
then for all sufficiently large $s=v(L'-L)$ one has
\begin{equation}\label{eq:thin-return}
 L'\ge\frac14\,3^{\,2(3^s+4L)-5-js-a}.
\end{equation}
In particular the bound applies to any two positive arguments
at which $H_e$ vanishes, with the first argument fixed.
\end{corollary}
\begin{proof}
The preceding theorem gives such a $j$. Take $3^s>4L+20$ and
write $t=L'-L$. Expand the regular term and all fractions with
$h_i(L)<s$ about $L$ through order $j$. For these indices
$h_i(L')=h_i(L)$, so their total remainder has valuation at least
$(j+1)s-C_j$ using any $K_{\theta,N}$ containing $L$ in the
definition of $C_j$. For large $s$ this exceeds $a+js$.
Every remaining index satisfies $i\equiv4L\bmod 3^s$, and $i=4L$
is excluded by $4\nmid i$. Hence $i\ge3^s+4L$. Each of its
Taylor terms through order $j$ at $L$ has valuation at least
\[
 2i-5-(j+1)\log_3(4L+i)>a+js
\]
for all sufficiently large $s$, since the left side increases
for large $i$ and its value at $3^s+4L$ grows faster than $js$.

The sum of the full Taylor terms equals
$\Phi_e(L)+T_j(L)t^j$. For the second summand to cancel there must
be a remaining index with $v(f_i(L'))\le a+js$. Thus
\[
 3^{2i-5-a-js}\le 3^{h_i(L')}\le |4L'-i|.
\]
For large $s$ the first quantity exceeds $i$ uniformly for
$i\ge3^s+4L$, since $2i-\log_3 i$ increases there. Hence
$4L'>i$ and \eqref{eq:thin-return} follows.
\end{proof}

The uniform bound on approximation to the poles in Theorem~\ref{thm:thin-fibres}
cannot simply be removed. For example $L=(3^s+1)/4$ for odd
$s$ has $h_1(L)=s$. Thus no fixed $N$ covers all positive integers. A bound restricted
to solutions would require another argument.

\subsection{The linear coefficient at every positive integer}
\label{sec:integral-jet}
We now determine the order $j$ in Corollary~\ref{cor:thin-return}
without any assumption on the digits of the centre. Keep
$e\in\{-1,0,1\}$ and $v=v_3$. Write
$\mathcal H_r=\sum_{u=1}^r 1/u$ for the ordinary harmonic numbers.
For $L\ge1$ an integer, set
\[
 n=3L+e,\quad d=\lfloor\log_3\max(4L,20)\rfloor,\quad
 U_e(L)=\frac{M_e(L)}{(-1)^L g_L L^{\kappa_e}3^{\mu_e}},
\]
so $\Phi_e(L)=U_e(L)D(n)$. Recall $\beta_n=3b_{3n}-b_n$ from
Theorem~\ref{thm:ternary-prefix-cuts}. Define
\[
 R_e(L)=\frac{M'_e(L)}{M_e(L)}-\frac{\kappa_e}{L}
                       -4(\mathcal H_{4L}-\mathcal H_L).
\]

\begin{theorem}[Simple integral centres]\label{thm:integral-jet}
For every such $e,L$ the first coefficient in \eqref{eq:thin-taylor}
is a nonzero rational number. More precisely,
\begin{equation}\label{eq:integral-jet}
 T_1(L)=U_e(L)\bigl(3\beta_n+D(n)R_e(L)\bigr),\qquad
 -2d\le v(T_1(L))\le 17n+2 .
\end{equation}
Thus $j=1$ in \eqref{eq:thin-isolation} at every positive integer,
including any zero. This statement concerns the expansion with
controlled remainders. It does not assume continuity throughout
the domain of $\Phi_e$.
\end{theorem}
\begin{proof}
\emph{Extracting the coefficient along one sequence.}
For $s>d$ and $q=3^s$ we claim
\begin{equation}\label{eq:integral-jet-extract}
 v\big(\Phi_e(L+q)-\Phi_e(L)-qT_1(L)\big)\ge 2s-3d.
\end{equation}
For every $i\in I$,
$3^{h_i(L)}\le |4L-i|\le\max(4L,i)$. Hence for
$i\le\max(4L,20)$ we have $h_i(L)\le d$ and $\lambda_i\ge0$.
For larger $i$, use $h_i(L)\le\log_3 i$ and
$\lambda_i\ge2i-5$. We shall use the inequality
\[
 2i-5>4\log_3(4i)\qquad(i\ge20),
\]
which holds at $20$ since $80<3^4$ and persists because the
derivative of the right side is $4/(i\log 3)<2$. In particular
$\lambda_i-kh_i(L)\ge-kd$ for $k=2,3$. Taking $k=2$ in the
defining series for $T_1(L)$ gives the lower bound in
\eqref{eq:integral-jet}.

The regular series has remainder of valuation at least $2s$.
For an individual fraction the exact remainder is
\[
 f_i(L+q)-f_i(L)-q f_i'(L)
       =\frac{16q^2c_i}{(4L-i)^2(4L+4q-i)} .
\]
If $h_i(L)<s$ then $h_i(L+q)=h_i(L)$ and $k=3$ gives the
required bound. Otherwise $i\equiv4L\bmod q$, with $q>4L$
and $i\ne4L$, so $i\ge4L+q>20$. Both denominators before
taking powers have ordinary absolute value at most $4i$,
since $4L+4q\le4i$. Thus the remainder has valuation at least
$2s+2i-5-3\log_3(4i)>2s$. Summation proves
\eqref{eq:integral-jet-extract}, giving
\[
 T_1(L)=\lim_{s\to\infty}\frac{\Phi_e(L+3^s)-\Phi_e(L)}{3^s}
 \quad\text{in }\mathbb Q_3.
\]

\emph{Evaluation by a normalized shift.}
Put $t=\lfloor\log_3(3n)\rfloor$. Since $3n\ge 9L-3\ge4L$,
$t$ bounds the valuations of $1,\ldots,4L$. Take
$s>\max(d,t)$. Apply \eqref{eq:positive-prefix-linear} with
prefix $n$, exponent $s+1$ and multiplier $1$. Its weight
condition holds since $w_3(1)=1$ and $3^{s+1}-3(s+1)-3\ge1$
for $s\ge3$. Consequently
\[
 \frac{D(n+3q)}{(-1)^qg_q}
      \equiv D(n)+3q\beta_n \pmod{3^{2(s+1-t)}} .
\]
Direct cancellation in $g_j=(4j)!/(j!)^4$ gives
\begin{align*}
 \frac{g_qg_L}{g_{L+q}}
  &=\frac{\prod_{u=1}^{L}(1+q/u)^4}
          {\prod_{u=1}^{4L}(1+4q/u)}
   \equiv 1-4q(\mathcal H_{4L}-\mathcal H_L)
                              \pmod{3^{2(s-t)}} .
\end{align*}
Indeed every increment has valuation at least $s-t$, and
$(1+z)^{-1}=1-z+z^2/(1+z)$ for these increments. All products
of two or more increments vanish at the indicated precision.
Likewise, modulo $3^{2(s-t)}$,
\[
 (1+q/L)^{-\kappa_e}\equiv1-q\kappa_e/L,\qquad
 \frac{M_e(L+q)}{M_e(L)}\equiv1+q\frac{M'_e(L)}{M_e(L)} .
\]
For $e=-1$ the second ratio is $1+4q/(4L-2)$, for $e=0$
it is $1$, and for $e=1$ it is $(1+3q/(1+3L))^4$.
Here $4L-2\le4L$ and $1+3L$ is a ternary unit. Multiplying
the four expansions is legitimate since $v(\beta_n)\ge-t$
by the proof of Theorem~\ref{thm:ternary-prefix-cuts}. In fact
\begin{align*}
 \frac{\Phi_e(L+q)}{U_e(L)}
 &=\frac{D(n+3q)}{(-1)^qg_q}\,\frac{g_qg_L}{g_{L+q}}\,
   (1+q/L)^{-\kappa_e}\frac{M_e(L+q)}{M_e(L)}\\
 &\equiv D(n)+q\bigl(3\beta_n+D(n)R_e(L)\bigr)
                                      \pmod{3^{2(s-t)}} .
\end{align*}
The sign uses $(-1)^{L+q}=(-1)^L(-1)^q$. Subtracting $D(n)$
and dividing by $q$ leaves precision $s-2t$, which tends to
infinity for fixed $L$. The preceding limit proves the formula.

\emph{Noncancellation at two.}
Put $b=\lfloor\log_2 L\rfloor$. By the proof of
Lemma~\ref{p:jet},
$v_2(b_j)=2-\lfloor\log_2 j\rfloor$ for $j\ge1$.
Since $\lfloor\log_2(3n)\rfloor>\lfloor\log_2 n\rfloor$, the
two terms in $\beta_n$ have unequal valuations and
\[
 v_2(3\beta_n)=2-\lfloor\log_2(3n)\rfloor
              \le 2-\lfloor\log_2(4L)\rfloor=-b.
\]
Every $4/u$ with $L<u\le4L$ has valuation at least $-b$,
as does $\kappa_e/L$. The three possible logarithmic derivatives
of $M_e$ are $4/(4L-2)$, $0$ and $12/(1+3L)$. The first has
valuation $1$, and the last has valuation at least $-b$ because
$1+3L\le4L$. Thus $v_2(R_e(L))\ge-b$. Both $a_{3n}$ and $a_n$
are odd by Section~\ref{p:prelim}, so
\[
 v_2(D(n)R_e(L))\ge1-b>v_2(3\beta_n).
\]
This proves nonvanishing, also for $D(n)=0$ and for $L=1,2$.

\emph{An explicit upper bound.}
Put $B=\operatorname{lcm}(1,\ldots,3n)$ and
$J=3\beta_n+D(n)R_e(L)$. The denominators in $R_e(L)$ divide
$B$ because $4L\le3n$. By the proof of
Lemma~\ref{p:jet}, $B b_n,B b_{3n}\in\mathbb Z$,
$B\le4^{3n}$ and $|b_j|<15\cdot100^j$ for $j\ge1$.
Thus $BJ$ is a nonzero integer. In ordinary absolute value,
\[
 |R_e(L)|\le 12+3+4\frac{3L}{L}\le 30,\qquad
 |D(n)|\le(22/5)(11^{3n}+11^n)<5\cdot11^{3n}
\]
by Lemma~\ref{p:size}. It follows that
\[
 3^{v(BJ)}\le |BJ|
 <4^{3n}\bigl(180\cdot100^{3n}+150\cdot11^{3n}\bigr)
 \le330\cdot400^{3n}<3^{17n+6},
\]
since $400^3<3^{17}$ and $330<3^6$. We have $v(B)=t$,
$v(M_e(L))\le t$ in every case and $\mu_e\ge3$. Hence
\[
 v(T_1(L))=v(BJ)-t+v(M_e(L))-v(g_L)-\kappa_e v(L)-\mu_e
 \le17n+2 .
\]
\end{proof}

\begin{corollary}[Effective precision and return height]
\label{cor:integral-jet-return}
Let $a=v(T_1(L))$ and let $L'\ne L$ be another positive integer.
Set $s=v(L'-L)$, $I_0=4L+3^s$. Suppose
\[
 s>\max(d,a+3d).
\]
It suffices to take $s\ge17n+3+3d$. Then
\begin{equation}\label{eq:integral-jet-range}
 4L'<I_0+3^{2I_0-5-s-a}
 \quad\Longrightarrow\quad
 v\bigl(\Phi_e(L')-\Phi_e(L)\bigr)=a+s .
\end{equation}
In particular, $\Phi_e(L')=\Phi_e(L)$ requires
$4L'\ge I_0+3^{2I_0-5-s-a}$. If $D(n)=0$, throughout the
strict range in \eqref{eq:integral-jet-range} we have
\[
 v(D(3L'+e))=a+s+\mu_e+v(g_{L'})+\kappa_e v(L')-v(M_e(L')) .
\]
\end{corollary}
\begin{proof}
Write $u=L'-L$. As in \eqref{eq:integral-jet-extract}, the regular
series and all fractions with $h_i(L)<s$ have total remainder
of valuation at least $2s-3d>a+s$ after the linear terms.
For $h_i(L)\ge s$ one has $i\ge I_0>20$ and
$s\le h_i(L)\le\log_3 i$. Both $f_i(L)$ and $u f_i'(L)$
have valuation at least
\[
 2i-5-2\log_3 i>2\log_3 i\ge2s>a+s .
\]
Suppose $v(f_i(L'))\le a+s$ for such an index. Then
\[
 |4L'-i|\ge3^{h_i(L')}\ge3^{2i-5-s-a}>i ,
\]
where the strict inequality follows from $a<s\le\log_3 i$
and $2i-5>4\log_3(4i)$. Positivity of $L'$ rules out
$4L'-i<0$, so $4L'\ge i+3^{2i-5-s-a}\ge I_0+3^{2I_0-5-s-a}$.
Under the strict height bound no such index exists. Consequently
the entire remainder has valuation greater than $a+s$, whereas
$uT_1(L)$ has valuation exactly $a+s$. This proves
\eqref{eq:integral-jet-range}. Substitution of
$\Phi_e(L')=U_e(L')D(3L'+e)$ proves the last identity.
\end{proof}

\section{Uniformity in the denominator bounds}
\subsection{Uniform counting at a nearly linear pole threshold}
\label{sec:uniform-pole-count}
Many zeros can share one initial string, and a discarded fraction
can have large derivatives even when its value is small. We control
the two effects together by computing a degree at each disc and
using exactly that order of divided difference there.

Keep $e$ fixed. Use the normalized function $\Phi_e$, the regular
part $A$, the coefficients $c_i$, the index set $I$ and the heights
$h_i(x)=v(4x-i)$ from Sections~\ref{sec:dense-local}
and~\ref{sec:thin-fibres}, where $v=v_3$. Write $\lambda_i=v(c_i)$,
with valuation $+\infty$ for zero coefficients. Let $Z(X)$ be a
restricted series over $\mathbb Q_3$ such that, for some integer $a\ge0$,
\begin{equation}\label{eq:budget-regular}
 3^a(A-Z)\in\mathbb Z_3\langle X\rangle,\qquad
 3^a(A-Z)\equiv\omega\pmod3
 \quad\text{coefficientwise},\qquad \omega\in\mathbb Z_3^\times .
\end{equation}
Here brackets $\langle X\rangle$ denote power series with coefficients
tending to zero. This includes $Z=0$ with $a=0$ and every constant
$Z$ outside $\epsilon_e+3\mathbb Z_3$. We shall count small values of
$\Psi=3^a(\Phi_e-Z)$ on the domain of $\Phi_e$. The orders of its
pole coefficients are $\lambda_i+a$.

\begin{theorem}[A degree bound independent of the final precision]
\label{thm:pole-degree-budget}
Let $r\ge3$, $k\ge1$ and $20\le T<3^{d_r}$ be integers, where
$d_3=20$ and $d_{b+1}=2^{d_b}$. Impose the conditions
\begin{equation}\label{eq:budget-hyp}
 \begin{aligned}
 h_i(x)&<k &&(i\in I,\ i\le T),\\
 \lambda_i+a&\ge r\max\{k,h_i(x)\} &&(i\in I,\ i>T).
 \end{aligned}
\end{equation}
For each integer $s\ge k$, the points satisfying
$v(\Psi(x))\ge (r-1)s$ under \eqref{eq:budget-hyp} occupy at
most $T-\lfloor T/4\rfloor$ classes modulo $3^s$. The same number
bounds the total number of distinct exact zeros under
\eqref{eq:budget-hyp}.
\end{theorem}
\begin{proof}
Let $Q_T=\prod_{i\in I,\ i\le T}(4X-i)$ and put
\[
 U=3^a(A-Z)+\sum_{\substack{i\in I\\i\le T}}
                      \frac{3^ac_i}{4X-i},\qquad V=Q_T U .
\]
By \eqref{eq:budget-regular} and $\lambda_i\ge2$,
$V$ is restricted integral and reduces to $\omega Q_T$ of
degree $T-\lfloor T/4\rfloor$.

\emph{Degree on an occupied disc.}
Fix one class $X=z+3^kY$ containing a point of the test, with
$0\le z<3^k$. The first condition of \eqref{eq:budget-hyp}
gives $H_i=v(4z-i)<k$ for every $i\in I$ up to $T$, and
$h_i(X)=H_i$ throughout this disc. Each reciprocal has a geometric
expansion in $Y$ because $v(4\cdot3^k/(4z-i))=k-H_i>0$.
Use $w$ for the least coefficient valuation in this coordinate.
By the second condition of \eqref{eq:budget-hyp} each omitted
term at a point of the test has valuation at least $(r-1)k$.
It follows that $v(U(x))\ge(r-1)k>0$ there. The regular part is a
unit, so some $H_i\ge\lambda_i+a$.

For $b\ge2$ consider the scores $bH_i-\lambda_i-a$ for $i\le T$.
Their maximum is at least two. There is an order $2\le b\le r$
at which the maximum is unique, by the consecutive-tie argument
in the proof of Theorem~\ref{thm:ternary-cover}. In fact,
subtracting $a$ from every score preserves ties. At order two
a tie forces the next maximizing heights to be at least $d_3$.
A tie at each order through $b\ge3$ forces height at least
$d_{b+1}$ at the next order. At a tie at order $r$ the larger
index would therefore exceed $3^{d_r}>T$. These deductions use
only the positive lower bound on the maximum, the table of
Theorem~\ref{thm:global-poles} and $\lambda_i\ge2i-5$ for $i>20$.

Write $S$ for the maximum at the first such $b$. The coefficient
of $Y^j$ contributed by an individual pole is
\[
 \frac{3^ac_i(-4\cdot3^k)^j}{(4z-i)^{j+1}},
 \qquad
 v=jk+\lambda_i+a-(j+1)H_i.
\]
For $j=b-1$ its minimum order is $(b-1)k-S$ and is attained once.
At every $j\ge b$ the order at each index has increased by
$(j-b+1)(k-H_i)\ge1$. The regular coefficients at positive
orders $j$ have valuation at least $jk+1$ by the binomial
theorem and \eqref{eq:budget-regular}. Hence
\[
 w(U)\le (b-1)k-S\le(r-1)k-2,\qquad
 D:=\deg\big(3^{-w(U)}U(z+3^kY)\bmod3\big)\le b-1.
\]
The degree $D$ is positive, since a constant nonzero reduction
would give $v(U(x))=w(U)$ everywhere on the disc. Each factor
$4X-i$ of $Q_T$ becomes a unit constant modulo three after
division by $3^{H_i}$. Consequently $D$ is also the reduced
degree of $V$ on this disc after division by its content.

\emph{How many further classes can occur on the disc.}
Suppose $m=D+1$ points $x_j=z+3^ky_j$ of the test are distinct
modulo $3^s$. In particular $s>k$. Take the divided difference
on $y_1,\ldots,y_m$ in the variable $Y$, as in
Theorem~\ref{thm:pole-orders}. Applied to $U(z+3^kY)$ it has
valuation exactly $w(U)$. Indeed monomials of degree below $D$
give zero, $Y^D$ gives one, and every higher monomial gives an
integral value multiplied by a coefficient of valuation strictly
greater than $w(U)$. The restricted series allows passage to the
limit in this finite linear combination.

For $i>T$ the contribution of the $i$th fraction is
\[
 \frac{3^ac_i(-4\cdot3^k)^D}{\prod_{j=1}^m(4x_j-i)}.
\]
If $H=\max_j h_i(x_j)$, its valuation is at least
\[
 Dk+r\max(k,H)-mH\ \ge\ Dk+(r-m)k=(r-1)k ,
\]
where $m\le r$. The tail converges at each point and therefore
also after this divided difference. On the other hand, applying
the divided difference to the values of $\Psi$ gives valuation at
least
\[
 (r-1)s-D(s-k-1)\ge(r-1)k
\]
since $v(y_j-y_l)\le s-k-1$ for $j\ne l$. This contradicts
$w(U)\le(r-1)k-2$. Thus the disc contributes at most $D$
classes, including when $s=k$.

As in Theorem~\ref{thm:ternary-cover}, the sum of the reduced
degrees of $V$ at depth $k$ is at most $T-\lfloor T/4\rfloor$.
Indeed at each step a residue of multiplicity $t$ gives child
degree at most $t$ after substituting $Y=d+3Y'$ and dividing by
the coefficient content. The term of degree $t$ has valuation $t$
before division and the terms of larger degree have valuation
at least $t+1$. Summing proves the bound for the test. Any
finite collection of distinct exact zeros separates modulo $3^s$
for sufficiently large $s$, proving the last assertion.
\end{proof}

For explicit numerical thresholds define $E_0=1$,
$E_{j+1}=2^{E_j}$ for $j\ge0$, and put
\[
 \log_2^* u=\min\{j\ge0:u\le E_j\},\qquad
 \ell(u)=\max\{4,\log_2^*u\}\qquad (u\ge1).
\]
We shall use the following slightly sharper version of the pole
estimate, with $L(i)$ the ternary length:
\begin{equation}\label{eq:budget-linear}
             \lambda_i\ge 3i-10-4L(i)\qquad(i\in I,\ i\ge20).
\end{equation}
Indeed the proof of Theorem~\ref{thm:global-poles} gives
$v(B_{j,i,d})\ge3j-d-1-4L(j)$ and the same bound at $3i$.
In \eqref{eq:global-residue} the starting indices are at least
$i$ and $d\le3$. For $j\ge i$, one has
$3j-4L(j)\ge3i-4L(i)-1$. This follows because successive
increments are $3$, except for an increment of $-1$ at a power
of three, and no two such decreases are consecutive.
The other factors in \eqref{eq:global-residue} are integral and
normalization costs at most five digits. This proves
\eqref{eq:budget-linear}.

\begin{corollary}[A nearly linear uniform restriction]\label{cor:pole-near-linear}
Let $N\ge1$ be an integer and $B=\max\{4,2+\log_2^*N\}$.
The total number of solutions of $\Phi_e(x)=Z(x)$ with
\begin{equation}\label{eq:budget-envelope}
 h_i(x)\le N+\frac{3i}{\ell(i)}\qquad(i\in I)
\end{equation}
is at most $6NB^2$, uniformly in the target satisfying
\eqref{eq:budget-regular}. For all integers $s\ge 2+N+6NB^2$
the same bound holds for the number of classes modulo $3^s$
meeting \eqref{eq:budget-envelope} and $v(\Psi(x))\ge (B-2)s$.
\end{corollary}
\begin{proof}
Set $T_0=4NB^2$ and $l=\ell(T_0)$. Then $4\le l\le B$.
Indeed $N\le E_{B-2}$ and $4B^2E_{B-2}\le E_B$.
For the last inequality $4B^2\le E_{B-1}$ at $B\ge5$,
first at $5$ and then by induction since
$2^{4B^2}\ge4(B+1)^2$. Also $E_{B-1}^2\le2^{E_{B-1}}$.
For $B=4$ use $4\cdot16\cdot4<65536$ directly.

Take $T=T_0$ unless $l>4$ and $T_0<2E_{l-1}$, in which
case take $T=2T_0$. In that case $2E_{l-1}<T<4E_{l-1}\le E_l$,
so in both cases $\ell(T)=l$. For $i\le T$ we have
$i/\ell(i)\le T/l$. To see this for $\ell(i)<l$, the numbers
$E_j/j$ increase for $j\ge4$ since $2^{E_j}\ge2E_j$.
Thus $i/\ell(i)\le E_{l-1}/(l-1)\le T/l$.

Choose $r=l-1$ and $k=N+\lfloor3T/l\rfloor+1$. Since
$d_3=20>E_3=16$, induction gives $d_r>E_r$ and hence
$T\le E_l=2^{E_r}<3^{d_r}$. The first condition of
\eqref{eq:budget-hyp} holds by construction. For $i>T$,
\[
 \max(k,h_i(x))\le N+1+3i/l,\qquad
 10+4L(i)\le 14+4\log_3 i\le 2i/l .
\]
For the last inequality $i\ge4l^2$ suffices. At $i=4l^2$
it reads $14+4\log_3(4l^2)\le8l$, true at $l=4$ and preserved
since $8/(l\log 3)<8$. The derivative $4/(i\log3)$ is less
than $2/l$ for larger $i$. Therefore \eqref{eq:budget-linear}
gives
\[
 \lambda_i-r\max(k,h_i(x))
 \ge 3i-\frac{2i}{l}-(l-1)(N+1+3i/l)
 =i/l-(l-1)(N+1)>0
\]
by $i>4NB^2$ and $B\ge l$. The theorem applies, since
$k\le N+1+6NB^2$ and $r-1\le B-2$. The cutoff is a multiple
of four, so $T-\lfloor T/4\rfloor=3T/4\le6NB^2$.
\end{proof}

There is also a bound with no restrictions on the finitely many
initial pole heights. It describes what would have to occur at
arbitrarily large indices if the uniform estimate were to fail.

\begin{corollary}[Large pole heights forced outside a finite set]
\label{cor:pole-spikes}
For every integer $M\ge20$, all but at most
\[
       (M-\lfloor M/4\rfloor)\frac{(\ell(M)-1)(\ell(M)-2)}2
\]
points of the fibre $\Phi_e(x)=Z(x)$ satisfy, for some $i\in I$
with $i>M$ and $c_i\ne0$,
\begin{equation}\label{eq:budget-spike}
 h_i(x)\ \ge\
 \frac{\lambda_i+a+2}{\ell(i)-1}\ \ge\
 \frac{3i-8-4L(i)+a}{\ell(i)-1}.
\end{equation}
Outside a countable subset of this fibre,
\eqref{eq:budget-spike} holds for infinitely many $i$.
For the integer equality take $Z=0$, $a=0$, $x=L\ge1$ and
$n=3L+e$. The index obtained for each nonexceptional solution
satisfies $i<4L$ and
\begin{equation}\label{eq:budget-spike-digits}
            4n\equiv3i+4e\pmod{3^{h_i(L)+1}} .
\end{equation}
\end{corollary}
\begin{proof}
Consider only zeros for which the first inequality of
\eqref{eq:budget-spike} fails at every nonzero pole coefficient
beyond $M$. For any fixed $b\ge2$ the scores
$S_{b,i}=bh_i(x)-\lambda_i-a$ tend to $-\infty$ on these
indices. Indeed, when $\ell(i)-1\ge2b$ they are less than or
equal to $1-(\lambda_i+a)/2$. Coefficients equal to zero give
score $-\infty$. There is an $i$ with $h_i(x)\ge\lambda_i+a$,
since the regular part is a unit. Thus the maximum at every
order exists and is at least two.

We verify that if $b$ is reached after ties at all orders from
$2$ to $b-1$, then every maximizing index $i$ at order $b$
satisfies $b\le\ell(i)-1$. For $b=2,3$ this uses $\ell(i)\ge4$.
For larger $b$, take a finite cutoff containing all maximizers
through order $b$. In the consecutive-tie argument of
Theorem~\ref{thm:ternary-cover} one may take the depth larger
than every height up to this cutoff and represent $x$ by an
integer modulo that power of three. The height argument up to
the last tie is independent of the final cutoff condition.
The larger index $j$ at the tie of order $b-1$ satisfies
$j>3^{d_{b-1}}>E_b$. Moreover $h_i(x)\ge h_j(x)$ by comparing
the scores at these two consecutive orders. Since
$3^{h_j(x)}>j$ and $4x\equiv i\equiv j\bmod 3^{h_j(x)}$,
one has $i\ge j$. Hence $\ell(i)\ge b+1$, as claimed.

Every maximizing index at a reached order therefore satisfies
$h_i(x)\ge(\lambda_i+a+2)/b\ge(\lambda_i+a+2)/(\ell(i)-1)$.
Consequently all such indices are at most $M$, and the first
order $b$ with a unique maximizing index must exist and satisfy
$b\le\ell(M)-1$. For any prescribed pair $(b,i)$ at most $b-1$
of our points can have the same strict maximum there. To verify
this directly, take the divided difference at $b$ distinct such
points. Its regular part is divisible by three by
\eqref{eq:budget-regular}. As in Theorem~\ref{thm:pole-orders},
the valuation of a pole contribution is the negative average
of its $b$ scores at these arguments. The contribution of $i$
has strictly negative valuation and is the unique term of least
valuation. This contradicts the vanishing of the divided
difference. Summing $b-1$ from $2$ to $\ell(M)-1$ over the
allowed indices proves the stated count. The second inequality
of \eqref{eq:budget-spike} follows from \eqref{eq:budget-linear},
and the countable assertion follows by union over $M$.

For an integer $L$ the maximizing index at order $b$ in the
preceding argument always has $3^{h_i(L)}>i$ by the same
height induction as in Theorem~\ref{thm:pole-orders}.
For clarity one may instead check this directly for every
$i>20$ satisfying \eqref{eq:budget-spike}. We have
$\lambda_i\ge2i-5$ and $\ell(i)-1\le\log_2 i$ for $i\ge21$.
Indeed the latter holds for $\ell(i)=4$ and for $\ell(i)\ge5$
use $i>E_{\ell(i)-1}$ and $E_{\ell(i)-2}\ge\ell(i)-1$.
For $i\ge21$,
$(\log_2 i)(\log_3 i)<2i-3$, first at $21$ and then by
$2\log i/(i\log2\log3)<2$. Thus $h_i(L)>\log_3 i$.
Since $4\nmid i$, an index $i\ge4L$ would give
$3^{h_i(L)}\le i-4L<i$. This proves $i<4L$, and multiplying
$4L\equiv i\bmod3^{h_i(L)}$ by three gives
\eqref{eq:budget-spike-digits}.
\end{proof}

In particular, at fixed $e$ the number of integral zeros avoiding
all the indicated large pole heights beyond $M$ is explicitly
bounded even when no upper bound on $n$ is imposed. The estimate
does not rule out a succession of integral zeros approaching
different poles with unbounded indices.

\subsection{Subtracting the degrees of discs that cannot occur}
\label{sec:pole-prune}
The degree in Theorem~\ref{thm:pole-degree-budget} includes many
discs around the poles that are forbidden by the height condition.
We now subtract their contributions. For a nonnegative integer
$t$, put $M(t)=t-\lfloor t/4\rfloor$. Write $U_t$ and $V_t$
for the functions $U$ and $V$ in that proof with cutoff $t$.

\begin{lemma}[Background values at separated centres]\label{lem:prune}
For integers $r\ge3$, $m\ge1$ put
\[
 K=(r-1)m,\qquad P=\max\{20,\lceil(rm+5)/2\rceil\}.
\]
Suppose $P<3^{d_r}$. Among the indices $i\in I$ with
$P<i<3^m$, at most $M(P)$ satisfy $v(U_P(i/4))\ge K$.
For any of the remaining indices, adjoining any finite subset
of the fractions at $j\in I$, $P<j<3^m$, $j\ne i$, preserves
the valuation at $i/4$.
\end{lemma}
\begin{proof}
For $j\le P$ one has $v(i-j)\le m-1$. Thus the disc at $i/4$
of depth $m$ contains no pole of $U_P$. When
$v(U_P(i/4))\ge(r-1)m$, apply the occupied-disc calculation
of Theorem~\ref{thm:pole-degree-budget} with $k=m$ and $T=P$.
Here the function tested is the finite sum $U_P$ itself. The
tail is zero, so its order bound holds without a condition on
any further height. In detail, a fraction must have nonpositive
order to cancel the regular unit. The unique maximum at one of
the orders $2,\ldots,r$ gives coefficient content of valuation
at most $(r-1)m-2$. A constant normalized reduction would
contradict the value at the centre. Thus $V_P$ has reduced
degree at least one on this disc. The centres lie in different
classes modulo $3^m$, and their degrees sum to at most $M(P)$.
Finally, a fraction added as in the statement has order at least
\[
 2(P+1)-5-(m-1)\ge(r-1)m+3 .
\]
This proves the valuation assertion.
\end{proof}

\begin{theorem}[Uniform reduction of the pole count]\label{thm:pruned-degree}
Keep the hypotheses of Theorem~\ref{thm:pole-degree-budget}.
Take $m=1+\lfloor\log_3 T\rfloor$, $K,P$ as in
Lemma~\ref{lem:prune}, and assume $P\le S\le T$ with $S$ integral.
Suppose that for $i\in I$, $S<i\le T$, integers $w_i$ satisfy
\begin{equation}\label{eq:disc-exclusion}
 K+2m\le w_i\le k,\qquad
 w_i+K\le\lambda_i+a,\qquad h_i(x)<w_i
\end{equation}
at the points being counted. Then the bound in that theorem,
both for exact zeros and for classes at every $s\ge k$, is
\[
                         M(S)+M(P).
\]
\end{theorem}
\begin{proof}
Remove from consideration the at most $M(P)$ exceptional indices
of Lemma~\ref{lem:prune}. At each remaining index $i>S$ let
$B_i$ be $U_T$ with just the fraction at $i$ deleted. By the lemma
$v(B_i(i/4))=b_i<K$. On $X=i/4+3^{w_i}Y$, the regular part
changes by a series of content divisible by $3^{w_i}$.
For $j\ne i$ the coefficient of degree $t\ge1$ in the fraction
at $j$ has order
\[
 \lambda_j+a+t w_i-(t+1)v(i-j)
 \ge w_i-2(m-1)+(t-1)(w_i-m+1)> K.
\]
Consequently $3^{-b_i}B_i$ reduces to a nonzero constant.
On this disc the numerator $V_T$ factors as
\[
 \left(\prod_{\substack{j\in I,\ j\le T\\j\ne i}}(4X-j)\right)
 \left(4\cdot3^{w_i}Y B_i(X)+3^a c_i\right).
\]
Each factor in the product has constant nonzero reduction after
division by $3^{v(i-j)}$. In the last factor divide by
$3^{w_i+b_i}$. The constant term then has order at least
$K-b_i>0$ and the reduction is a nonzero multiple of $Y$.
This disc therefore has reduced degree one.

All these discs are disjoint since their centres differ modulo
$3^m$. By \eqref{eq:disc-exclusion} none meets any occupied
depth-$k$ disc, since $w_i\le k$. For a finite family of disjoint
discs the sum of degrees is bounded by the initial degree, even
at different depths. Indeed, start at depth zero and apply the
child degree inequality only at vertices not yet selected, stopping
at every selected disc. Here the initial degree is $M(T)$. At
least $M(T)-M(S)-M(P)$ units of degree are already used.
The divided difference bound on each occupied disc now gives
the stated result.
\end{proof}

\begin{corollary}[A leading term uniform in the target]\label{cor:quarter}
Under \eqref{eq:budget-envelope}, for each $e$ the number of
distinct solutions of $\Phi_e(x)=Z(x)$ is at most
\[
             \frac N4+O\!\left(\frac{N}{\ell(N)}\right).
\]
The implied constant is independent of $Z,a,e$. This holds
also for the classes and precision in Corollary~\ref{cor:pole-near-linear}.
If one imposes $h_i(x)\le N$ for all $i\le T$ in addition,
where $T$ is the cutoff in its proof, the bound improves to
\[
           \frac N4+O\bigl(\log(2N)\ell(N)\bigr).
\]
In particular this last estimate applies to positive integral
arguments $L$ with $4L<3^{N+1}$.
\end{corollary}
\begin{proof}
Take $T,l,r,k,B$ as above and $m,K,P$ from
Theorem~\ref{thm:pruned-degree}. Let $l_0=\ell(\max(1,\lfloor N/3\rfloor))$.
If $N\ge K+2m$ set
\[
 S=\max\left\{P,
       \left\lceil\frac{N+11+4m+K}{3-3/l_0}\right\rceil\right\},
 \qquad w_i=N+1+\lfloor 3i/\ell(i)\rfloor .
\]
Assume $S\le T$. Since $i>S\ge N/3$ and $L(i)\le m$, we obtain
\[
 \lambda_i-w_i\ge (3-3/l_0)i-10-4m-N-1\ge K.
\]
Also $w_i\le k$ by $i/\ell(i)\le T/l$. The other inequalities
in \eqref{eq:disc-exclusion} follow from the hypotheses.
With the stronger restriction use $w_i=N+1$ and replace
$3-3/l_0$ by $3$ in $S$. In both cases the explicit bound is
$M(S)+M(P)$. For example at $N=10^6$,
$B=7$, $T=196000000$, $l=5$, $r=4$, $m=18$, $K=54$ and $P=39$.
The two cutoffs $S$ are $416724$ and $333379$, giving
$312573$ and $250065$ respectively.

For the asymptotics, $T\le8NB^2$, $m=O(\log(2N))$,
$r\le B=O(\ell(N))$ and $K+P=O(\ell(N)\log(2N))$.
For large $N$, $l_0\ge\ell(N)-1$ since
$E_{j-1}>3(E_{j-2}+1)$ for $j\ge5$.
Thus $S=N/3+O(N/\ell(N))$ in the first case and
$S=N/3+O(\ell(N)\log(2N))$ in the second. Both auxiliary
inequalities $N\ge K+2m$ and $S\le T$ hold for large $N$.
Use $M(S)=3S/4+O(1)$ and absorb the remaining finite range
by Corollary~\ref{cor:pole-near-linear}.

Finally $T<3^{N+1}$ for all sufficiently large $N$. For
$4L<3^{N+1}$ and $i\le T$, $0<|4L-i|<3^{N+1}$, so $h_i(L)\le N$.
For $i>T$ with $i<4L$ the same argument applies. Otherwise
$h_i(L)\le\log_3 i<3i/\ell(i)$ by the logarithmic estimate in
Corollary~\ref{cor:pole-spikes} and $\ell(i)\ge4$.
For the remaining finite range of $N$ the number of integers
in the interval is bounded independently of the target.
\end{proof}

\subsection{The last large denominator and the first possible tie}
\label{sec:last-pole}
We determine which pole controls the two-point divided difference
for a large range of indices. Here the target is zero.
Recall $h_i(x)=v(4x-i)$ and $\lambda_i=v(c_i)$, with $v=v_3$.
For an argument in the domain of $\Phi_e$ write
\[
 \mathcal J_e(x)=\{i\in I:2h_i(x)>\lambda_i\}.
\]
At a zero this set is nonempty. Otherwise every fraction has positive
valuation while $A$ is a unit. For an ordinary integer the set is
finite, by $h_i(x)\le \log_3(4|x|+i)$ and the linear lower bound
for $\lambda_i$. When it is finite and nonempty write
$p_e(x)=\max\mathcal J_e(x)$, an index which need not be prime.
Define
\[
 \mathcal B_{e,i}=A(i/4)+
       \sum_{\substack{j\in I\\ j<i}}\frac{c_j}{i-j},
 \qquad b_{e,i}=v(\mathcal B_{e,i}).
\]
We shall control the terms of larger index at the point $x$ itself.

\begin{theorem}[Separation up to a pole index of $3^{1514}$]
\label{thm:last-pole}
For each $e$ and $i\in I$ with $i\le3^{1514}$,
\[
 b_{e,i}=0\quad(i<20),\qquad
 -4\le b_{e,i}\le6\quad(20<i\le1537),\qquad
 -1514\le b_{e,i}<1528\quad(i>1537).
\]
If $\Phi_e(x)=0$ and $p_e(x)=i$ in this range, then
\begin{align}
 h_i(x)&=\lambda_i-b_{e,i},\label{eq:last-height}\\
 \frac{4x-i}{3^{h_i(x)}}&\equiv
 -\frac{3^{-\lambda_i}c_i}{3^{-b_{e,i}}\mathcal B_{e,i}}
 \pmod3 .\label{eq:last-unit}
\end{align}
Moreover $i$ is the unique maximizer of $2h_j(x)-\lambda_j$.
For fixed $e,i$ there is at most one such zero, even in the
extended domain. In particular, an integral zero at which the
maximum is tied must have a last index greater than $3^{1514}$.
\end{theorem}

\begin{lemma}\label{lem:normalization-bridge}
For $L\ge1$, $n=3L+e$, using Section~\ref{sec:ternary-suffix},
\[
 \mathfrak E(n)=v(\Phi_e(L))+
 \begin{cases}1+v(4L-1)&e=-1,\\0&e=0,1.\end{cases}
\]
\end{lemma}
\begin{proof}
Write $w=v(L)$, $G=v(g_L)$ and $g_m=(4m)!/(m!)^4$.
The quotient $g_{3L}/g_L$ is a unit. Cancelling the three
final factors of $(4n)!$ gives
\[
 \mathfrak C(n)=\frac{9(n-1)n^4 g_n}{4n(4n-1)(4n-2)}.
\]
For the shifts $-1,1$ the ratios $g_n/g_{3L}$ are
\[
 \frac{(3L)^4}{\prod_{j=0}^3(12L-j)}
 \quad\text{and}\quad
 \frac{\prod_{j=1}^4(12L+j)}{(3L+1)^4}.
\]
Their valuations are $2+3w-v(4L-1)$ and $1+v(4L+1)$.
Substitution gives
\[
\begin{array}{c|c|c}
e&v(\mathfrak C(n))-G&\mu_e+\kappa_e w-v(M_e(L))\\\hline
-1&3+3w-v(4L-1)-v(4L-2)&4+3w-v(4L-2)\\
0&5+3w&5+3w\\
1&3+w&3+w
\end{array}
\]
The last column equals $v(D(n))-G-v(\Phi_e(L))$ for nonzero
$D(n)$ by the definition of $H_e$. Subtract the second column.
At zeros both values in the assertion are infinite.
\end{proof}

\begin{lemma}[Projection to lower precision]\label{lem:projection}
Suppose $n\ge2$, $4n<3^{3051}$ and $\mathfrak E(n)\ge1528$.
Then the least residue of $4n$ modulo $3^{1522}$ either is at
most $4607$ or is at least $3^{1516}$.
\end{lemma}
\begin{proof}
For $j>1536$ with $j\le n$ the estimate
\eqref{eq:affine-beta} gives
$\beta_j^*-2303\ge2282+L(d)$ for a maximizing $d\in S_j$
as in Theorem~\ref{thm:affine-ternary}. The positive integer
$4n-d<3^{3051}$ has valuation at most $3050$. Therefore
$v(f_j(n))\ge2303+2282+L(d)-3050>1528$.
By \eqref{suffix:sum} and the lower bound $1720$ for the
denominator order, we obtain
\[
                  \mathfrak p_{1536}(n)\equiv0\pmod{3^{3248}}.
\]
We must check that the tree computed to precision $4024$ is
valid at this lower precision. A branch could otherwise stop
upon losing all its digits in a common coefficient division.

\emph{Uniform control of the coefficient divisions.}
Every node before a simple lift has depth at most ten.
Each such disc contains an integer $m\in[2,3^{10}+1]$.
The finite calculation below gives
\[
                 \max_{2\le m\le59050}v(D(m))=33 .
\]
At these $m$ we have $\mathfrak E(m)\le33$ since
$\mathfrak C(m)$ is integral. The omitted summands all have
order above $1528$, by the preceding argument. Every factor
$4m-d$ in the denominator is nonzero with absolute value
below $3^{12}$. In the interval $3\le d\le4607$ there are at
most $\lceil4605/3^a\rceil$ indices congruent to $4m$ modulo $3^a$.
Hence
\[
 v(\mathfrak p_{1536}(m))
 =\mathfrak E(m)+v(\mathfrak q_{1536}(m))
 \le 33+\sum_{a=1}^{11}\lceil4605/3^a\rceil
 =33+2308=2341.
\]
The minimum valuation of the coefficients on the unnormalized
disc is at most the order of this value. It equals the total
content removed along the path through the node, since each
substitution preserves all previously divided scalar factors.
Thus all coefficient divisions leave positive precision even
at $2900$. Inductively the reduced polynomials modulo three,
the derivative tests and the three branch choices do not change.
A simple lift at lower precision is the reduction of the unique
lift at the higher precision.

For each of the $3455$ pairs $(r,h)$ in
Theorem~\ref{thm:affine-ternary} the projected depth is
$h-(4024-3248)\ge2298-776=1522$. Form
$z_r=4r-3^{1522}\lfloor4r/3^{1522}\rfloor$.
There are $2318$ entries at most $4607$. Of the remaining $1137$
the smallest is at row $2282$ (starting at zero) and lies in
$[3^{1516},3^{1517})$. These integer comparisons prove the claim.
As a separate check we repeated the polynomial construction and
lifting at precision $2900$. Its entire list agrees, after sorting,
with $(r\bmod3^{h-1124},h-1124)$ from the original computation.

\emph{Verification of the finite maximum.}
For $2\le m\le531442$ compute $D(m)$ modulo $3^{54}$ by the
two factorial sums in the proof of Theorem~\ref{thm:ternary-suffix}.
Their constant terms cancel. Each factorial quotient is a
multinomial coefficient since
$\ell j+4(m-j)=4m-(4-\ell)j$. Thus terms with $j\ge18$ vanish.
Use $t_0=0$, $u_0=1$ and for $1\le a\le4\cdot531442$ set
\[
 t_a=t_{a-1}+v(a),\qquad
 u_a=u_{a-1}(a/3^{v(a)})\bmod 3^{54}.
\]
Then $t_a=v(a!)$ and $u_a$ is the unit part of $a!$.
For $1\le j\le\min(17,m)$ and $\ell=1,3$ put
\[
 d=4m-(4-\ell)j,\qquad E=3j+t_d-t_{\ell j}-4t_{m-j}.
\]
Start the accumulator at zero, skip $E\ge54$, and otherwise add
\[
 (-1)^{m+j}(\ell-2)\,3^E u_d\,u_{\ell j}^{-1}u_{m-j}^{-4}
 \pmod{3^{54}}.
\]
The factor $(-1)^m$ can be dropped for valuations. Only units
are inverted. For the last factorial unit $u$, start with its
own residue modulo three as inverse and apply $y\gets y(2-uy)$
six times, since $1-uy$ is squared. Propagate the inverses
backwards by $u_{a-1}^{-1}=u_a^{-1}a/3^{v(a)}$.

Three limbs of radix $R=3^{18}$ suffice. A convolution entry
including the carry is bounded by $3(R-1)^2+3R<2^{59}$. The
carry bound $3R$ is preserved since $3(R-1)^2+3R<3R^2$.
All operations fit in unsigned $64$-bit arithmetic. Count the
initial factors of three in each result. The maxima through
$59050$ and $531442$ are $33$ and $39$, first at $59049$ and
$531441$, respectively. A second calculation uses the diagonal
formula alone, separately at $m$ and $3m$, with factorial units
through $12\cdot531442$. All $531441$ valuations agree. The
recurrence \eqref{p:eq:Adelta-rec} also checks the diagonal
residues from index two through $10000$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:last-pole}]
\emph{Large indices.} First take $1538\le i\le3^{1514}$,
$i\in I$. For $j<i$ put $u_j=v(i-j)\le1514$.
Suppose $b_{e,i}\ge1528$. We claim
\begin{equation}\label{eq:background-cost}
                 \lambda_j-u_j\ge-5\qquad(j<i).
\end{equation}
If the minimum is negative, it is attained at least twice,
since $A(i/4)$ is a unit. Each minimizer has $\lambda_j<u_j\le1514$
and hence $j\le759$ by $\lambda_j\ge2j-5$ for $j\ge20$.
If the minimum were below $-5$, two distinct such indices would
be congruent to $i$ modulo $3^8>759$ (each $\lambda_j\ge2$), which is impossible.
This proves \eqref{eq:background-cost}.

Take $s=3047$, choose the unique $\iota\in\{1,2,3\}$ such that
$L'=(i+\iota3^s)/4$ is integral and set $n'=3L'+e$.
Then $h_i(L')\in\{s,s+1\}$, while $h_j(L')=u_j$ for $j<i$.
The difference of the $j$th fractions at $L'$ and $i/4$ has order
\[
 h_i(L')+\lambda_j-2u_j
 \ge3047-5-1514=1528 .
\]
The regular term changes by a multiple of $3^s$.
From \eqref{eq:budget-linear} one has $\lambda_i\ge4576$
for $i\ge1538$. Indeed $L(1538)=7$, and the expression
$3i-10-4L(i)$ increases by three at each step except for
an isolated decrease by one on reaching a power of three.
Hence the term at $i$ has order at least $4576-3048=1528$.
For $i<j<3^s$ we have $h_j(L')=v(i-j)\le\log_3 j$.
For $j\ge3^s$, $4L'+j<6j$ and $4L'\ne j$ since $j\in I$,
so $h_j(L')\le\log_3(6j)$. In either case
$2j-5-\log_3(6j)>1528$.
It follows that $v(\Phi_e(L'))\ge1528$.

By Lemma~\ref{lem:normalization-bridge}, $\mathfrak E(n')\ge1528$.
But $4n'=3i+4e+3\iota3^{3047}<3^{3051}$, and its least residue
modulo $3^{1522}$ is $3i+4e$, with
\[
             4607<3\cdot1538-4\le3i+4e<3^{1516}.
\]
This contradicts Lemma~\ref{lem:projection}, proving the upper
bound. The lower bound follows directly from $u_j\le1514$.

\emph{The initial range.}
For $i<20$, every $j<i$ has $v(i-j)<\lambda_j$ by the table
of Theorem~\ref{thm:global-poles}. In the only possible case
$\lambda_j=2$, $j=3$, the candidate $i=12$ is excluded from $I$.
This proves $b_{e,i}=0$.
For $21\le i\le1537$, all $u_j\le6$. Only the following
$(e,j,q=\lambda_j,y_{j,e})$ from Corollary~\ref{cor:global-pole-test}
can have $u_j\ge\lambda_j$:
\[
 (-1,3,2,1468886),\quad
 (0,1,3,6022301),\quad(0,2,4,10010204).
\]
For fixed $e$ at most one qualifies. If none does, $b_{e,i}=0$.
If $u_j>q$ the order is $q-u_j$ by strict dominance.
If $u_j=q$, insert $y=(i-j)/3^q$ in the unit equation in that
corollary. Multiplication by the unit $y$ preserves valuation.
All the terms with indices at least $20$ in the finite sum
defining $\mathcal B_{e,i}$ have valuation at least
$2\cdot21-5-6=31$. The indices below $20$ omitted from $I_e$
give at least $32-6=26$. The unit equation has difference
quotient congruent to $\epsilon_e$ modulo three, so
\[
 \min(15,b_{e,i})=\min(15,v(y-y_{j,e})).
\]
The full count, obtained by increasing $i$ from $21$ to $1537$
and skipping multiples of four, is
\[
\begin{array}{c|rrrrrrrrrrr}
e\ \backslash\ b_{e,i}&-4&-3&-2&-1&0&1&2&3&4&5&6\\\hline
-1&1&4&8&29&1053&29&9&4&1&0&0\\
0&0&2&3&13&1102&12&4&1&0&0&1\\
1&0&0&0&0&1138&0&0&0&0&0&0
\end{array}
\]
Each row sums to $1138$, so no order reaches the precision cap.

\emph{From a background value to uniqueness.}
Suppose $p_e(x)=i$. Write $h=h_i(x)$, $b=b_{e,i}$.
For $j>i$ we have $2h_j(x)\le\lambda_j$. Their contributions
have valuation at least $\lambda_j/2>b$ by the three ranges
just proved and the bounds on the coefficients. For $j<i$ we
have $h>u_j$ and $h_j(x)=u_j$. To verify this and the accuracy of
the background substitution, consider the following bounds:
\[
\begin{array}{c|rrr}
i& h\ \text{at least}& u_j\ \text{at most}& b\ \text{at most}\\\hline
21\text{--}1537&19&6&6\\
1538\text{--}3999&2289&7&1527\\
4000\text{--}3^{1514}&5900&1514&1527
\end{array}
\]
They follow from $2h>\lambda_i$ and the linear bounds above.
In every row $h+\lambda_j-2u_j>b$ and
$\lambda_i-2b>2u_j-\lambda_j$. For $i<20$ one has $h\ge2$,
and if $h=2$ the only possibilities are $i=1,3$ with $u_j=0$
for $j<i$ in the latter case. Otherwise $h\ge3$ and $u_j\le2$.
In this small range $u_j<\lambda_j$, so $h+\lambda_j-2u_j>0$.
Also $2u_j-\lambda_j\le0$ unless $u_j=2$ and $\lambda_j=3$,
when it is one. In that case $\lambda_i>1$.

Consequently at a zero the sum of all terms other than the $i$th
equals $\mathcal B_{e,i}$ modulo $3^{b+1}$. Thus the $i$th term
has valuation $b$, and cancelling the first unit digits gives
\eqref{eq:last-height} and \eqref{eq:last-unit}. Now
$2h-\lambda_i=\lambda_i-2b>0$ strictly dominates all other
scores. For two distinct such zeros $x,y$, the difference
quotient of the fraction at $j$ is
$-4c_j/((4x-j)(4y-j))$. Its valuation is the negative of the
average of the two scores at $j$. The $i$th contribution has
strictly smallest valuation, below zero. The regular difference
quotient is integral. Subtracting two convergent series and
dividing by the fixed nonzero $x-y$ preserves convergence,
so cancellation is impossible.
\end{proof}

\begin{theorem}[Exceptional last indices at every scale]\label{thm:sparse-last}
Fix $e$ and a positive integer $m$. Among indices $i\in I$,
$i<3^m$, at most
\[
              \frac m4+O\bigl(\ell(m)\log(2m)\bigr)
\]
need to be excepted in order that \eqref{eq:last-height},
\eqref{eq:last-unit}, strict maximality and uniqueness in
Theorem~\ref{thm:last-pole} hold for every zero with $p_e(x)=i$.
There is no upper bound on $x$ in this assertion. The exceptional
indices can be covered by the following finite test. For $m\ge20$
take $r=\ell(m)$, $K,P$ as in Lemma~\ref{lem:prune}, and put
$W=(r+2)m+10$. Above $W$ retain as possible exceptions only those
indices with $v(U_P(i/4))\ge K$, using $Z=0$ and $a=0$.
There are at most $M(P)$ of them. Up to $W$ one may repeat
the test at the smaller scale or use Theorem~\ref{thm:last-pole}.
\end{theorem}
\begin{proof}
We have $P\le rm<3^{d_r}$ since $r\le m\le E_r<d_r$
and $m^2<3^m$. For $i>W$ outside the test set,
Lemma~\ref{lem:prune} gives $b=b_{e,i}<K$ by adjoining just the
remaining indices below $i$. If $p_e(x)=i$, then
$h=h_i(x)\ge i-2$ by $2h>\lambda_i\ge2i-5$.
We have $u_j=v(i-j)<m$ for $j<i$, so $h>u_j$ and
\[
 h+\lambda_j-2u_j> i-2-2m>K,\qquad
 \lambda_i-2b>2i-5-2K>2m .
\]
For $j>i$ the valuation of the fraction is at least
$\lambda_j/2\ge j-5/2>K$. The same substitution, cancellation
and two-point argument as in Theorem~\ref{thm:last-pole} give
all four conclusions. The first bound $M(P)$ follows from
Lemma~\ref{lem:prune}.

To sharpen the count take $t=1+\lfloor\log_3 P\rfloor$,
$K'=(r-1)t$, $P'=\max\{20,\lceil(rt+5)/2\rceil\}$ and
\[
 S'=\max\{P',\lceil(m+10+4t+K')/3\rceil\}.
\]
For large $m$, $K'+2t\le m$ and $P'\le S'\le P$ since
$t=O(\log m)$ and $r=O(\ell(m))$. Apply the proof of
Theorem~\ref{thm:pruned-degree} to $U_P$ alone, at $s=k=m$,
with $T=P$, $w_j=m$ for $S'<j\le P$ and the same $r$.
Indeed at each tested centre the heights at $j\le P$ are below
$m$ and \eqref{eq:budget-linear} gives
$\lambda_j\ge3j-10-4t\ge m+K'$ for $j>S'$.
As in Lemma~\ref{lem:prune} all tail inequalities hold for the
zero tail. Distinct centres remain distinct at depth $m$.
This leaves at most
\[
 M(S')+M(P')=m/4+O(\ell(m)\log(2m))
\]
exceptions above $W$. For the indices at most $W$ use just
the first bound at scale $m'=1+\lfloor\log_3 W\rfloor$,
counting also all indices through $(\ell(m')+2)m'+10$.
The resulting count is $O(\ell(m')m')=O(\ell(m)\log(2m))$.
The finite initial scales may be absorbed in the constant.
\end{proof}

This concerns the number of possible last indices, not the number
of points at an exceptional index. In particular a single
isolated integral solution at an index with a strict maximum
would already matter for the equality $D(n)=0$.
The estimates do not exclude such a solution.

\subsection{All constant targets and restricted perturbations}
\label{sec:all-targets}
The nonzero reduction in \eqref{eq:budget-regular} excludes
constants congruent to $\epsilon_e$ modulo three. This restriction
can be removed by starting the comparison of pole terms at a
higher order. For $u\ge1$ put $\ell_+(u)=\ell(u)+23$.
For a restricted series $F$ write $[X^j]F$ for its coefficient
of degree $j$ and set
\[
 \delta(F)=\max\bigl(\{0\}\cup
          \{j\ge1:v([X^j]F)\le7\}\bigr).
\]
This is finite. For constant $z$ we have $\delta(A-z)=\delta(A)$.

\begin{theorem}[Uniformity over all constant targets]\label{thm:all-targets}
Let $Z$ be any restricted series with constant term in
$\mathbb Q_3$ and integral coefficients of positive degree.
Put $D_0=\delta(A-Z)$. For an integer $N\ge1$, restrict the points by
\begin{equation}\label{eq:all-targets}
        h_i(x)\le N+\frac{3i}{\ell_+(i)}\qquad(i\in I).
\end{equation}
As $N\to\infty$ the number of distinct solutions of
$\Phi_e(x)=Z(x)$ is at most
\[
           2D_0+\frac N4+O\!\left(\frac N{\ell(N)}\right).
\]
For positive integral arguments $L$ with $4L<3^{N+1}$ the
bound is $2D_0+N/4+O(\ell(N)\log(2N))$ without any extra
condition. The constants in both estimates are absolute.
In particular the estimates hold uniformly in every constant
target $z\in\mathbb Q_3$. For each fixed $0<\theta<1$ the first
bound on $K_{\theta,N}$ holds with an additional $O_\theta(1)$
in the error term.
\end{theorem}
\begin{proof}
\emph{Initial degree.}
Take $a=0$ and $T\ge20$ in the definitions of $U_T,V_T$.
Let $\nu$ be the minimum of the coefficient valuations of
$A-Z$ and the orders $\lambda_j$ for $j\le T$, $j\in I$.
The smallest pole order in the sense of coefficient valuation
is $2,3,7$ for $e=-1,0,1$, respectively. In each case it occurs
once by Theorem~\ref{thm:global-poles}. Thus $\nu\le7$.
Divide $V_T$ by $3^\nu$ and reduce modulo three. If a fraction
survives, dividing the resulting polynomial by the nonzero
reduction of $Q_T$ in $\mathbb F_3(X)$ gives a polynomial plus
one fraction with nonzero constant numerator and linear denominator.
These cannot cancel. Otherwise the regular part alone survives
and is nonzero. Thus the content has order $\nu$ and the
reduced degree is at most $M(T)+D_0$.

\emph{First order with a unique minimum valuation.}
On a disc as in Theorem~\ref{thm:pole-degree-budget} let
$H_i=v(4z-i)<k$, where $z$ is its integer centre. Now consider
$S_{b,i}=bH_i-\lambda_i$ for $b\ge19$.
The smallest $\lambda_i$ in each class $i\bmod3$ is as follows,
with the minimizing index in parentheses:
\[
 \begin{array}{c|rrr}
 e\ \backslash\ (i\bmod3)&0&1&2\\\hline
 -1&2\ (3)&18\ (7)&9\ (5)\\
 0&10\ (3)&3\ (1)&4\ (2)\\
 1&17\ (3)&7\ (1)&9\ (2)
 \end{array}
\]
In particular the maximum is at least $b-18\ge1$, independently
of the value of the regular part. At successive orders the
maximizing heights cannot decrease, by subtraction of the two
maximality inequalities. We show that ties at each of
$19,20,21,22,23$ force height at least $20$ at order $24$.

At height one there is only one possible maximizer by the table.
An index of the same class and smaller coefficient valuation would
have height at least one and a larger score. Thus a tie at $19$
forces all maximizing heights at $20$ to be at least two.
At height two and order $20$, one needs $\lambda_i\le38$.
By \eqref{eq:budget-linear} all $i\ge21$ have
$\lambda_i\ge41$. For the remaining indices in classes
$0,1,\ldots,8$ modulo nine the respective lists are
\[
 (9,18),\ (1,10,19),\ (2,11),\ (3),\ (13),\
 (5,14),\ (6,15),\ (7),\ (17).
\]
The table of Theorem~\ref{thm:global-poles} gives a unique least
valuation in each nonsingleton list whenever the minimum is at
most $38$, with one check needed at $e=1$ for $(9,18)$.
There $B_{18,-1}^*$ begins at $j=20$ and $B_{54,-3}^*$ begins
at $j=58$. The prefactor in \eqref{eq:global-residue} gains
at least $2v(18)=4$. Hence $\lambda_{18}\ge40+4-3=41$.
As all entries in the class have height at least two, at most
one height-two index can maximize. A second tie forces height
at least three at order $21$.

At height three a maximizer at order $21$ needs
$\lambda_i\le60$. For $i\ge29$ the lower bound
\eqref{eq:budget-linear} is at least $61$. The index $28$ is
excluded by $4\mid28$. The remaining positive indices through
$27$ are pairwise distinct modulo $27$. Thus a third tie forces
height at least four at order $22$. For $b=22,23$ and $H_i\ge4$,
a maximizer satisfies $i<3^{H_i}$ since
$2i-5<bH_i\le23H_i$ for $i\ge20$, and
$23H+5<2\cdot3^H$ for $H\ge4$. If $i<j$ tie then
$H_i=v(j-i)<H_j$ by the argument of
Theorem~\ref{thm:ternary-cover}. The fourth tie forces height
at least five, and the fifth gives $j\ge1+3^5$,
$23H_j\ge2j-5+1\ge484$, hence $H_j\ge20$.

For $b\ge24$ define $d'_b=d_{b-21}$, so $d'_{24}=20$.
If all maximizing heights are at least $d'_b$, we have
$b\le2d'_b$ by induction. Thus $2i-5<bH_i\le2H_i^2$
for a maximizing $i\ge20$, which implies $i<3^{H_i}$
for $H_i\ge20$. Another tie gives $j>3^{d'_b}$ and
\[
 bH_j\ge2\cdot3^{d'_b}-2\ge b\,2^{d'_b}.
\]
Indeed $2\cdot3^u-2\ge2u\,2^u$ at $u=20$, and the left
side grows by a factor greater than three while the right
side grows by $2+2/u$. This proves the next height bound
$d'_{b+1}$. In particular $T<3^{d'_r}$ with $r\ge24$
forces a unique maximizer at some order $19\le b\le r$.

\emph{Disc and tail estimates.}
The positive-degree coefficients of $(A-Z)(z+3^kY)$ have
valuation at least $jk$ at degree $j\ge1$, by integrality.
At $j=b-1$ one fraction has strictly smallest order
$(b-1)k-\max_i S_{b,i}\le(b-1)k-1$. At higher degrees all
orders are larger than this value. The content is thus at most
$(r-1)k-1$ in valuation. This strict inequality suffices in both
uses of the content in Theorem~\ref{thm:pole-degree-budget}.
Consequently the number of occupied classes at precision $s\ge k$
with $v(\Phi_e(x)-Z(x))\ge(r-1)s$ under \eqref{eq:budget-hyp}
is at most $M(T)+D_0$. For the smaller cutoff in Lemma~\ref{lem:prune}
the same argument gives $M(P)+D_0$ exceptional centres.
The variation of $A-Z$ at depth $w_i$ is still divisible by
$3^{w_i}$. Subtracting the disjoint degrees as before gives
$M(S)+M(P)+2D_0$ in Theorem~\ref{thm:pruned-degree}.

\emph{Parameters.}
For large $N$ set $B=25+\log_2^*N$, $T_0=4NB^2$ and
$l=\ell_+(T_0)$. Then $l\le B$ since
$4(j+25)^2E_j\le E_{j+2}$ for all sufficiently large $j$.
Indeed $E_{j+1}$ eventually exceeds $4(j+25)^2$, by induction
using $E_{j+2}=2^{E_{j+1}}$, and $E_{j+1}^2\le E_{j+2}$.
Take $T=T_0$ if $T_0\ge2E_{l-24}$ and $T=2T_0$ otherwise.
As $E_{l-24}<T_0\le E_{l-23}$ for large $N$, we get
$\ell_+(T)=l$ and $i/\ell_+(i)\le T/l$ for $i\le T$.
For the latter inequality the earlier intervals have maxima
$E_j/(j+23)$ increasing for $j\ge4$, and
$E_{l-24}/(l-1)\le T/l$.

Take $r=l-1$ and $k=N+1+\lfloor3T/l\rfloor$. Then
$d'_r=d_{l-22}>E_{l-22}$ and $T\le E_{l-23}<3^{d'_r}$.
For $i>T$ the same logarithmic inequality as in
Corollary~\ref{cor:pole-near-linear} gives
\[
 \lambda_i-r\max(k,h_i(x))
 \ge i/l-(l-1)(N+1)>0.
\]
This checks both hypotheses of the disc estimate. In the proof
of Corollary~\ref{cor:quarter} use $\ell_+$ throughout in the
cutoffs. Again $K+P=O(\ell(N)\log(2N))$ and
$l_0\ge\ell_+(N)-1$ for large $N$. The two choices of $S$
therefore give the claimed bounds. For the integer interval and
$i>T$ we use $\log_3 i\le3i/\ell_+(i)$ for large $i$, since
$\ell_+(i)=O(\log i)$. Finally
$\sup_{i\ge1}(i^\theta-3i/\ell_+(i))$ is finite for each fixed
$\theta<1$. Increasing $N$ by the positive part of its ceiling
includes $K_{\theta,N}$, as asserted.
\end{proof}

\subsection{Continuous targets and the role of regularity}
\label{p:regularity}
We give the extension of the constant-target construction and
explain precisely where a stronger hypothesis is needed for
the size of the intersection.

\begin{theorem}\label{p:moving-fibres}
The conclusions of Theorem~\ref{p:main-B} hold for every continuous
target. For the restricted targets of Theorem~\ref{p:main-C}, all
but countably many points of the intersection satisfy
\[
 v(4x-i)> \frac{3i}{\ell(i)+23}
 \quad\text{for infinitely many }i\in I,
\]
and the intersection has Hausdorff dimension zero.
There is a $1$-Lipschitz target agreeing with $\Phi_e$ on a
set of normalized Haar measure greater than $3/4$.
The target may be taken $C^\infty$.
For every $\varepsilon>0$ a $C^\infty$ Lipschitz target can be chosen with
agreement on a set of measure greater than $1-\varepsilon$.
\end{theorem}
\begin{proof}
\emph{Steering with a moving target.}
Put $G(x)=\Phi_e(x)-Z(x)$. The metric on the source and target
is the one induced by $|\cdot|_3$. For each integer $H$ choose
an integer $m_H\ge0$ such that
\[
 v(x'-x)\ge m_H\quad\Longrightarrow\quad v(Z(x')-Z(x))\ge H .
\]
Such an integer exists by uniform continuity on the compact
space $\mathbb Z_3$. At the step \eqref{eq:ternary-steer} impose
also $t\ge m_H$. The construction permits arbitrarily large $t$,
so the new point satisfies
\[
 G(x')\equiv G(x)+3^q u\bmod3^H,\qquad
 v(f_j(x')-f_j(x))\ge q\quad(j\in I).
\]
Start at a negative integer in the prescribed disc. If its value
under $G$ is zero take $q=0,u=1,H=1$ and stay in that disc.
At a point $x_n$ with $q_n=v(G(x_n))$ finite take
$u=-3^{-q_n}G(x_n)+3$ and $H=q_n+2$. The unit term cancels
and the remainder is $3^{q_n+1}$ modulo $3^{q_n+2}$.
Hence $q_{n+1}=q_n+1$ exactly.
As in Theorem~\ref{thm:ternary-dense-fibres}, keep $i_n$
strictly increasing and $t_{n+1}>\lambda_{i_n}-q_n$.
The very close approaches to the selected denominators make the
limit transcendental. The second inequality above gives a uniform
tail bound at the limit by comparison with $x_n$ at any prescribed
precision, just as in that proof. Thus $\Phi_e(x_n)\to\Phi_e(x)$,
while $Z(x_n)\to Z(x)$ by continuity. Since $G(x_n)\to0$, the
limit gives the required equality. At each stage two distinct large
choices of $t_n$ are possible and their valuations of displacement
remain distinct after all further steps. This yields continuum many
limits, the cardinality of $\mathbb Z_3$.

\emph{Approximations in progressions.}
In the density proof of Theorem~\ref{thm:ternary-dense-fibres}
write the progression as $L\equiv a\bmod 3^sM$, $3\nmid M$.
Start the construction in $a+3^s\mathbb Z_3$ and take a negative
integer $x$ in this disc at which $v(G(x))\ge h$. Choose $t>s$
large enough that $t\ge m_h$ as well. The extra condition
$L\equiv x\bmod3^t$ selects one out of $3^{t-s}$ classes inside
the progression since $M$ is a unit modulo $3^{t-s}$.
The new error from the target vanishes modulo $3^h$ for
$L\equiv x\bmod 3^t$. Thus the same positive lower bound
$3^{s-t}-O_h(3^{-2t})$ holds for the relative lower density,
with a constant allowed to depend on the progression.
For the existence of density take the modulus for the truncated
test to be $3^{\max\{m_h,2u+\max(0,h)+1\}}$.
All target differences now have valuation at least $h$ on each
retained class. The excluded classes and tails are unchanged.
Their upper densities tend to zero in the two limits used there.

\emph{Size of a restricted intersection.}
Write $b(i)=3i/(\ell(i)+23)$. By Theorem~\ref{thm:all-targets}
there are finitely many intersections under the simultaneous
bound $v(4x-i)\le N+b(i)$ for each sufficiently large integer
$N$. Their union over those $N$ is countable.
At a remaining point the excesses $v(4x-i)-b(i)$ are unbounded.
Each individual excess is finite by the domain condition, giving
infinitely many distinct indices with positive excess.
For any $s>0$, the total $s$th powers of the diameters of these
covering discs with $i\ge J$ are bounded above by
\[
 \sum_{i\ge J}3^{-s b(i)}
 \le \sum_{i\ge J}3^{-s\sqrt i}
 \le \sum_{k\ge\lfloor\sqrt J\rfloor}(2k+1)3^{-sk}
 \longrightarrow 0.
\]
The first inequality holds for large $J$ since
$\ell(i)=O(\log i)$ and the second groups indices by
$k^2\le i<(k+1)^2$. A countable set also has zero
$s$-dimensional measure, by covering its $k$th point by a disc
of diameter at most $\varepsilon 3^{-k}$ and letting
$\varepsilon\to0$. This proves the dimension claim.

\emph{Sharp distinction from Lipschitz targets.}
Give $\mathbb Z_3$ its probability Haar measure, so a class
modulo $3^r$ has measure $3^{-r}$. Fix an integer $B\ge0$.
For each $i$ with $c_i\ne0$ set
\[
 u_i=\min\{\lfloor(\lambda_i+B)/2\rfloor,\lfloor\sqrt i\rfloor+B+10\}
\]
and define on all of $\mathbb Z_3$
\[
 F_i(x)=
 \begin{cases}
 c_i/(4x-i),&h_i(x)\le u_i,\\
 0,&h_i(x)>u_i.
 \end{cases}
\]
Take $F_i=0$ identically for a zero coefficient.
For two arguments in the first case, subtraction gives
\[
 v(F_i(x)-F_i(y))=\lambda_i+v(x-y)-h_i(x)-h_i(y)
                 \ge v(x-y)-B .
\]
If only $x$ is in the first case, $v(x-y)=h_i(x)$ because
$h_i(y)>h_i(x)$. The left side is then $\lambda_i-h_i(x)$,
again at least $v(x-y)-B$. For both in the second case the
difference vanishes. Thus the Lipschitz constants are bounded
by $3^B$. The lower bound
$v(F_i(x))\ge(\lambda_i-B)/2$ for nonzero coefficients
tends to infinity uniformly. The series
$Z_B=A+\sum_{i\in I}F_i$ converges everywhere and has Lipschitz
constant at most $3^B$, since $A$ is integral restricted and
the metric is ultrametric.

We verify smoothness with the divided-difference definition.
For pairwise distinct arguments set $[x_0]F=F(x_0)$ and
\[
 [x_0,\ldots,x_d]F=
 \frac{[x_1,\ldots,x_d]F-[x_0,\ldots,x_{d-1}]F}{x_d-x_0}
 \quad(d\ge1).
\]
By induction the expression equals
$\sum_{j=0}^d F(x_j)/\prod_{k\ne j}(x_j-x_k)$, so is symmetric.
Indeed for $0<j<d$ the difference of the two numerator weights
contains the factor $(x_j-x_0)-(x_j-x_d)=x_d-x_0$ after
clearing their common denominator. The endpoint weights give
the displayed formula by cancelling the outer factor with its sign.
A function is $C^\infty$ in the sense used here if all these maps
have continuous extensions to the full products $\mathbb Z_3^{d+1}$.

For $F_i$ with $c_i\ne0$ the extensions satisfy
\[
 v([x_0,\ldots,x_d]F_i)\ge \lambda_i-(d+1)u_i.
\]
On the set where all arguments satisfy $h_i(x_j)\le u_i$,
the divided difference is $(-4)^d c_i/\prod_{j=0}^d(4x_j-i)$
by the defining recurrence. This extends continuously even at
repeated arguments and gives the stated inequality. On the set
where all heights exceed $u_i$ the extension is zero.
For a mixed tuple place one argument of each kind at the two
ends by symmetry. Then $v(x_d-x_0)\le u_i$, so the recurrence
and the bounds at order $d-1$ give the required estimate.
The two regions for a single argument are both open and closed.
The same choice of endpoint types thus works on a neighbourhood,
and the extended quotient is continuous there. Different local
choices agree because tuples with distinct entries are dense.
This proves the claim by induction, including coincident arguments.

For fixed $d$ the bound tends to infinity as $i\to\infty$ by
$u_i\le\lfloor\sqrt i\rfloor+B+10$ and $\lambda_i\ge2i-5$.
Hence the extended divided differences converge uniformly when
summed over $i$. The series $A$ has the same continuity property.
Indeed for $X^m$ the divided difference at order $d$ vanishes if
$m<d$ and otherwise is the sum of all monomials of degree $m-d$
in the $d+1$ arguments, by the geometric sum formula in the
recurrence. Its norm is at most one, and the coefficients of $A$
tend to zero. Taking limits on the dense set of distinct tuples
identifies each continuous sum with the appropriate extension
for $Z_B$. Thus $Z_B$ is $C^\infty$.

Off the countable set of all $i/4$ and the union of the classes
$h_i(x)>u_i$ for $c_i\ne0$, the two series agree term by term,
so the original series converges and equals $Z_B$.
The exceptional measure is bounded by
\[
 \sum_{\substack{i\in I\\ c_i\ne0}}3^{-1-u_i}
 \le\sum_{\substack{i\in I\\ c_i\ne0}}3^{-1-\lfloor(\lambda_i+B)/2\rfloor}
   +3^{-B-11}\sum_{i\ge1}3^{-\lfloor\sqrt i\rfloor}.
\]
At $B=0$ the entries for $i=1,2,3$ in
Theorem~\ref{thm:global-poles} give a combined bound
$1/9+1/27+1/729$ in every row. The other twelve entries below
$20$ have $\lambda_i\ge9$, and for $i\ge20$ we have
$\lfloor\lambda_i/2\rfloor\ge i-3$. For the last sum group $k^2\le i<(k+1)^2$, giving
$\sum_{k\ge1}(2k+1)3^{-k}=2(1/3)/(1-1/3)^2+1/2=2$.
Consequently the bound at $B=0$ is at most
\[
 \frac19+\frac1{27}+\frac1{729}+\frac{12}{243}
           +\sum_{i=20}^\infty 3^{2-i}+2\cdot3^{-11}<\frac14 .
\]
Increasing $B$ multiplies this upper bound by at most
$3^{-\lfloor B/2\rfloor}$, which proves the last assertion.
\end{proof}

\begin{corollary}[A uniform gap at each fixed Lipschitz bound]\label{p:lip-gap}
Fix $e$ and an integer $B\ge0$. There is a number $\eta_{e,B}>0$
such that every map $Z:\mathbb Z_3\to\mathbb Q_3$ with Lipschitz
constant at most $3^B$ satisfies
\[
 \mu\{x\in\operatorname{dom}(\Phi_e):\Phi_e(x)=Z(x)\}
 \le 1-\eta_{e,B},
\]
where $\mu$ is normalized Haar measure. Every continuous target
has agreement of measure strictly below one, while the supremum
over smooth targets is one.
\end{corollary}
\begin{proof}
The domain is measurable by the convergence criterion for the terms
of the series, after deleting countably many denominator zeros.
The partial sums are continuous away from their poles. The equality
set on the domain is therefore measurable.

First let $x=-m$ be a negative integer and $t\ge1$. We exhibit a
positive measure subset of $x+3^t\mathbb Z_3$ on which
$v(\Phi_e(y)-\Phi_e(x))\ge1$. For a large integer $J\ge20$ put
\[
 h=\lfloor\log_3(4m+J)\rfloor,\qquad T=\max(t,2h+1).
\]
If $y\equiv x\bmod3^T$ and $i\le J$ then $v(4x-i)\le h<T$,
so the two denominators have the same valuation. Subtraction of
the fractions has valuation at least $\lambda_i+T-2h\ge1$.
The integral restricted part also changes by a multiple of three.
For $i>J$ one has $v(4x-i)\le\log_3(4m+i)<i$ for large $J$.
Remove from $x+3^T\mathbb Z_3$ all sets $v(4y-i)\ge i$, $i>J$,
$i\in I$. Since four is a unit, the measure removed is at most
$\sum_{i>J}3^{-i}=3^{-J}/2$. Every remaining tail summand at either
argument has valuation at least $2i-5-(i-1)=i-4$, which tends to
infinity. This proves the required congruence on a set of measure
at least $3^{-T}-3^{-J}/2>0$ once $J$ is sufficiently large,
because $T=O_{m,t}(\log J)$.

Now take $x=-1$ and use \eqref{eq:ternary-steer} with $q=0$,
$H=1$, $u=1$ to choose a negative integer $x'$ with
$v(x'-x)>B$ and $\Phi_e(x')-\Phi_e(x)\equiv1\bmod3$.
Apply the preceding construction at both centres with $t=B+1$.
The two sets lie in the same disc modulo $3^{B+1}$, but the values
of $\Phi_e$ on them differ by a unit. The values of $Z$ differ by
an element of $3\mathbb Z_3$ anywhere in this disc. At least one
of the two sets is therefore disjoint from agreement. Taking the
smaller of the two positive lower bounds gives $\eta_{e,B}$, with
all choices independent of $Z$.

For an arbitrary continuous $Z$, compactness gives a $t\ge1$ such
that congruence of arguments modulo $3^t$ implies congruence of
values modulo three. The same two sets with $B=t-1$ suffice.
The smooth approximations in Theorem~\ref{p:moving-fibres}
prove the assertion about the supremum.
\end{proof}

\subsection*{What remains open}
At a positive integer $L$, the zero target is equivalent to
$D(3L+e)=0$. The dense transcendental intersections in
Theorem~\ref{p:main-B} give no positive integer by passage to
the limit. The count in Theorem~\ref{p:main-C} grows with $N$,
and the weight restrictions leave unbounded weights available.
Consequently none of these arguments rules out every further
integer zero.

\appendix
\section{Ternary tests on the two factors of the candidate denominator}
\label{app:factor-digits}

We state the input needed from the companion phase analysis.
Put $\xi=1/2+\arg((7+4\mathrm i\sqrt2)/9)/\pi$, using the
principal argument, and let $p$ be a nearest integer to
$(6n+1)\xi$ with $p\equiv3n\bmod2$.
Put $g=\gcd(p,6n+1)$, $Q'=(6n+1)/g$, $P'=p/g$.
At a solution $n>1$, Corollary~\textup{III.5.5} gives a
continued fraction convergent $P'/Q'$ to $\xi$ from below.
Writing $\lambda$ for the next partial quotient there, one has
\[
 g=\left\lfloor\sqrt{\kappa\lambda}+1/2\right\rfloor,\qquad
 \kappa=\frac{11\sqrt2}{16\pi}<\frac{310}{1000}.
\]
We give the factor argument for arbitrary positive factors first,
so that the phase input is needed only for applications involving
$\lambda$.

For a candidate surviving Theorems~\textup{III.5.4}
and~\textup{III.5.6}, the unreduced denominator $6n+1$
is $gQ'$. We impose a joint test on these two factors. It uses
the pole bounds for unrestricted heights and the finite ternary
calculation for explicit exclusions. Even an arbitrarily high
power of six is treated as one term. Its number of nonzero
ternary digits need not enter the argument.

\subsection{A bound for all locations and signs}
Write $v=v_3$, with $v(0)=+\infty$. For real parameters $d\ge3$
and $c\ge1$ define $\mathcal W_{d,c}(z)$ for any integer $z$
as the least $w$ in a representation
\begin{equation}\label{eq:flex-sum}
 z=x_1+\cdots+x_w,\qquad x_j\in\mathbb Z\setminus\{0\},\qquad
 |x_j|\le c\,d^{v(x_j)} .
\end{equation}
The empty sum is allowed for zero and $\pm1$ always qualify.
The definition allows repeated valuations and both signs. For
example a term $b\prod_j u_j^{r_j}$ qualifies whenever
$0<|b|\le c$, each $u_j$ is a nonzero integer with
$|u_j|\le d^{v(u_j)}$, and the $r_j$ are nonnegative integers.
This follows by multiplying the inequalities and using $v(b)\ge0$.

\begin{lemma}\label{lem:flex-cong}
Put $\alpha=\log_3 d$, $\beta=\log_3(1+4c)$,
$U_w=\alpha^w$ and $V_w=\beta\sum_{j=0}^{w-1}\alpha^j$.
For an integer $k$ with $4\nmid k$ one has
\begin{equation}\label{eq:flex-height}
 v(4z-k)\le U_w\log_3|k|+V_w
 \qquad\text{if }\mathcal W_{d,c}(z)\le w .
\end{equation}
\end{lemma}
\begin{proof}
Take a representation of minimal length $m\le w$ and order the
terms by increasing $v(x_j)$, allowing ties. Put
$y_j=4\sum_{i\le j}x_i-k$ for $0\le j\le m$ and $s=v(y_m)$.
None of the $y_j$ is zero. For every $j<m$, $3^{v(x_{j+1})}$
divides $y_m-y_j$. If $v(x_{j+1})\ge s$, then
$s\le v(y_j)\le\log_3|y_j|$ and we stop. Otherwise
$v(x_{j+1})\le v(y_j)\le\log_3|y_j|$, so
\[
 |y_{j+1}|\le |y_j|+4c\,d^{\log_3|y_j|}
           =|y_j|+4c|y_j|^\alpha\le(1+4c)|y_j|^\alpha.
\]
The last inequality uses $\alpha\ge1$ and $|y_j|\ge1$.
Iteration of the increasing map $t\mapsto\alpha t+\beta$,
which dominates the identity on $t\ge0$, gives
\eqref{eq:flex-height} at the stopping point or at $m$.
\end{proof}

\begin{theorem}\label{thm:flex-count}
Fix an integer $a$, an odd positive integer $b$, and an integer $w\ge0$.
Let
\[
 N=\max\left(1,\left\lceil U_w\log_3(7b+4|a|)+V_w
                +2U_w\log_3(9U_w)\right\rceil\right),\qquad
 B_*=\max(4,2+\log_2^*N).
\]
Among integers $n>1$ with $\mathcal W_{d,c}(bn-a)\le w$
there are at most $18NB_*^2$ solutions of $D(n)=0$.
As $N\to\infty$ the bound can be replaced by
$3N/4+O(N/\ell(N))$, with $\ell$ as in
Corollary~\ref{cor:pole-near-linear}. In particular, for any fixed
finite set of integer bases divisible by three and greater than one,
a bounded number of signed products of their powers yields only
finitely many solutions. The bases in a product may be different.
\end{theorem}
\begin{proof}
Write $n=3L+e$ with $e=-1,0,1$ and $L\ge1$. For $i\in I$ take
$k=b(3i+4e)-4a$ and $z=bn-a$. Since $b$ is odd, $4\nmid k$.
We have $4z-k=3b(4L-i)$ and $|k|\le(7b+4|a|)i$.
Thus \eqref{eq:flex-height} gives
\[
 h_i(L)\le U_w\log_3(7b+4|a|)+V_w+U_w\log_3 i .
\]
For $t>0$ one has $\log_3 t\le\sqrt t$, since the maximum of
$t^{-1/2}\log_3t$ is $2/(\exp(1)\log 3)<1$. Use
$t=i/(9U_w)^2$ to get
\[
 U_w\log_3 i\le2U_w\log_3(9U_w)+\sqrt i/9.
\]
Moreover $\ell(i)\le4\sqrt i$. This holds for $i\le 16$ by
definition. For $i>16$ use $\ell(i)-1\le\log_2 i$ and
$\log_2 i\le2\sqrt i$, the latter by the same maximum calculation.
Therefore $\ell(i)+23\le27\sqrt i$ and
$h_i(L)\le N+3i/(\ell(i)+23)$. In particular
\eqref{eq:budget-envelope} holds. At each of the three shifts
a solution gives $\Phi_e(L)=0$, so Corollaries~\ref{cor:pole-near-linear}
and~\ref{cor:quarter} with zero target give the two bounds.
For the last assertion choose $a=0,b=1,c=1$ and take
$d=\max_u u^{1/v(u)}$ over the given nonempty set of bases.
\end{proof}

The same argument bounds the number of distinct values of $n$
satisfying $\Phi_e(L)=z_e$ for any three prescribed constant targets.
Indeed the stronger envelope just proved permits
Theorem~\ref{thm:all-targets}, giving the asymptotic upper bound
$3N/4+O(N/\ell(N))$ since $\delta(A-z_e)=\delta(A)$ in its notation.
The count of solutions does not locate the last one. We next give
a test that excludes even a single index of small weight.

\par\vspace{0pt plus 4\baselineskip}
\subsection{Individual exclusions using the two ternary alternatives}

\begin{theorem}\label{thm:flex-table}
If $n\ge2$ and $\mathfrak E(n)\ge2304$, in particular if
$D(n)=0$, the last column in the following table bounds
$\mathcal W_{d,c}(n-a)$ from below. The other three columns
record the two tests in the proof and a witness row, numbered
from zero.
\[
\begin{array}{rrr|rrr|r}
d&c&a& w_1&\text{row}&w_2&\text{bound}\\\hline
4&1&0&24&1071&22&22\\
5&1&0&15&1071&14&14\\
6&1&0&12&1071&12&12\\
6&5&0&11&1071&11&11\\
6&25&0&11&1071&11&11\\
9&1&0&9&171&8&8\\
12&1&0&7&1071&7&7\\
18&1&0&6&1071&6&6\\
27&1&0&6&62&6&6\\
30&1&0&6&62&5&5\\
81&1&0&5&7&5&5\\
243&1&0&4&62&4&4\\
729&1&0&4&7&4&4\\\hline
6&25&-1&11&1328&11&11\\
6&35&1&11&1314&11&11\\
6&55&-2&11&2049&11&11\\
6&65&2&11&246&11&11\\
6&85&-3&11&37&11&11
\end{array}
\]
In particular $n$ has at least eleven nonzero ordinary digits
in base six, and at least twelve terms are required if only
signed powers of six are used.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{thm:affine-ternary} gives two
alternatives, according as all terms beyond $1536$ vanish at the
required precision or at least one does not.

\emph{The finite list.}
In the first case there is a pair $(r,h)$ on the list of
$3455$ pairs with $n\equiv r\bmod 3^h$, $h\ge H_*=2298$.
For $0\le t\le H_*$ let $[r-a]_t$ be the representative of
$r-a$ modulo $3^t$ between $-(3^t-1)/2$ and $(3^t-1)/2$.
Its magnitude is nondecreasing in $t$ since the congruence
classes are nested and the representative has least magnitude.
For each row put $B_0=0$ and iterate
\[
 t_j=\max\{0\le t\le H_*:|[r-a]_t|\le B_j\},\qquad
 B_{j+1}=B_j+c\,d^{t_j}.
\]
Stop at the first $j$ with $t_j=H_*$. This occurs by $j=H_*$
since, if $t_j<H_*$, lifting $[r-a]_{t_j}$ by $0$ or
$\pm3^{t_j}$ gives a representative modulo $3^{t_j+1}$ of
magnitude at most $B_j+3^{t_j}\le B_{j+1}$.

Order a representation of $n-a$ as in Lemma~\ref{lem:flex-cong}.
Until stopping, the first $j$ terms have sum of absolute values
at most $B_j$. The assertion starts at zero. Given it at $j$,
if no term remains we must have $t_j=H_*$. Otherwise
the partial sum represents $r-a$ modulo $3^{\min(h',H_*)}$
where $h'=v(x_{j+1})$. Thus if $t_j<H_*$ we get
$h'\le t_j$, which proves the induction by the bound on
$|x_{j+1}|$. Hence the minimum stopping index $w_1$ over the
entire list is a lower bound on the number of terms.
To reproduce the column, perform binary search for each $t_j$
using $z=(r-a)\bmod3^t$ between zero and $3^t-1$ and the test
$\min(z,3^t-z)\le B_j$. A row may be stopped at the best earlier
stopping index. The indicated row is the first one attaining the
minimum.

\emph{A term beyond the cutoff.}
In this case the calculation following \eqref{eq:affine-beta}
gives an integer $j\ge1537$, an index $3\le m<3j$ with $4\nmid m$
and an integer $u\ge2282$ satisfying
\[
 v(4n-m)\ge u,\qquad 3j\le u+2307+6(1+\log_3(2j)).
\]
Indeed one takes $u=\beta_j^*-2303$ there. As
$6(1+\log_3(2j))\le j$ for $j\ge1537$, we have $2j\le u+2307$.
In the entire table $|a|\le3$, whence
\[
 |m-4a|\le u+2319+6(1+\log_3(u+2307))<3u.
\]
For the last inequality check $u=2282$ using $4589<3^8$, and
note that the derivative of the middle expression is less than
two thereafter. Applying \eqref{eq:flex-height} to $z=n-a$ and
$k=m-4a$ gives
\[
 u\le U_w\log_3(3u)+V_w,\qquad w=\mathcal W_{d,c}(n-a).
\]
Dividing by $u$ makes the right hand side decreasing for $u\ge2282$,
so $2282\le U_w\log_3(3\cdot2282)+V_w$.

For a rational check of this last necessary inequality use
$R(z)=\min\{j\ge0:3^j\ge z^{1024}\}/1024$ for integer $z\ge1$.
Start at $R(6846)$ and iterate $t\mapsto R(d)t+R(1+4c)$.
All logarithms have been rounded upwards, so the first number
$w_2$ of steps reaching or exceeding $2282$ bounds $w$ from
below. The two alternatives give $\min(w_1,w_2)$.
The last assertion follows since each nonzero base-six digit
times its place value qualifies in \eqref{eq:flex-sum} with
$(d,c)=(6,5)$, and a signed power qualifies with $(6,1)$.
\end{proof}

\subsection{Applying the test to the exact windows}

\begin{corollary}\label{cor:flex-factors}
Suppose $D(n)=0$, $n>1$. Let $6n+1=gQ'$ be any factorization
in positive integers. Let $\eta\in\{1,-1\}$
be congruent to $g$ modulo six, and put
\[
 R=\frac{Q'-\eta}{6},\qquad T=\frac{g-\eta}{6},
 \qquad r=\mathcal W_{6,5}(R),\qquad t=\mathcal W_{6,5}(T).
\]
Both $R$ and $T$ are nonnegative integers, and
\begin{equation}\label{eq:flex-factors}
                         (r+1)(t+1)\ge12 .
\end{equation}
For $g\le18$ one has $r\ge11$, in particular for the
phase factorization with $\lambda\le1000$. In particular $R$ then
has at least eleven nonzero ordinary digits in base six.
For each fixed upper bound on $(r+1)(t+1)$ there can be only
finitely many solutions, for arbitrary factorizations.
\end{corollary}
\begin{proof}
The congruence $gQ'\equiv1\bmod6$ forces both factors into
the same class $\eta$ since each unit modulo six is its own
inverse. Positivity gives $R,T\ge0$. Expanding the product gives
\[
 n=\frac{(6R+\eta)(6T+\eta)-1}{6}
   =6RT+\eta(R+T).
\]
If $x,y$ are terms in minimal representations of $R,T$,
respectively, then
\[
 |6xy|\le 6\cdot25\cdot 6^{v(x)+v(y)}
       =25\cdot6^{v(6xy)}.
\]
The single terms $\eta x,\eta y$ also qualify for $(d,c)=(6,25)$.
By Theorem~\ref{thm:flex-table},
$11\le\mathcal W_{6,25}(n)\le rt+r+t$, proving
\eqref{eq:flex-factors}. For a fixed upper bound $A$ on the
product, Theorem~\ref{thm:flex-count} applies with $a=0$, $b=1$,
$d=6$, $c=25$ and $w=\lfloor A-1\rfloor$.

When $\lambda\le1000$ the rounding rule gives
$g\le\lfloor\sqrt{310}+1/2\rfloor=18$.
For any factorization with $g\le18$ the condition
$\gcd(g,6)=1$ leaves the six columns below, where
$a=(g\eta-1)/6$.
\[
\begin{array}{r|rrrrrr}
g&1&5&7&11&13&17\\
a&0&-1&1&-2&2&-3\\
5g&5&25&35&55&65&85
\end{array}
\]
Now $n-a=gR$ and $v(g)=0$. Each term $x$ for $R$ produces
$|gx|\le5g\cdot6^{v(gx)}$. Thus
$11\le\mathcal W_{6,5g}(n-a)\le r$ by the corresponding
rows of Theorem~\ref{thm:flex-table}. For the phase application,
the two-value test of Theorem~\textup{III.5.6} gives, in order,
$\lambda\in\{2,3\},\{79,80\},\{157,158\},\{389,390\},\{545,546\}$
or $\{932,933\}$ in the six columns. Ordinary digits give
an admissible representation of $R$, proving the claim.
\end{proof}

For $n$ in the range of Theorem~\textup{III.5.4} take the
prescribed minimizing $p\equiv3n\bmod2$ and reduce $p/(6n+1)$.
Failure of either applicable factor test rules out the exact
window \textup{(III.29)} at every admissible order $b$.
For instance, two or fewer nonzero digits in each of $R,T$
would give $(r+1)(t+1)\le9$ regardless of their positions.
These exclusions leave the case of factors of unrestricted
weight unresolved.

\begingroup\emergencystretch=3em
To reproduce the numerical table in Theorem~\ref{thm:flex-table} run
\texttt{coverage.py} in the directory \texttt{checks/}.
It compiles \texttt{coverage.cpp} with GMP and uses the list
\texttt{roots\_fast.json} in the subdirectory \texttt{affine/}.
The script then checks each indicated row independently with
Python integers.\par\endgroup

\section*{Code and reproducibility}
The R10 computational supplement is identified by
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}
\cite{R10Code}. For this article, the directory
\texttt{Paper-IV/checks/} contains the ternary coefficient and pole checks, affine lifts, signed-suffix and block searches, projection checks and recorded CPU/CUDA outputs.
The paths to the revision files below are relative to that directory
(unless the \texttt{checks/} prefix is explicitly given).
The README and SHA-256 manifest describe the inputs and replay scope.

The historical version 1 programs and outputs remain in the earlier
Zenodo deposit at\par\noindent\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The older files for this part are in \texttt{ternary\_equality/} of that archive.
References to original computations retain their original paths; the
R10 supplement does not replace or redistribute the historical archive.

\paragraph{Checks of ternary valuations.}
The program \texttt{centre.py} checks both cubic coefficients of
Corollary~\ref{cor:three-centre} by rational arithmetic and compares
the valuation at $259$ centres against the recurrence and against
\texttt{transfer/digit\_results.json}.
The script \texttt{ternary\_coefficients.py} checks $250500$
layer estimates and the coefficient minima at $J=9,27,81$.
A residue at precision $30$ tests a valuation only up to that cutoff.
The script \texttt{r4\_poles.py} reproduces the $22$ principal
residues and tests the lifts at $66$ arguments at a longer cutoff.
In \texttt{checks/valuation/}, a CUDA kernel evaluated all $60001$
coefficients from index zero through $60000$ modulo $3^{30}$ on
an NVIDIA GeForce RTX 3050 6GB Laptop GPU. Only summands with
$n-3j<30$ can survive because the factorial quotient is integral.
The integer recurrence on the host reproduced every residue.
For $2\le N\le20000$, $19282$ comparisons had a unique term
of minimum valuation and $717$ had ties in the decomposition.
The latter give only a lower bound from the minimum. In this
range, $4L\le26668<3^{10}$. If $i<4L$ then
$v_3(4L-i)\le9$. If $i>4L$ then
$v_3(4L-i)\le\log_3 i$. Both bounds are strictly below
$q_{i,e}$ for nonprimary indices, so no omitted fraction
can change the minimum. The only residues $D(N)\equiv0\bmod3^{30}$
for $1\le N\le20000$ occurred at $1$ and $19683$.
At $19683=3^9$ the valuation is exactly $30$ by
Corollary~\ref{cor:three-centre}. For a direct verification one
digit further, write $n=3^s$ in \eqref{p:eq:Adelta-sum} and set
$j=3^{s-1}-t$. The exponent $n-3j=3t$ permits discarding
$t\ge11$ modulo $3^{31}$. Evaluating the remaining terms by
integer division before reduction gives
\[
 a_{19683}\equiv21009137734236,\qquad
 a_{59049}\equiv226900269828885\pmod{3^{31}}.
\]
Their difference is $205891132094649=3^{30}$ modulo $3^{31}$.
The individual terms are reproduced by
\texttt{valuation/resolve.py}.

\paragraph{Finite certificates.}
In \texttt{checks/}, the file
\texttt{r5\_poles.py} checks the residue tables and finite construction in
Proposition~\ref{prop:ternary-cover-samples}. The directory
\texttt{checks/suffix/} contains the two polynomial constructions,
the complete class list, and the host and device implementations
for Theorem~\ref{thm:ternary-suffix}. The latter ran on an NVIDIA
GeForce RTX 3050 6GB Laptop GPU using CUDA 12.9. For every row
the two implementations returned the same minimum and first
minimizing multiplier. Either exhaustive scan suffices.
The shorter verifier checks all recorded witnesses. It does not
prove minimality without the exhaustive scan. The software,
input formats and reproduction commands are described with the
files. The finite computations in the proof are distinguished
from sample tests of the identities.

For Theorem~\ref{thm:movable}, the programs in
\texttt{blocks/} implement both the six-digit CUDA calculation on a
GeForce RTX 3050 Laptop GPU and a ten-digit CPU calculation.
They give the same file of minima and witnesses for the $2591$
rows. The higher-precision scan of Corollary~\ref{cor:deep-weights}
uses the CPU code with $2280$ digits. The one-digit programs
check the witnesses independently. Checking just the witnesses
does not exclude smaller values at other multipliers.

For Theorem~\ref{thm:affine-ternary} the files
\texttt{affine/fast\_run.py} and \texttt{affine/split.py} build
the cleared numerator and perform the lifts.
The resulting list is included so the Euclidean and weight
calculations can be run separately. The program
\texttt{affine/contact.cpp} uses integer division in GMP.
The complete input ranges and recursions are specified in the
proofs. The new runs belong to the revision supplement, outside
the original Zenodo deposit.

For Lemma~\ref{lem:projection}, the directory \texttt{polejets/}
contains the CUDA computation modulo $3^{54}$ and the CPU
calculation of the two diagonals. The two lists of $531441$ orders
gave the same SHA-256 digest. The CUDA
run used a GeForce RTX 3050 Laptop GPU and CUDA 12.9. The
script \texttt{projection.py} compares the lifts, computes
the projected residues and reconstructs the small-index table.
A second run at precision $2900$ is specified by
\texttt{affine/compact.py}. Both lift lists are supplied.

The programs \texttt{pole\_budget.py} and \texttt{prune.py}
check numerical inequalities. The proofs of the degree estimates
and the counts at arbitrary precision do not extrapolate from
those examples.

\section*{Provenance statement}
ChatGPT and Codex assisted in developing arguments, writing
verification programs, and revising the exposition, including the
extension to continuous targets and the construction of Lipschitz
examples. Claude assisted with an independent verification pass
on the original project in December 2026. The numerical checks
cover only the finite calculations specified above. They provide
neither formal verification of the analytic proofs nor a proof of
uniqueness of the positive integer solution.

\end{document}